\documentclass[12pt,reqno,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{tikz}
\usepackage{braids}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Framed links and modular categories},
  pdfauthor={Shawn X. Cui},pdflang={en}}
\definecolor{ink}{RGB}{22,49,75}
\definecolor{teal}{RGB}{14,95,99}

\tikzset{ribbon picture/.style={x=1pt,y=1pt,draw=ink,very thick,
    line cap=round,line join=round,>=stealth,font=\small}}
\braidset{gap=.08,
  exchange/.style={width=30pt,height=28pt,border height=9pt},
  curl/.style={width=17pt,height=18pt,border height=0pt,gap=.135},
  meridian crossing/.style={width=8.48528pt,height=8.48528pt,
    border height=0pt,control factor=0,nudge factor=0,gap=.165,
    style strands={1}{draw=teal}}}
\newcommand{\threemeridian}{%
  \foreach \x in {-30,0,30}{
    \begin{scope}[shift={(\x-6,10)},rotate=45]
      \braid[meridian crossing] at (0,0) s_1^{-1};
    \end{scope}
    \begin{scope}[shift={(\x-6,-10)},rotate=45]
      \braid[meridian crossing] at (0,0) s_1;
    \end{scope}
    \draw (\x,-4)--(\x,4);}
  \draw[teal] (-24,10)--(-6,10) (6,10)--(24,10)
    (36,10) .. controls (45,10) and (45,-10) .. (36,-10)
    (-36,-10) .. controls (-45,-10) and (-45,10) .. (-36,10);
  \draw[teal,->] (24,-10)--(11,-10);
  \draw[teal] (11,-10)--(6,-10) (-6,-10)--(-24,-10);}

\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\St}{\widetilde S}
\newcommand{\fg}{\mathfrak g}
\newcommand{\kb}{\overline{k}}
\newcommand{\ol}[1]{\overline{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\RT}{\operatorname{RT}}
\newcommand{\link}{\mathcal L}
\newcommand{\eu}{\mathrm{ev}}
\newcommand{\cu}{\mathrm{coev}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Jac}{\mathcal J}
\newcommand{\Acal}{\mathcal A}
\newcommand{\ch}{\mathcal G}
\newcommand{\tangle}{\mathcal T}
\newcommand{\vac}{P_{\one}}
\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\VEC}{\mathrm{Vec}}
\newcommand{\Irr}{\mathrm{Irr}}
\newcommand{\tr}{\mathrm{tr}}
\newcommand{\Ad}{\mathrm{Ad}}

\newcommand{\Zc}{\mathcal Z}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{Framed links and modular categories}
\author{Shawn X. Cui}
\date{1 January 2027}

\begin{document}

\begin{abstract}
Mignard and Schauenburg showed that inequivalent modular tensor
categories can have the same modular data. Since the modular data can
be obtained by evaluating the unknot and the Hopf link, it is natural
to ask what additional links are needed to determine a modular tensor
category. In this paper, we prove that if a bijection between the simple
labels of two complex modular tensor categories preserves the
Reshetikhin--Turaev invariants of all oriented framed links in $S^3$,
then it is induced by a ribbon equivalence. The key step is to express
complete contractions of the $F$- and $R$-matrices and their inverses
as weighted sums of link invariants. For each fixed rank, a single,
possibly split, link suffices if we allow all simple colorings of
its components.
On the other hand, for every integer $n\geq 2$, we construct two
inequivalent unitary modular tensor categories for which the minimum
number of components of a distinguishing link is exactly $3n$.
\end{abstract}

\maketitle

\tableofcontents
\clearpage

\section*{Introduction}

A modular tensor category gives rise to a large family of invariants
of knots and links. In this paper, we are interested in the converse
problem. How much information about a modular tensor category can we
recover from the invariants of knots and links associated with it?

Recall that the Reshetikhin--Turaev construction assigns a complex
number to an oriented framed link in $S^3$ whose components are
colored by objects of a modular tensor category $\C$ over $\CC$
(see \cite{RT} and \cite[Theorem~4.3]{CRW}). For instance, let $X_a$ be
a simple object of quantum dimension $d_a$ and twist $\theta_a$.
The values of the unknot colored by $X_a$ with framings $0$ and $+1$
are $d_a$ and $d_a\theta_a$, respectively. Thus, we can read off the
$T$-matrix from the unknot. Similarly, the $S$-matrix is obtained
from the zero-framed Hopf link. In our convention, the $(a,b)$-entry
of the unnormalized $S$-matrix $\St$ is the evaluation of the positive
Hopf link colored by $X_a^*$ and $X_b$. In particular, by the Verlinde
formula, the unknot and the Hopf link already determine the fusion
rules of $\C$ \cite[Theorem~3.50(v)]{CRW}.

The pair of matrices $(\widetilde S,T)$ is called the \emph{modular data} of
$\C$. Mignard and Schauenburg \cite[Corollary~4.2]{MS} constructed
arbitrarily many pairwise inequivalent modular tensor categories with
the same modular data. Their examples are representation categories of
twisted Drinfeld doubles of finite groups. A natural question is then
whether one can distinguish these categories by considering other
knots and links. Bonderson, Delaney, Galindo, Rowell, Tran and Wang
\cite[Theorem~4.1]{BD} showed that the $W$-matrix, obtained from
the Whitehead link, distinguishes some of the examples of Mignard
and Schauenburg with identical modular data. Kulkarni, Mignard and
Schauenburg \cite[Theorem~6.3]{KMS} showed that the invariant of the
Borromean rings, together with the $T$-matrix, distinguishes all the
members of a family of these twisted doubles.

More generally, Delaney and Tran \cite[Question~5.1]{DT} asked whether
there exists a set of framed links whose invariants form a complete
invariant of modular tensor categories. Inamura and Wen
\cite[\S II.A]{IW} expected that the collection of all framed knots
and links would determine the category. Bonderson et al.\
\cite[\S1]{BD} suggested that even a finite collection of links
might suffice. A related reconstruction
problem arises in quantum field theory. Under a set of axioms including
reflection positivity, McNamara and Wang \cite[Theorem~1.1]{MW} recover
a unitary functorial quantum field theory from its partition function
on closed manifolds. Here we use only colored links in the fixed
$3$-manifold $S^3$.

Note that the Whitehead link has only two components, the same
number as the Hopf link. Thus, even among two-component links there
are invariants beyond the modular data. One may then ask whether
there are examples for which three components are really necessary.
For each prime $p\geq 5$, Luo and Tian \cite[Theorem~4.7]{LT}
constructed a family of twisted doubles of $(\mathbb Z/p\mathbb Z)^3$
indexed by $u\in\FF_p^\times$. For any two parameters $u,v$, they
gave a single bijection of simple labels under which the invariants
of \emph{all} knots and two-component links agree. For $u\neq\pm v$,
they distinguished the two categories by surgery on the Borromean
rings with framing $+p$ on each component \cite[Theorem~7.1]{LT}.

In fact, it follows from their calculation that this framed link
alone distinguishes the two categories. To see this, color all three
components by the same simple object $X$. By \cite[Eq.~(7.4)]{LT},
the value for the zero framing is $d_X^3$, and changing the framing
only multiplies this number by a phase. Thus, the absolute value
determines $d_X$, since the dimensions in these examples are positive.
Any bijection preserving the invariants of this framed link would
then also preserve the weights in the surgery sum
\cite[Eq.~(7.6)]{LT}, a contradiction. This leads to our second
question. Is there a uniform bound on the number of components of
the links needed to distinguish modular tensor categories?

The number of components also enters the work of Nicosanti, Putrov
and Quenta-Raygada \cite[Theorem~4.1]{NPQ} on nilpotent gauge groups.
There one fixes an untwisted gauge theory and asks whether it can
distinguish a Brunnian link from the unlink. Here we fix two categories
and compare their evaluations on arbitrary links.

Let us return to the question of reconstruction. Once the fusion
rules are given, the associativity and braiding
isomorphisms are described by the $F$- and $R$-matrices, respectively.
The entries of these matrices depend on the choices of bases of the
splitting spaces. A change of these bases is called a \emph{gauge
transformation}. Thus, we are interested in recovering the simultaneous
gauge orbit of the $F$- and $R$-matrices. For fixed fusion rules,
Hagge and Titsworth \cite[Theorems~1.1 and~1.5]{HT} studied the
separation of gauge orbits of $F$-matrices by regular functions.
See also \cite[Remark~1.6]{HT} for the extension they state for
braided and pivotal structures. For the multiplicity-free case,
Bonderson et al.\ \cite[\S1]{BD} discuss finite sets of polynomial
invariants of the $F$- and $R$-symbols.
Starting with the modular data,
Berean-Dutcher et al.\ \cite[\S3.1]{BCPT} give a numerical method
for finding compatible $F$-symbols in the unitary case with a
self-dual simple generator.

What information about the $F$-symbols can we obtain if we are given
the values of other links as well? In the unitary case, Bonderson
\cite[\S II, Eqs.~(27) and~(31)]{Bon} used charge projectors to
recover certain sums of squared absolute values of $F$-symbols.
He asked whether all the gauge-invariant information contained in the
$F$-symbols can be obtained from link diagrams \cite[p.~6]{Bon}.

Recall that an $F$-matrix is a change of basis matrix between two
splitting-tree bases. In a diagram for one of its entries, each
trivalent vertex is labeled by a basis vector of a splitting space
or by a dual basis vector. The difficulty is that an ordinary link
has no such vertices.

\subsection*{Main results}

Throughout the paper, modular tensor categories are over $\CC$,
and equivalences between them are $\CC$-linear.
We allow arbitrary fusion multiplicities and do not assume unitarity.
Let $L$ be a set of labels for the isomorphism classes of simple
objects of $\C$, and denote by $X_a$ a representative of the class
labeled by $a\in L$. We denote the tensor unit and its label by
$\one$. The \emph{rank} of $\C$ is $|L|$. Given an
oriented framed link $\link\subset S^3$ with $m$ ordered components,
we consider the tensor
\[
  L^m\longrightarrow\CC,\qquad
  (a_1,\ldots,a_m)\longmapsto\RT_{\C}(\link;a_1,\ldots,a_m),
\]
where the $i$th component is colored by $X_{a_i}$. We normalize the
evaluation of the empty link to be $1$.

Let $\D$ be another modular tensor category with label set $L'$
and simple objects $X'_b$, $b\in L'$.
We say that a bijection $\pi:L\to L'$ \emph{identifies the link
tensors} of $\C$ and $\D$ on a collection of links if
\[
  \RT_{\C}(\link;a_1,\ldots,a_m)
  =\RT_{\D}(\link;\pi(a_1),\ldots,\pi(a_m))
\]
for every link $\link$ in the collection and every coloring of its
components. Note that the same bijection is used for all components
of all the links. We write $\C\sim_m\D$ if such a bijection exists
for the collection of all links with at most $m$ components.

We do not require $\pi$ to preserve the unit. In fact, the unit
can be recognized from the
unknot and the Hopf link. If we color one component of the Hopf link
by the unit, we obtain the unknot colored by the other object. Thus,
the row of the Hopf link matrix corresponding to the unit is
$(d_a)_{a\in L}$. Since this matrix is invertible, there is only one
such row.

A ribbon equivalence between $\C$ and $\D$ induces a bijection
identifying their tensors on all oriented framed links. Our first
main result gives the converse.

\begin{maintheorem}\label{rec}
Let $\C$ and $\D$ be modular tensor categories. If a bijection
$\pi:L\to L'$ identifies their link tensors on all oriented framed
links in $S^3$, then there is a ribbon equivalence $F:\C\to\D$
such that $F(X_a)\cong X'_{\pi(a)}$ for every $a\in L$.

Moreover, for each positive integer $r$, there is a single,
possibly split, oriented framed link $\link_r$ such that the same
conclusion holds for any two modular tensor categories of rank $r$
and any bijection identifying their tensors on $\link_r$.
\end{maintheorem}

In particular, every permutation of the simple labels of $\C$ which
preserves all the link invariants of $\C$ is induced by a ribbon
autoequivalence of $\C$.

The link $\link_r$ in Theorem~\ref{rec} is allowed to depend on $r$.
Our second main result shows that even the number of components of
such a link cannot be bounded independently of $r$. Recall that
for a finite group $G$ and a normalized $3$-cocycle
$\omega:G^3\to U(1)$, $\VEC_G^\omega$ denotes the category of
finite-dimensional $G$-graded complex vector spaces with associator
given by $\omega$. We write $\VEC_G$ for the case of the trivial
cocycle and $\Zc$ for the Drinfeld center.

\begin{maintheorem}\label{counter}
For every integer $n\geq 2$ and every prime $p\geq 5$, there exist
a finite group $G$ of exponent $p$ and nilpotency class three and a
normalized $3$-cocycle $\omega\in Z^3(G,U(1))$ such that the unitary
modular tensor categories
\[
  \C_0=\Zc(\VEC_G),\qquad \C_\omega=\Zc(\VEC_G^\omega)
\]
have the following properties.
\begin{enumerate}
\item There is a bijection between their simple labels which identifies
their link tensors on all oriented framed links with fewer than $3n$
components.
\item There is an explicit pure braid on $3n$ strands such that no
bijection between their simple labels identifies their tensors on
its zero-framed closure.
\end{enumerate}
In particular, $\C_0$ and $\C_\omega$ are not braided equivalent.
\end{maintheorem}

It follows that $\C_0\sim_{3n-1}\C_\omega$ and
$\C_0\not\sim_{3n}\C_\omega$. For instance, taking $n=2$, we obtain
two categories which agree on all knots and links with up to five
components under a fixed identification of their simple objects.
A single six-component link distinguishes them under every
identification. Since every finite
collection of links has a maximum number of components, it follows
that no finite collection works for all ranks. Even if we allow
infinitely many links, their numbers of components must be unbounded
for the collection to be a complete invariant.

For a positive integer $R$, let $m(R)$ be the least positive integer
$m$ such that $\C\sim_m\D$ implies that $\C$ and $\D$ are ribbon
equivalent whenever their ranks are at most $R$.
In Section~\ref{sec:rank}, we show that for each fixed prime
$p\geq 5$,
\[
  m(R)\geq \sqrt{\frac{\log_p R}{2}}-O(1)
  \qquad\text{as } R\longrightarrow\infty .
\]

\subsection*{Related work}

Li \cite[Theorem~1.1 and Corollary~1.2]{Li} proves reconstruction
with the prescribed bijection of labels and obtains a finite
separating family at each rank. For fixed fusion rules, see also
\cite[Proposition~6.2 and Corollary~6.5]{Li}.
Nie \cite[Theorem~5.1 and Lemmas~5.2--5.3]{NieR} gives a closely
related proof of reconstruction using closed gauge orbits and
Kirby meridians. In Section~\ref{sec:separate} we explain how to
combine a finite family into one split link even when the bijection
is not assumed to preserve the unit. We also give a five-component
link formula for Bonderson's invariant
(Proposition~\ref{prop:bond}).

For each integer $m\geq 6$, Nie \cite[Theorem~1.1]{NieF} constructs
a pair for which the minimum number of components of a distinguishing
link is $m$. His result also gives agreement
for links in closed oriented $3$-manifolds under a bound on the
first Betti number of the link exterior over $\FF_p$.
For a sharper rank estimate at $p=5$, see
\cite[Corollary~1.2]{NieF}. For the family with $m=3n$ studied here,
we characterize the alternating trilinear forms whose inflations
vanish (Theorem~\ref{local}) and compute the exact difference of
the two dimension-weighted sums for the distinguishing link
(Proposition~\ref{prop:exacttrace}).

\subsection*{Outline of the proofs}

We briefly explain how to remove the trivalent vertices in the proof
of Theorem~\ref{rec}. We fix the canonical bases whenever one of
the two objects being fused is the tensor unit. We suppress the
corresponding multiplicity indices in the $F$- and $R$-matrices
and their inverses. The blocks with no remaining multiplicity
indices are all equal to $1$. By the first fundamental theorem of invariant
theory for general linear groups and polarization
\cite[\S\S4.2, 4.4]{KP}, the gauge-invariant polynomials in the
entries of the remaining blocks are linear combinations of
\emph{complete contractions}. In such a contraction, each basis
index of a splitting space is paired with a dual basis index of
the same space and summed over.
The two corresponding vertices may belong to entirely different
diagrams. Bending a strand when necessary, we regard each splitting
as a morphism from the tensor unit (a source) and each fusion as a
morphism to the tensor unit (a sink). By a framed isotopy, we move
the sources to the bottom of the diagram and the sinks to the top
in the same order. Cyclicity of the ribbon trace then brings each
source next to its paired sink. Summing over the common index of
each pair gives, up to a quantum dimension, the projection onto
the direct sum of all copies of the tensor unit. By modularity, this
projection can be realized by encircling the strands with a meridian
and summing over its colors with appropriate weights.

In this way, we express each complete contraction as a weighted sum
of entries of the tensor of a single link. All the weights can be
computed from the values of the unknot. For instance, we obtain a
five-component link for the $F$-symbol invariant in
\cite[Eq.~(44)]{Bon}.

We prove that the simultaneous gauge orbits of the $F$- and
$R$-matrices, with their inverses included, are Zariski closed.
Consequently, the invariant polynomials separate these orbits. We
thus recover a braided equivalence inducing the given bijection.
Since the twists are already determined by the unknot, this equivalence
is ribbon. For fixed fusion rules the ring of invariant polynomials
is finitely generated \cite[Theorem~1.24]{Brion}, so only finitely
many links are needed. By the rank-finiteness theorem of Bruillard,
Ng, Rowell and Wang \cite[Theorem~3.1]{BNRW}, only finitely many
fusion rules occur among modular tensor categories of a given rank.

How do we obtain a single link? We take the split union of the links
obtained for all the fusion rules and all their labelings, including
the Hopf link and the two framed unknots. The tensor of the split
union is the tensor product of the individual tensors, each of which
is nonzero since its all-unit entry is $1$. Thus, we can recover each
factor up to a scalar. This is enough to identify the unit, since
the Hopf link matrix has a unique row proportional to the dimension
vector. We can now recover each factor exactly by coloring all the
components outside that factor by the unit.

The starting point for Theorem~\ref{counter} is an observation in
\cite[Lemma~3.3]{LT}. The cocycles compared there differ by a factor
given by an alternating trilinear form. On any two-dimensional
subspace the form vanishes. This explains why two components are
insufficient in their examples. This argument cannot be extended
simply by increasing the dimension, since every nonzero alternating
trilinear form is nonzero on some three-dimensional subspace.

Our idea is to replace the vanishing of the form by the vanishing
of a cohomology class. Let $V=\FF_p^{3n}$ and
$\zeta=\exp(2\pi\mathrm{i}/p)$. We construct a nonabelian group $G$
with abelianization $V$ and an alternating trilinear form
$\phi:V\times V\times V\to\FF_p$. Denote by $\bar g$ the image
of $g\in G$ in $V$. We choose $G$ and $\phi$ so that the cocycle
\[
  \omega(g,h,r)=\zeta^{-\phi(\bar g,\bar h,\bar r)}
\]
represents a nonzero class in $H^3(G,U(1))$. On the other hand, for
any proper subspace $U$ of $V$ with inverse image $H_U$ in $G$,
the restriction of $\omega$ to $H_U$ is the coboundary of a
$2$-cochain $j_U:H_U\times H_U\to U(1)$ satisfying
\[
   j_U(x,y)=j_U(y,x)\qquad\text{whenever }xy=yx.
\]
How is the dimension of $V$ related to the number of components of a
link? A simple object of either center is supported on a conjugacy
class of $G$, and all the elements of a conjugacy class have the
same image in $V$. Thus, each component contributes just one vector
to $V$. For a link with fewer than $3n$ components these vectors
span a proper subspace $U$. All the colors are then supported on
$H_U$, so we can restrict to this subgroup and use $j_U$ to remove
the cocycle.

There is a subtlety here. The subgroup $H_U$ and the cochain $j_U$
depend on the coloring, whereas the bijection of simple labels must
work for all colorings. For our groups and cocycles, the simple objects
of both centers are labeled by pairs consisting of a conjugacy class
and an irreducible representation of the centralizer of a representative.
We match the simple objects with the same label. The symmetry of $j_U$
on commuting pairs ensures that removing the cocycle leaves the
centralizer actions on the homogeneous components unchanged. Thus,
the matched objects become isomorphic in $\Zc(\VEC_{H_U})$. Since
the functors from the two subcategories of objects supported on
$H_U$ to this common center are ribbon, the two evaluations agree.

It remains to find a link which distinguishes the two categories
under \emph{every} bijection. For the closure of the pure braid we
construct, the evaluation with the same simple color $X$ on every
component is $d_X^{3n}$. As for the Borromean rings, any bijection
identifying the tensors must therefore preserve the dimensions.
In particular, it must preserve the sum over all simple colorings
weighted by the product of the dimensions.

Since the dimensions are positive integers, we can color each
strand by the direct sum of the simple objects, each taken with
multiplicity equal to its dimension. The weighted sum is then the
trace of the braid action. In suitable bases the two actions give
the same permutation, with additional phases in the twisted case.

How do we choose the braid? Both constructions use a linear map
$\Jac$ on $\Lambda^3 V$, which we call the Jacobi map. For each proper
subspace $U$, we obtain $j_U$ by factoring $\phi|_U$ through the
restriction of $\Jac$ to $\Lambda^3 U$. On $V$, we choose a
trivector $\tau\in\ker\Jac$ with $\ip{\phi}{\tau}=1$. We expand
$\tau$ in the basis of $\Lambda^3 V$ induced by a basis of $V$
and use its coefficients, lifted to integers, as exponents in a
product of commutators of pure braids. We compose this braid with
its mirror. For a suitable lift of the basis of $V$ to $G$, the
resulting permutation fixes a basis vector on which the braid and
its mirror each contribute $\zeta^6$, giving $\zeta^{12}\ne1$. Since each phase has absolute value one,
the real part of the twisted trace is strictly smaller than the
untwisted trace.

\subsection*{Organization of the paper}

The rest of the paper is organized as follows. In
Section~\ref{sec:background}, we recall the graphical calculus for
ribbon categories and the modular data. The two parts that follow
can be read independently. In Part~I, we show that complete
contractions determine the gauge orbit of the $F$- and $R$-matrices
(Section~\ref{sec:gauge}) and recover the contractions from framed
links (Section~\ref{sec:local}). We prove Theorem~\ref{rec} in
Section~\ref{sec:separate} and apply the construction to Bonderson's
invariant.
In Part~II, we solve a factorization problem for alternating
trilinear forms and construct $G$ and $\omega$ in
Sections~\ref{sec:space} and~\ref{sec:group}. We compare the two
centers in Sections~\ref{sec:center} and~\ref{sec:agreement},
proving the first assertion of Theorem~\ref{counter}.
In Section~\ref{sec:braids} we give a criterion for a pure braid
closure to distinguish the centers. In Sections~\ref{sec:commutators}
and~\ref{sec:trace} we construct such a braid, completing the proof.
We work out the six-component example in Section~\ref{sec:example}
and return to the dependence on the rank in Section~\ref{sec:rank}.
Appendix~\ref{app:algebra} gives further results on inflation in degree
three. Appendix~\ref{sec:cohom} gives an independent cohomological
proof of inequivalence.

\subsection*{Provenance and use of AI}

Shawn X. Cui posed the two questions and directed ChatGPT in
revising the draft.
In particular, he asked how arbitrary gauge-invariant contractions
could be recovered from ordinary link evaluations.
OpenAI's ChatGPT proposed mathematical arguments
for both theorems and drafted the manuscript. ChatGPT and OpenAI
Codex assisted with proof checks, computations, revisions and
comparison with the literature.

The 16-page private revision of 17 December 2026 states both
theorems on page~1, gives the split-union argument on page~6
and computes the trace difference on page~13, equation~(13).
Li's registration \cite{Li} predates that revision. The cited
versions of Nie's papers \cite{NieR,NieF} appeared later.
The December date refers to the private manuscript. The present
version expands the proofs and adds the comparisons above.

\clearpage
\section{Preliminaries}\label{sec:background}

We follow Turaev's convention for ribbon diagrams
\cite[Chap.~I, \S\S1.6 and~2]{Tu} and the notation of
\cite[Chap.~3]{CRW} for the structure maps. We first allow arbitrary
objects as colors. This will be useful in Section~\ref{sec:agreement},
since a simple object may become reducible upon restriction to a
subgroup.

\subsection{Ribbon categories and graphical calculus}\label{sec:ribbon}

Let $\C$ be a $\CC$-linear monoidal category with tensor unit $\one$
such that $\End_\C(\one)=\CC\id_\one$. We identify an endomorphism
of $\one$ with the corresponding complex number. We denote the
associativity isomorphism by
\[
 \alpha_{X,Y,Z}:(X\otimes Y)\otimes Z\longrightarrow
                         X\otimes(Y\otimes Z).
\]
We usually suppress the associativity and unit isomorphisms in a
composition. We will write them out when computing a matrix entry
or a scalar which depends on a change of parentheses.

Recall that a \emph{left dual} of an object $X$ consists of an object
$X^*$ and two morphisms
\[
 \eu_X:X^*\otimes X\longrightarrow\one,\qquad
 \cu_X:\one\longrightarrow X\otimes X^*
\]
satisfying the two identities
\[
 \begin{aligned}
 (\id_X\otimes\eu_X)(\cu_X\otimes\id_X)&=\id_X,\\
 (\eu_X\otimes\id_{X^*})(\id_{X^*}\otimes\cu_X)&=\id_{X^*}.
 \end{aligned}
\]
Graphically these identities say that a bend followed by the
opposite bend can be straightened. In a rigid category every
object has a left and a right dual.

A braiding is a natural family of isomorphisms
$c_{X,Y}:X\otimes Y\to Y\otimes X$ satisfying the two hexagon
identities. For instance, moving $X$ past $Y\otimes Z$ is the same
as moving it first past $Y$ and then past $Z$,
\[
 c_{X,Y\otimes Z}=(\id_Y\otimes c_{X,Z})(c_{X,Y}\otimes\id_Z).
\]
The other identity describes moving $X\otimes Y$ past $Z$.
A \emph{ribbon category} is a braided rigid monoidal category
equipped with a natural automorphism $\theta$ of the identity
functor, called the twist, such that
\[
 \theta_{\one}=\id_\one,\qquad
 \theta_{X\otimes Y}=(\theta_X\otimes\theta_Y)c_{Y,X}c_{X,Y},
 \qquad \theta_{X^*}=(\theta_X)^* .
\]
The middle identity is the balancing equation. It expresses a twist
of two ribbons taken together in terms of their individual twists
and a double braiding.

Let us describe the graphical calculus. We draw each ribbon by
its oriented core and label it by an object of $\C$, called its
\emph{color}. We use the blackboard framing, i.e., the ribbons
lie in the plane of the diagram except at the crossings.

We read a diagram from bottom to top. Placing the diagram for $g$ above that for $f$ gives
$gf=g\circ f$, and placing $f$ to the left of $g$ gives $f\otimes g$.
At a horizontal cut we read the strands from left to right. A strand
of color $X$ contributes
\[
 X^+=X\quad\text{if it points down},\qquad
 X^-=X^*\quad\text{if it points up}.
\]
Thus a sequence of signed colors $(X_1,\epsilon_1),\ldots,(X_m,\epsilon_m)$
with $\epsilon_i\in\{+,-\}$ represents
$X_1^{\epsilon_1}\otimes\cdots\otimes X_m^{\epsilon_m}$.
The empty sequence represents $\one$. A rectangle, called a
\emph{coupon}, is labeled by a morphism from the tensor product at
its bottom edge to the one at its top edge. Note that the arrows
are reversed from those in \cite[\S4.1.2]{CRW}. We use the same
order for composition and tensor products.

For instance, consider a cap colored by $X$ with the arrow pointing
to the right at the top of the cap. Its two ends point up and down,
respectively. Thus the cap represents $\eu_X:X^*\otimes X\to\one$.
The cup with the arrow pointing to the right at its lowest point
represents $\cu_X:\one\to X\otimes X^*$. See \cite[Chap.~I, Fig.~1.10]{Tu}
and \cite[\S3.1.4]{CRW}.

For a crossing, let $A,B$ be the two objects at the lower cut,
with the duals already taken into account. If the lower left
strand passes over the lower right one, the crossing represents
$c_{A,B}$. If it passes under, the crossing represents $c_{B,A}^{-1}$.
When the two arrows point in the same direction these are the
positive and negative crossings, respectively. Reversing just one arrow changes the sign
of the crossing. For example, if the left strand points up and has
color $X$ and the right strand points down and has color $Y$, the
positive crossing represents $c_{Y,X^*}^{-1}$
\cite[Chap.~I, Figs.~2.5--2.6 and Eq.~(2.5.a)]{Tu}. A positive curl on
a downward strand of color $X$ represents $\theta_X$, and a negative
curl represents $\theta_X^{-1}$.

To close a diagram on the right, we also need the cap with source
$X\otimes X^*$. Recall that the Drinfeld isomorphism $u_X:X\to X^{**}$
is given by
\begin{equation}\label{eq:drinfeldmap}
 u_X=(\eu_X\otimes\id_{X^{**}})
       (c_{X,X^*}\otimes\id_{X^{**}})(\id_X\otimes\cu_{X^*}).
\end{equation}
The pivotal structure of a ribbon category is the monoidal natural
isomorphism $j:\id_\C\to(-)^{**}$ given by $j_X=u_X\theta_X$.
The corresponding right evaluation and coevaluation are
\[
 \widetilde{\eu}_X=\eu_{X^*}(j_X\otimes\id_{X^*}),\qquad
 \widetilde{\cu}_X=(\id_{X^*}\otimes j_X^{-1})\cu_{X^*}.
\]
See \cite[Eqs.~(3.8), (3.14)--(3.16)]{CRW}. As shown in
Figure~\ref{fig:generators}, reversing the arrows on the cap and
cup for $\eu_X$ and $\cu_X$ gives $\widetilde{\eu}_X$ and
$\widetilde{\cu}_X$, respectively.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[ribbon picture]
 \draw[->] (0,46)--(0,0);
 \draw[->] (0,-96)--(0,-50);
 \node[left] at (0,23) {$X$};
 \node[left] at (0,-73) {$X$};
 \node at (0,-21) {$\id_X$};
 \node at (0,-117) {$\id_{X^*}$};
 \begin{scope}[xshift=71pt]
   \braid[exchange] at (-15,46) s_1^{-1};
   \braid[exchange] at (-15,-50) s_1;
   \foreach \h in {0,-96}{
     \begin{scope}[yshift=\h pt]
       \foreach \x in {-15,15}{\draw[->] (\x,9)--(\x,0);}
       \node at (-15,54) {$Y$}; \node at (15,54) {$X$};
       \node at (-15,-8) {$X$}; \node at (15,-8) {$Y$};
     \end{scope}}
   \node at (0,-21) {$c_{X,Y}$};
   \node at (0,-117) {$c_{Y,X}^{-1}$};
 \end{scope}
 \begin{scope}[xshift=149pt]
   \braid[curl] at (-3,32) s_1^{-1};
   \braid[curl] at (-3,-64) s_1;
   \foreach \h in {0,-96}{
     \begin{scope}[yshift=\h pt]
       \draw (-3,32) .. controls (-3,46) and (-23,40) .. (-23,23)
                     .. controls (-23,6) and (-3,0) .. (-3,14);
       \draw (14,46)--(14,32);
       \draw[->] (14,14)--(14,0);
       \node[right] at (14,9) {$X$};
     \end{scope}}
   \node at (0,-21) {$\theta_X$};
   \node at (0,-117) {$\theta_X^{-1}$};
 \end{scope}
 \begin{scope}[xshift=225pt]
   \foreach \h/\dir in {0/->,-96/<-}{
     \begin{scope}[yshift=\h pt]
       \draw[\dir] (-15,2)--(-15,25) arc (180:0:15pt)--(15,2);
       \node[left] at (-15,14) {$X$};
       \draw[\dir] (57,44)--(57,21) arc (180:360:15pt)--(87,44);
       \node[left] at (57,32) {$X$};
     \end{scope}}
   \node at (0,-21) {$\eu_X$};
   \node at (72,-21) {$\cu_X$};
   \node at (0,-117) {$\widetilde{\eu}_X$};
   \node at (72,-117) {$\widetilde{\cu}_X$};
 \end{scope}
 \begin{scope}[xshift=374pt]
   \draw (0,46)--(0,32);
   \draw[->] (0,14)--(0,0);
   \node[left] at (0,5) {$X$};
   \draw (-10,14) rectangle (10,32);
   \node at (0,23) {$f$};
   \draw (-24,-82) rectangle (-4,-64);
   \node at (-14,-73) {$f$};
   \draw (-14,-82) arc (180:360:14pt)--(14,-64) arc (0:180:14pt);
   \draw[->] (14,-80)--(14,-70);
   \node[right] at (14,-73) {$X$};
   \node at (0,-21) {$f$};
   \node at (0,-117) {$\tr_X(f)$};
 \end{scope}
\end{tikzpicture}
\caption{Elementary ribbon diagrams and the closure of a coupon
labeled by $f:X\to X$. The letters $X,Y$ denote the colors of the
strands.}\label{fig:generators}
\end{figure}

Let $f:X\to X$. Joining the two ends of the coupon for $f$ on the
right gives a closed diagram. Reading from bottom to top, we
encounter the cup $\cu_X$, the coupon $f$ on the left strand, and
the cap $\widetilde{\eu}_X$. Closing on the left gives the same
scalar, called the \emph{categorical trace} of $f$,
\[
 \tr_X(f)=\widetilde{\eu}_X(f\otimes\id_{X^*})\cu_X
         =\eu_X(\id_{X^*}\otimes f)\widetilde{\cu}_X.
\]
To compare with Turaev's definition, substitute $j_X=u_X\theta_X$
in $\widetilde{\eu}_X$. By \eqref{eq:drinfeldmap}, the cup
$\cu_{X^*}$ and the cap $\eu_{X^*}$ cancel by the first zigzag
identity for $X^*$. Thus
\[
 \widetilde{\eu}_X=\eu_X c_{X,X^*}(\theta_X\otimes\id_{X^*}),
 \qquad
 \tr_X(f)=\eu_X c_{X,X^*}\big((\theta_X f)\otimes\id_{X^*}\big)\cu_X ,
\]
as in \cite[Chap.~I, Eq.~(1.5.a) and Corollary~2.7.1]{Tu}
and \cite[Fig.~3.2]{CRW}. We write $d_X=\tr_X(\id_X)$ for the
quantum dimension of $X$ and reserve $\Tr$ for the ordinary trace
of a linear map.

We will often use the cyclicity of the trace with two different
objects. For $f:X\to Y$ and $g:Y\to X$, sliding the cut in the
closed diagram past $f$ gives
\begin{equation}\label{eq:cyclicity}
 \tr_X(gf)=\tr_Y(fg).
\end{equation}
Similarly, closing a tensor product of two endomorphisms gives the
product of their traces \cite[Chap.~I, Lemma~1.5.1]{Tu}.

\subsection{Reshetikhin--Turaev invariants of framed links}\label{sec:rt}

An oriented framed link in $S^3$ is an oriented link together with
a homotopy class of nonvanishing normal vector fields along each
component. Thickening the components in the directions of these
vector fields gives ribbons. With the blackboard framing, adding a positive curl
increases the framing by one.

By the Reshetikhin--Turaev construction \cite{RT},
\cite[Chap.~I, Theorem~2.5]{Tu}, \cite[Theorem~4.3]{CRW},
a colored ribbon graph determines a morphism in $\C$ from the
tensor product at its lower boundary to that at its upper boundary. To compute this morphism, cut the
diagram into horizontal strips so that each strip contains at most
one crossing, cup, cap or coupon. Apply the rules of
Section~\ref{sec:ribbon} in each strip and compose the resulting
morphisms. The theorem asserts that the answer depends only on
the framed isotopy class of the colored ribbon graph. We will use
coupons in intermediate calculations. The links in
Theorems~\ref{rec} and~\ref{counter} have no coupons.

An oriented framed link $\link$ with $m$ components colored by
$X_1,\ldots,X_m$ has empty lower and upper boundaries. We denote the
resulting scalar by $\RT_\C(\link;X_1,\ldots,X_m)$. The empty diagram
gives $1$. Since the tensor unit can be removed at every horizontal
cut, coloring a component by $\one$ has the effect of deleting it.
Juxtaposing two closed diagrams shows that the evaluation of their
split union is the product of the two evaluations. Reversing the
orientation of one component and replacing its color $X$ by $X^*$
also leaves the evaluation unchanged
\cite[Chap.~I, Corollary~2.8.1]{Tu}.

For example, let $P$ be a pure braid on $m$ strands, i.e., a braid
in which each strand returns to its starting position. Color the
downward strands by $X_1,\ldots,X_m$ from left to right.
Its evaluation $R_P$ is an endomorphism of $X_1\otimes\cdots\otimes X_m$.
All endpoints can be closed on the right by nested arcs. Thus the value of
the ribbon closure $\widehat P$ is given by the categorical trace
\cite[Chap.~I, Corollary~2.7.2]{Tu},
\begin{equation}\label{eq:braidclosure}
 \RT_\C(\widehat P;X_1,\ldots,X_m)
       =\tr_{X_1\otimes\cdots\otimes X_m}(R_P).
\end{equation}
For the identity braid on one strand this gives the value $d_X$
of the zero-framed unknot colored by $X$.

The evaluation is additive in each color whenever the corresponding
finite direct sum exists. To see this, cut the component
colored by $X$ at a downward strand and denote the remaining
endomorphism by $f$. If $X=\bigoplus_{i=1}^n X_i$ with inclusions
$s_i$ and projections $p_i$, then $\sum_i s_i p_i=\id_X$, so
\[
 \tr_X(f)=\sum_i\tr_X(fs_ip_i)=\sum_i\tr_{X_i}(p_i f s_i).
\]
By naturality one can slide $s_i$ along the component, using the dual
map at each change of orientation. At the other end $p_i s_i=\id_{X_i}$.
Hence the $i$th trace is the evaluation of the same link with that
component colored by $X_i$. The same argument with an isomorphism
and its inverse shows that we may replace any color by an isomorphic
object.

We will compare evaluations in different ribbon categories. By a
ribbon functor between them we mean a $\CC$-linear strong monoidal
functor preserving the braiding and the twist. In particular, its tensorator need not be the
identity. We include the proof of the following fact since both the
tensorator and the possibility that the image of a simple object
is reducible will occur in Section~\ref{sec:agreement}. For strict
ribbon functors between ribbon fusion categories see \cite[\S2.3]{LT}.

\begin{lemma}\label{lem:rtfunctor}
Let $\C$ and $\D$ be $\CC$-linear ribbon categories with
$\End_\C(\one_\C)\cong\CC\cong\End_\D(\one_\D)$, and let
$F:\C\to\D$ be a $\CC$-linear ribbon functor. For every oriented
framed link $\link$ with components colored by objects
$X_1,\ldots,X_m$ of $\C$ we have
\[
 \RT_\C(\link;X_1,\ldots,X_m)
 =\RT_\D(\link;F(X_1),\ldots,F(X_m)).
\]
\end{lemma}
\begin{proof}
Write $J_{X,Y}:F(X)\otimes F(Y)\to F(X\otimes Y)$ for the
tensorator and $F_0:\one_\D\to F(\one_\C)$ for the unit constraint.
Under these identifications the images of evaluation and
coevaluation are
\[
 F_0^{-1}\circ F(\eu_X)\circ J_{X^*,X},
 \qquad J_{X,X^*}^{-1}\circ F(\cu_X)\circ F_0 .
\]
They satisfy the triangle identities by monoidal coherence, so
they make $F(X^*)$ a dual of $F(X)$. By uniqueness of duals there
is a canonical isomorphism $D_X:F(X^*)\to F(X)^*$ identifying
these maps with the chosen evaluation and coevaluation in $\D$.

Cut a diagram of $\link$ into horizontal strips, each containing
at most one crossing, twist, cup or cap. At each cut let $Y$ be
the tensor product of the objects $X^{\epsilon}$ at the cut and $Y'$
the corresponding product of the $F(X)^{\epsilon}$ after recoloring.
For a downward strand the comparison $F(X)^+\to F(X^+)$ is the
identity. For an upward strand we use
$D_X^{-1}:F(X)^*\to F(X^*)$. Taking their tensor product and
then applying the tensorator gives an isomorphism $Y'\to F(Y)$.
At an empty cut use $F_0$.

Let $t$ and $t'$ be the morphisms assigned to one strip before
and after recoloring. Denote the comparisons at its lower and
upper boundaries by $J_{\rm in}$ and $J_{\rm out}$. Then
\[
 t'=J_{\rm out}^{-1}\circ F(t)\circ J_{\rm in}.
\]
For crossings and twists this follows from preservation of the
braiding and twist. For $\eu_X$ and $\cu_X$ it follows from the
definition of $D_X$. The Drinfeld isomorphism $u_X$ is built from
the braiding, evaluation and coevaluation by \eqref{eq:drinfeldmap}.
Under the induced identification $F(X^{**})\cong F(X)^{**}$,
$F$ therefore carries $u_X$ to $u_{F(X)}$. Hence it also preserves
the pivotal map $j_X=u_X\circ\theta_X$.
This gives the same formula for oppositely oriented cups and caps.
Monoidal coherence allows identity strands on either side.

On composing the strips, the two comparisons at each interior cut
cancel. If $\lambda=\RT_\C(\link;X_1,\ldots,X_m)$, the recolored
diagram therefore represents
\[
 F_0^{-1}\circ F(\lambda\id_{\one_\C})\circ F_0
 =\lambda\id_{\one_\D}
\]
by $\CC$-linearity.
\end{proof}

In particular, a ribbon equivalence between two ribbon fusion
categories identifies the evaluations under its induced bijection
of simple objects. We now specialize to the categories for which
we prove the converse.

\subsection{Modular tensor categories}\label{sec:modular}

A \emph{fusion category} over $\CC$ is a rigid semisimple
$\CC$-linear monoidal category with finite-dimensional morphism
spaces, finitely many isomorphism classes of simple objects and
simple tensor unit. Every object is a finite direct sum of simple
objects. Fix representatives $X_a$, $a\in L$, of the simple
isomorphism classes, with $X_{\one}=\one$. Write $\bar a$ for
the label of $X_a^*$. The \emph{fusion rules} are the integers
$N_{ab}^c$ determined by
\[
 X_a\otimes X_b\cong\bigoplus_{c\in L}X_c^{\oplus N_{ab}^c},
 \qquad
 N_{ab}^c=\dim_\CC\Hom_\C(X_c,X_a\otimes X_b).
\]
The second equality follows from Schur's lemma. We allow
$N_{ab}^c$ to be greater than one.

Suppose $\C$ is also ribbon. Write $d_a=d_{X_a}$ and
$\theta_{X_a}=\theta_a\id_{X_a}$, where $\theta_a\in\CC^\times$.
By additivity and multiplicativity of the trace,
\[
 d_a d_b=\sum_c N_{ab}^c d_c,\qquad d_{\bar a}=d_a,\qquad d_{\one}=1 .
\]
For the second identity, the unknot with its orientation reversed
is isotopic to the original unknot. Each $d_a$ is nonzero. Indeed, the unit occurs exactly
once in $X_a\otimes X_a^*$ by rigidity and simplicity of $X_a$.
The two nonzero maps $\cu_{X_a}$ and $\widetilde{\eu}_{X_a}$
are therefore nonzero multiples of the inclusion and projection
of this summand. Their composition is $d_a$.

Following \cite[\S3.5, Fig.~3.3]{CRW} and
\cite[\S\S2.1.4, 2.2.2]{BNRW}, we define the unnormalized
$S$-matrix and the $T$-matrix by
\[
 \St_{ab}=\tr_{X_a^*\otimes X_b}
          \big(c_{X_b,X_a^*}c_{X_a^*,X_b}\big),\qquad
 T_{ab}=\delta_{ab}\theta_a.
\]
A ribbon fusion category is a \emph{modular tensor category} if
$\St$ is invertible. Let $C$ be the permutation matrix of the
involution $a\mapsto\bar a$ and set $D^2=\sum_{a\in L}d_a^2$.
For a modular tensor category we have
\begin{equation}\label{eq:verlinde}
 \St^2=D^2C,\qquad
 N_{ab}^c=\frac{1}{D^2}\sum_{x\in L}
              \frac{\St_{ax}\St_{bx}\St_{\bar c x}}{d_x}
\end{equation}
by \cite[Theorem~3.50(i),(v)]{CRW}. See also
\cite[Eqs.~(2.4), (2.5) and~(2.7)]{BNRW}, where $S$ denotes our
$\St$. In particular $D^2\ne0$ and $C$ commutes with $\St$.
The second identity is the Verlinde formula.
We need no choice of a square root of $D^2$ to evaluate links.

By linearity in the colors we can also evaluate a link with a
component colored by a formal linear combination of the $X_a$.
We will often use the \emph{Kirby color}
\[
 \Omega_\C=\sum_{a\in L}d_a X_a .
\]
Thus, on this component we sum over the simple colors with weights
$d_a$. When all the $d_a$ are positive integers, additivity allows
us to realize $\Omega_\C$ by the object
$\bigoplus_a X_a^{\oplus d_a}$. This will be the case for the two
centers in Part~II. In Part~I we use only the formal sum.

\subsection{Link tensors and modular data}\label{sec:linkdata}

Order the components of an oriented framed link $\link$ and let
the colors range over our simple representatives. We obtain the
tensor of the introduction, with entries
$\RT_\C(\link;a_1,\ldots,a_m)=\RT_\C(\link;X_{a_1},\ldots,X_{a_m})$.
What information can we recover from these tensors if we do not
even know which label corresponds to the unit?

First let us compare the two orientations of the Hopf link used
in this paper. Let $H_{ab}$ be the value of the closure of the
braid $\sigma_1^2$ on two downward strands colored by $X_a,X_b$,
where $\sigma_1$ is the positive crossing. By \eqref{eq:braidclosure},
\[
 H_{ab}=\tr_{X_a\otimes X_b}(c_{X_b,X_a}c_{X_a,X_b})
       =\St_{\bar a b}.
\]
Thus $H_{ab}$ and $\St_{ab}$ are the evaluations of the two
oriented links below, respectively. Both components have framing
zero. To pass from the first diagram to the second, we reverse
the orientation of the component colored by $X_a$, keeping its
color fixed. This has the same effect as replacing $a$ by $\bar a$
in the first diagram \cite[Chap.~I, Corollaries~2.7.3 and~2.8.1]{Tu}.
\begin{center}
\begin{tikzpicture}[ribbon picture]
 \foreach \off in {0,200}{
   \begin{scope}[xshift=\off pt]
     \foreach \h in {31,-21}{
       \braid[width=10pt,height=10pt,border height=0pt,
             control factor=0,nudge factor=0,gap=.15]
             at (-5,\h) s_1^{-1};}
     \draw (-5,31) arc (45:315:{31*sqrt(2)*1pt});
     \draw (5,31) arc (135:-135:{31*sqrt(2)*1pt});
     \draw[->] (-5,21) arc (135:187:{21*sqrt(2)*1pt});
     \draw (-5,-21) arc (225:187:{21*sqrt(2)*1pt});
     \ifnum\off=0
       \draw[->] (5,21) arc (45:-7:{21*sqrt(2)*1pt});
       \draw (5,-21) arc (-45:-7:{21*sqrt(2)*1pt});
     \else
       \draw[->] (5,-21) arc (-45:7:{21*sqrt(2)*1pt});
       \draw (5,21) arc (45:7:{21*sqrt(2)*1pt});
     \fi
     \node[left] at (-15,0) {$X_b$};
     \node[right] at (15,0) {$X_a$};
   \end{scope}}
 \node at (0,-57) {$H_{ab}$};
 \node at (200,-57) {$\St_{ab}$};
\end{tikzpicture}
\end{center}

\begin{proposition}\label{prop:modulardata}
Let $\C$ and $\D$ be modular tensor categories. A bijection of
simple labels identifying the tensors of the unknots of framings
$0$ and $+1$ and the zero-framed positive Hopf link preserves the
unit, duality, quantum dimensions, twists and fusion rules.
\end{proposition}
\begin{proof}
The unknots give $d_a$ and $d_a\theta_a$ for every $a$. Dividing
the second by the first recovers the twist. Since
$H=C\St$ is invertible, its unit row is the only row proportional
to the dimension vector. Indeed, deleting the component colored
by $\one$ gives $H_{\one a}=d_a$. This recovers the unit label.

To recover $\St$ from $H$ we still have to identify the dual
of each label. By \eqref{eq:verlinde},
\[
 H^2=C^2\St^2=D^2 C .
\]
Since we know $D^2$ from the unknot, we obtain $C$ and hence
$\St=CH$. Substituting in the Verlinde formula recovers all
$N_{ab}^c$. Each step commutes with the given relabeling.
\end{proof}

We have used the unknot and the Hopf link to identify the
multiplicity spaces up to isomorphism. The next question is how to
compare the associativity and braiding isomorphisms on these spaces.

\clearpage
\part{Reconstruction from framed link invariants}\label{part:reconstruction}

The proof of Theorem~\ref{rec} consists of two steps. First we give
an algebraic criterion for two sets of associativity and braiding
matrices to be related by a change of bases. We then show how to
check the criterion using the link tensors. The intermediate objects
common to the two steps are the complete contractions.

\section{Gauge transformations and complete contractions}\label{sec:gauge}

By Proposition~\ref{prop:modulardata}, the framed unknots and the
Hopf link determine the labeled fusion rules of a modular tensor
category. In this section we work more generally with braided fusion
categories over $\CC$. We assume neither unitarity nor modularity.

For fixed labeled fusion rules, we show that the complete contractions
of the $F$- and $R$-matrices and their inverses determine the matrices
up to a simultaneous change of bases. The main point is to prove that
the gauge orbit of a braided fusion category is closed. Indeed,
invariant polynomials take the same value on an orbit and on its
closure.

\subsection{Fusion and splitting spaces}

We write $a$ for $X_a$ when the meaning is clear and work in a
skeletal realization with strict unit. The fusion and splitting
spaces associated to a triple $(a,b;c)$ are, respectively,
\[
 V_{ab}^{c}=\Hom(a\otimes b,c),\qquad V_c^{ab}=\Hom(c,a\otimes b).
\]
Both have dimension $N_{ab}^c$. We call the triple \emph{admissible}
if $N_{ab}^c>0$. Since $c$ is simple, composing a splitting with a
fusion gives a scalar multiple of $\id_c$. By semisimplicity this
defines a nondegenerate bilinear pairing, the stacking pairing of
\cite[\S1.1.5]{CRW}.

For each admissible triple, choose a basis $\{v^{ab}_{c,\mu}\}$ of
$V_c^{ab}$ and let $\{w^{c,\mu}_{ab}\}$ be the dual basis of
$V_{ab}^c$ with respect to this pairing. That is,
\[
 w^{c,\mu}_{ab}\circ v^{ab}_{c,\nu}=\delta_{\mu\nu}\id_c,
 \qquad 1\le\mu,\nu\le N_{ab}^c .
\]
In a unitary category, if the splittings are isometries with mutually
orthogonal ranges, we have $w^{c,\mu}_{ab}=(v^{ab}_{c,\mu})^\dagger$.
In general, we use only the duality given by composition.

We fix the canonical bases whenever $a$ or $b$ is $\one$. Note that
this convention concerns the two inputs to the fusion. If $a,b\ne\one$
and $c=\one$, we still allow a change of basis of $V_{\one}^{ab}$.

\subsection{\texorpdfstring{$F$- and $R$-matrices and gauge transformations}{F- and R-matrices and gauge transformations}}\label{sec:matrices}

Consider the two ways to split $d$ into $a,b,c$ in this order.
Composition with the associator gives an isomorphism
\[
 \Hom(d,(a\otimes b)\otimes c)
 \xrightarrow{\ \alpha_{a,b,c}\circ -\ }
 \Hom(d,a\otimes(b\otimes c)).
\]
A basis of the source consists of the left-associated trees in
which we first split $d$ into $n,c$ and then $n$ into $a,b$.
A basis of the target consists of the right-associated trees in
which we first split $d$ into $a,m$ and then $m$ into $b,c$.
The two bases are indexed, respectively, by
\[
 \begin{array}{lll}
 (n,\mu,\nu), & 1\le\mu\le N_{ab}^n, & 1\le\nu\le N_{nc}^d,\\
 (m,\kappa,\lambda), & 1\le\kappa\le N_{bc}^m, &
                         1\le\lambda\le N_{am}^d .
 \end{array}
\]
Here and below, an intermediate label ranges over those elements of
$L$ for which both triples at the adjacent vertices are admissible.
The first two diagrams show the splitting trees. The third shows a
positive crossing applied to a splitting of $c$ into $a,b$.
We omit the arrows in these three diagrams. All strands point down.
\begin{center}
\begin{tikzpicture}[ribbon picture]
 \foreach \off in {0,132}{
   \begin{scope}[shift={(\off,0)}]
    \node at (-32,64) {$a$}; \node at (0,64) {$b$}; \node at (32,64) {$c$};
    \node at (0,-8) {$d$};
    \draw (0,0)--(0,12);
    \fill[ink] (0,12) circle (1.8pt);
   \end{scope}}
 \draw (-32,57)--(-32,52)--(-16,35)--(0,52)--(0,57);
 \draw (-16,35)--(0,12)--(32,44)--(32,57);
 \fill[ink] (-16,35) circle (1.8pt);
 \node[teal] at (-25,33) {$\mu$};
 \node[teal] at (-9,10) {$\nu$};
 \node at (0,26) {$n$};
 \node at (0,-24) {Column $(n,\mu,\nu)$};
 \begin{scope}[shift={(132,0)}]
   \draw (0,57)--(0,52)--(16,35)--(32,52)--(32,57);
   \draw (-32,57)--(-32,44)--(0,12)--(16,35);
   \fill[ink] (16,35) circle (1.8pt);
   \node[teal] at (25,33) {$\kappa$};
   \node[teal] at (9,10) {$\lambda$};
   \node at (0,26) {$m$};
   \node at (0,-24) {Row $(m,\kappa,\lambda)$};
 \end{scope}
 \begin{scope}[shift={(264,0)}]
   \draw (0,0)--(0,10) (-19,27)--(0,10)--(19,27);
   \braid[width=38pt,height=24pt,border height=3pt,gap=.075]
     at (-19,57) s_1^{-1};
   \fill[ink] (0,10) circle (1.8pt);
   \node[teal] at (-9,8) {$\mu$};
   \node at (-19,64) {$b$}; \node at (19,64) {$a$};
   \node at (-27,28) {$a$}; \node at (27,28) {$b$};
   \node at (0,-8) {$c$};
   \node at (0,-24) {Column $\mu$ of $R^{ba}_c$};
 \end{scope}
\end{tikzpicture}
\end{center}

As in \cite[Theorem~3.54 and Remark~3.56]{CRW}, the right-associated
splitting trees form the reference basis. In $F^{abc}_d$ a column
$(n,\mu,\nu)$ labels a left-associated tree and a row $(m,\kappa,\lambda)$
labels a right-associated tree. Explicitly,
\begin{align*}
 \alpha_{a,b,c}(v^{ab}_{n,\mu}\otimes\id_c)v^{nc}_{d,\nu}
 &=\sum_{m,\kappa,\lambda}
    F^{abc}_{d;(m,\kappa,\lambda)(n,\mu,\nu)}
    (\id_a\otimes v^{bc}_{m,\kappa})v^{am}_{d,\lambda},\\
 c_{a,b}\,v^{ab}_{c,\mu}
 &=\sum_\nu (R^{ba}_c)_{\nu\mu}\,v^{ba}_{c,\nu}.
\end{align*}
The superscripts of $R$ give the \emph{output} order. With inputs $a,b$
the negative crossing has matrix $(R^{ab}_c)^{-1}$.
These formulas reduce to \cite[Eqs.~(1.12), (1.53)--(1.54)]{CRW}
for multiplicity-free fusion.

Fix the labeled fusion rules $(L,\mathbf N)$ with unit $\one$ and
$\mathbf N=(N_{ab}^c)$. The chosen bases identify $V_c^{ab}$ with
$\CC^{N_{ab}^c}$, so the rules determine all block sizes in
\[
 F^{abc}_d:\bigoplus_n V_n^{ab}\otimes V_d^{nc}
     \longrightarrow\bigoplus_m V_m^{bc}\otimes V_d^{am},
 \qquad R^{ba}_c:V_c^{ab}\longrightarrow V_c^{ba}.
\]
Fixing the intermediate labels $m,n$ gives the $(m,n)$ block of
$F^{abc}_d$, which we regard as a tensor in
\[
 V_m^{bc}\otimes V_d^{am}\otimes (V_n^{ab})^*\otimes (V_d^{nc})^* .
\]
For each admissible $(a,b;c)$, the matrix $R^{ba}_c$ consists of a
single block in $V_c^{ba}\otimes (V_c^{ab})^*$.

We use the fixed bases to identify $V_a^{\one a}$, $V_a^{a\one}$
and their duals with $\CC$. We call these factors \emph{unit factors}
and suppress them in each tensor product. For instance, if
$b,c\ne\one$ and $N_{bc}^d>0$, the only intermediate labels for
$F_d^{\one bc}$ are $n=b$ and $m=d$. Its block space becomes
\[
 V_d^{bc}\otimes V_d^{\one d}\otimes (V_b^{\one b})^*
             \otimes (V_d^{bc})^*
 \cong V_d^{bc}\otimes (V_d^{bc})^*\cong\End(V_d^{bc}).
\]
We retain this block even when $N_{bc}^d=1$.

Let us determine which blocks consist entirely of unit factors.
For $R_c^{ba}$ this happens precisely when $a$ or $b$ is the unit.
For $F_d^{abc}$ at least two of $a,b,c$ must be the unit. Indeed,
one of $a,b$ must be the unit at the vertex $(a,b;n)$. If exactly
one is the unit, then $n$ is the other label, so $c=\one$ at the
vertex $(n,c;d)$. Conversely, if at least two of $a,b,c$ are the
unit, all four vertices have a unit input. In each case the block
is the entire $1\times1$ matrix. By the unit axioms and our choice
of bases, its only entry is $1$. The same holds for its inverse.

In addition to $F,R$, we introduce two families of matrices
$F^{-1},R^{-1}$ with the respective sources and targets interchanged.
Thus the $(n,m)$ block of $(F^{abc}_d)^{-1}$ maps
$V_m^{bc}\otimes V_d^{am}$ to $V_n^{ab}\otimes V_d^{nc}$, and
the single block of $(R^{ba}_c)^{-1}$ maps $V_c^{ba}$ to $V_c^{ab}$.
In all four families we omit the blocks consisting entirely of unit
factors. Let $I$ index the remaining blocks and let $\mathcal X_\beta$
be the block space for $\beta\in I$. Our ambient affine space is
the direct sum
\[
 \mathcal X=\mathcal X(L,\mathbf N)
           =\bigoplus_{\beta\in I}\mathcal X_\beta .
\]
Whenever we write the full matrices, each omitted entry is
understood to be $1$. In particular, $R_{\one}^{\one\one}$ is
the constant $1$ on $\mathcal X$. In rank one all blocks are
omitted and $\mathcal X$ consists of a single point.

The entries of the retained blocks of $F,R,F^{-1},R^{-1}$ are
independent coordinates on $\mathcal X$. If $y\in\mathcal X$
comes from a braided fusion category over $\CC$, the matrices
at $y$ satisfy the following conditions.

\emph{Unit equations.} With the unit factors suppressed, we have
\[
 F_d^{\one ab}=F_d^{a\one b}=F_d^{ab\one}=\id_{V_d^{ab}},
 \qquad R_a^{a\one}=R_a^{\one a}=1 .
\]
The first set of equations holds for every admissible $(a,b;d)$
and the second for every $a\in L$. In particular, the block
$F_d^{\one bc}$ above ranges over $\End(V_d^{bc})$ on $\mathcal X$,
but the unit equations require it to be the identity.

\emph{Inverse equations.} For each full $F$- or $R$-matrix
$M:U\to W$, the corresponding matrix $M^{-1}:W\to U$ of formal
inverse entries satisfies
\[
 M^{-1}M=\id_U,\qquad MM^{-1}=\id_W .
\]
It is important to impose these equations on the full matrices
since individual blocks can be rectangular.

\emph{Pentagon and hexagon equations.} We write these equations
in terms of the maps $\alpha$ and $c$ represented by $F$ and $R$,
respectively. For simple objects $X,Y,Z,W$, the pentagon equates
the two composites from $((X\otimes Y)\otimes Z)\otimes W$ to
$X\otimes(Y\otimes(Z\otimes W))$,
\[
 \alpha_{X,Y,Z\otimes W}\,\alpha_{X\otimes Y,Z,W}
 =(\id_X\otimes\alpha_{Y,Z,W})\,\alpha_{X,Y\otimes Z,W}\,
   (\alpha_{X,Y,Z}\otimes\id_W).
\]
The two hexagons express braiding with a tensor product in terms
of successive braidings with its factors,
\begin{align*}
 \alpha_{Y,Z,X}\,c_{X,Y\otimes Z}\,\alpha_{X,Y,Z}
 &=(\id_Y\otimes c_{X,Z})\,\alpha_{Y,X,Z}\,(c_{X,Y}\otimes\id_Z),\\
 \alpha^{-1}_{Z,X,Y}\,c_{X\otimes Y,Z}\,\alpha^{-1}_{X,Y,Z}
 &=(c_{X,Z}\otimes\id_Y)\,\alpha^{-1}_{X,Z,Y}\,(\id_X\otimes c_{Y,Z}).
\end{align*}
See \cite[Definitions~3.6 and~3.38]{CRW}. In the splitting tree
bases each move acts on the indicated part of the tree and leaves
the remaining multiplicity indices unchanged. Thus the entries of
each composite are sums of products of matrix entries, where we
sum over intermediate labels and multiplicity indices.

\emph{Rigidity.} For each $a\in L$, the fusion rules determine
the label $\bar a$ by $N_{ab}^{\one}=N_{ba}^{\one}=\delta_{b,\bar a}$
for $b\in L$. In each of the following matrices the row and column
with intermediate label $\one$ are unique. Suppressing their
multiplicity indices, put
\[
 r_a(y)=F^{a\bar a a}_{a;\one\one},\qquad
 s_a(y)=\big((F^{\bar a a\bar a}_{\bar a})^{-1}\big)_{\one\one}.
\]
The rigidity condition is
\begin{equation}\label{eq:rigiditycriterion}
 r_a(y)=s_a(y)\ne0\qquad\text{for every }a\in L.
\end{equation}
See \cite[Eqs.~(1.21)--(1.23)]{CRW}. In particular,
$r_{\one}=s_{\one}=1$. For $a\ne\one$ both entries are retained
since the vertices $(a,\bar a;\one)$ and $(\bar a,a;\one)$ have
nonunit inputs.

Conversely, it is folklore that any point $y\in\mathcal X$
satisfying these conditions gives rise to a braided fusion
category over $\CC$ with the prescribed labeled fusion rules.
For the construction of the fusion category and its braiding
with different conventions, see \cite[Proposition~3.7 and the
proof of Proposition~3.12(ii)]{DHW}.

Since $L$ is finite, restoring the omitted entries as $1$ gives
a finite system of polynomial equations on $\mathcal X$ with
integer coefficients, together with the nonvanishing conditions
$r_a(y)\ne0$.

A \emph{gauge transformation} is a simultaneous change of the chosen
splitting bases. We treat the spaces $V_c^{ab}$ for distinct ordered
triples $(a,b;c)$ as separately labeled copies, even when the
underlying vector spaces coincide. Thus we may choose their bases
independently, subject to our convention on the unit. The gauge
group is
\[
 \ch=\ch(L,\mathbf N)=
 \prod_{\substack{a,b\ne\one,\ c\in L\\ N_{ab}^c>0}}\GL(V_c^{ab}).
\]
For $u\in\ch$ denote the corresponding matrix on $V_c^{ab}$ by
$u^c_{ab}$ and set $u^c_{ab}=\id$ on unit inputs. For a fixed
triple, write the splitting basis as a row $v$ and the dual
fusion basis as a column $w$. The bases transform by
\[
 v\longmapsto v u^c_{ab},\qquad w\longmapsto (u^c_{ab})^{-1}w.
\]
Put
\[
 U_L=\bigoplus_n u^n_{ab}\otimes u^d_{nc},\qquad
 U_R=\bigoplus_m u^m_{bc}\otimes u^d_{am}.
\]
Changing the bases of the two trees and of the two splittings
related by a crossing gives
\begin{align*}
 F&\longmapsto U_R^{-1}F U_L,
 & F^{-1}&\longmapsto U_L^{-1}F^{-1}U_R,\\
 R^{ba}_c&\longmapsto (u^c_{ba})^{-1}R^{ba}_c u^c_{ab},
 & (R^{ba}_c)^{-1}&\longmapsto (u^c_{ab})^{-1}(R^{ba}_c)^{-1}u^c_{ba}.
\end{align*}
Since the changes of bases on unit inputs are trivial, these
formulas fix the omitted entries and define a linear right action
$x\mapsto x\cdot u$ of $\ch$ on $\mathcal X$. Thus restoring the
omitted entries commutes with a gauge transformation. The formulas
specialize to \cite[Eqs.~(1.79)--(1.80)]{CRW} in the
multiplicity-free case.

Suppose two categories with the same labeled fusion rules give
points $x$ and $x'=x\cdot u$. Write $F,R$ for the matrices at $x$
and $F',R'$ for those at $x'$. On the labeled skeleta take the
identity functor $T$ from the category at $x$ to the one at $x'$.
Give $T$ the tensor structure
\[
 J_{a,b}:T(a)\otimes T(b)\longrightarrow T(a\otimes b)
\]
acting by $u^c_{ab}$ on the multiplicity space of $c$.
The unit conditions hold since the changes on unit inputs are
trivial. The compatibility conditions for the associator and the
braiding are, respectively,
\[
 FU_L=U_R F',\qquad R^{ba}_c u^c_{ab}=u^c_{ba}(R')^{ba}_c .
\]
These are precisely the change of basis formulas above. Thus $T$
is a braided equivalence fixing the labels. If the twists on the
simple objects agree as well, $T$ is ribbon.

\subsection{Complete contractions}\label{sec:contractions}

We first describe how to pair the indices of the matrices so that
the changes of bases cancel. Recall that a linear map $B:U\to W$
is a tensor in $W\otimes U^*$. Thus an output of a block contributes
a vector factor and an input contributes a dual factor.

Let $z$ be the column of coordinates of a fixed splitting in
$V_c^{ab}$ with respect to the basis row $v$ of
Section~\ref{sec:matrices}. Since
\[
 vz=(v u^c_{ab})\big((u^c_{ab})^{-1}z\big),
\]
the coordinates transform by the inverse of the change of basis
matrix. Thus for a vector and a covector of type $(a,b;c)$ the
coordinate changes are
\[
 z\longmapsto (u^c_{ab})^{-1}z,\qquad
 \lambda\longmapsto\lambda\circ u^c_{ab}.
\]
Hence the pairing $\lambda(z)$ is gauge invariant.

It is useful to distinguish these factors from the maps used to
compute a matrix entry. If $\{e_j\}$ is a basis of $U$ and
$\{f^i\}$ is the basis of $W^*$ dual to a chosen basis of $W$,
then $B_{ij}=f^i(B e_j)$. In a block of $F$ or $R$, each column
index specifies a splitting that evaluates an input covector, and
each row index specifies a dual fusion that extracts an output
coordinate. We will use this observation in
Section~\ref{sec:matrixdiagrams}.

\begin{definition}\label{def:contraction}
Write $x=(x_\beta)_{\beta\in I}$ for a point of $\mathcal X$.
Fix a tuple $(\beta_1,\ldots,\beta_r)\in I^r$, allowing repetitions.
The block indices fix all simple labels, including the intermediate
ones. In $\mathcal X_{\beta_1}\otimes\cdots\otimes\mathcal X_{\beta_r}$,
with the unit factors suppressed, choose a pairing $\mathcal P$
of the vector factors with dual factors of the same ordered type
$(a,b;c)$ so that every factor belongs to exactly one pair.
Let $\operatorname{contr}_{\mathcal P}$ be the linear map to $\CC$
obtained by applying the evaluation
$(V_c^{ab})^*\otimes V_c^{ab}\to\CC$ to each pair.
The polynomial function
\[
 C:\mathcal X\longrightarrow\CC,\qquad
 C(x)=\operatorname{contr}_{\mathcal P}
       (x_{\beta_1}\otimes\cdots\otimes x_{\beta_r})
\]
is called a \emph{complete contraction} of degree $r$. For $r=0$
we obtain the \emph{empty contraction}, the constant function $1$.
\end{definition}

In coordinates, we assign an independent index to each pair of
type $(a,b;c)$ and sum it from $1$ to $N_{ab}^c$. Here
$a,b\ne\one$, but we allow $c=\one$. Even when $N_{ab}^c=1$,
the basis of $V_c^{ab}$ can be rescaled, so we still pair its
index. For distinct nonunit labels $a,b$ the spaces $V_c^{ab}$
and $V_c^{ba}$ have the same dimension, but their bases can be
changed independently. Hence a factor $V_c^{ab}$ cannot be
paired with $(V_c^{ba})^*$.

\begin{example}\label{ex:twoR}
Let $R=R_c^{aa}\in\End(V_c^{aa})$, with $a\ne\one$ and $N_{aa}^c>0$.
Recall that $\Tr$ denotes the ordinary trace.
For $R\otimes R$ we may pair the output of each copy with its own
input, or with the input of the other copy. These two pairings give,
respectively,
\[
 \sum_{\mu,\nu}R_{\mu\mu}R_{\nu\nu}=(\Tr R)^2,
 \qquad
 \sum_{\mu,\nu}R_{\mu\nu}R_{\nu\mu}=\Tr(R^2).
\]
\end{example}

\begin{example}\label{ex:bond}
Put $U=V_b^{ab}$ and $W=V_b^{bc}$, both nonzero. The block of $F_b^{abc}$
with both intermediate labels equal to $b$ is a map
\[
 B:U\otimes W\longrightarrow W\otimes U .
\]
Pair the $U$ output with the $U$ input and the $W$ output with the $W$
input, omitting any unit factors. With the unique index $1$ at
each unit factor, a column $(b,\mu,\nu)$ corresponds to the row
$(b,\nu,\mu)$.
Let $\operatorname{flip}:W\otimes U\to U\otimes W$ be the usual
symmetry of vector spaces. Denote the resulting contraction by
$I_{abc}$. Then
\[
 I_{abc}=\Tr(\operatorname{flip}\circ B)
  =\sum_{\mu=1}^{N_{ab}^b}\sum_{\nu=1}^{N_{bc}^b}
       F^{abc}_{b;(b,\nu,\mu)(b,\mu,\nu)} .
\]
This is Bonderson's invariant \cite[Eq.~(44)]{Bon}. If $a=\one$,
then $U=\CC$ and the formula reduces to the trace on $W$. Similarly,
if $c=\one$, it reduces to the trace on $U$. Since the associator
with a unit argument is the identity in our convention, we obtain
for any braided fusion category
\[
 I_{\one bc}=N_{bc}^b,\qquad I_{ab\one}=N_{ab}^b.
\]
If $a=c=\one$, the block is omitted and $I_{\one b\one}=1$ is
the empty contraction. We will recover $I_{abc}$ from a single
five-component link in Section~\ref{sec:bond}.
\end{example}

\subsection{Invariant polynomials}\label{sec:invariants}

Every complete contraction is invariant under $\ch$ by construction.
Conversely, the first fundamental theorem of invariant theory
for general linear groups
and polarization give the following result. See also
\cite[Theorem~IV.23 and Lemma~IV.26]{LW} for products of general
linear groups.

\begin{proposition}\label{prop:spanning}
Every $\ch$-invariant polynomial on $\mathcal X$ is a finite linear
combination of complete contractions.
\end{proposition}

\begin{proof}
Since $\ch$ acts linearly on $\mathcal X$, the homogeneous parts of an
invariant polynomial are invariant. The constant term is a multiple of
the empty contraction. Let $f$ be homogeneous of degree $r>0$.
For $x_1,\ldots,x_r\in\mathcal X$ define
\[
 \widehat f(x_1,\ldots,x_r)
 =\frac{1}{r!}\,[t_1\cdots t_r]\,
    f(t_1x_1+\cdots+t_rx_r),
\]
where the brackets extract the coefficient of the indicated monomial.
Each term contributing to this coefficient uses exactly one coordinate
from each $x_i$, so $\widehat f$ is multilinear. Permuting the pairs
$(t_i,x_i)$ shows symmetry. For $u\in\ch$, linearity of the action
and invariance of $f$ give
\[
 f\left(\sum_i t_i(x_i\cdot u)\right)
 =f\left(\left(\sum_i t_ix_i\right)\cdot u\right)
 =f\left(\sum_i t_ix_i\right).
\]
Comparing coefficients shows that $\widehat f$ is $\ch$-invariant.

On the diagonal, $f((t_1+\cdots+t_r)x)=(t_1+\cdots+t_r)^r f(x)$.
The coefficient of $t_1\cdots t_r$ is $r!f(x)$, so
$\widehat f(x,\ldots,x)=f(x)$. Our normalization divides the
polarization of \cite[\S4.4]{KP} by $r!$.

For instance, take $R=R_c^{aa}$ in Example~\ref{ex:twoR} with
$N_{aa}^c=2$. The gauge group acts on $R$ by conjugation, so
$f(R)=\det R$ is invariant. Its polarization is
\[
 \widehat f(A,B)=\tfrac12[st]\det(sA+tB)
 =\tfrac12\big(\Tr A\,\Tr B-\Tr(AB)\big).
\]
Taking $A=B=R$ in this formula expresses $\det R$ as the difference
of the two contractions in Example~\ref{ex:twoR} divided by $2$.

Recall the multilinear form of the first fundamental theorem
\cite[\S4.2]{KP}. For a finite-dimensional complex vector space $V$,
let $g\in\GL(V)$ act on $V$ and $V^*$, respectively, by $v\mapsto gv$ and
$\lambda\mapsto\lambda\circ g^{-1}$.
For $p,q\ge0$, an invariant
multilinear form $\ell:V^p\times(V^*)^q\to\CC$ vanishes if $p\ne q$.
If $p=q=m$, every such form is a linear combination of the pairings
\[
 (v_1,\ldots,v_m,\lambda_1,\ldots,\lambda_m)
 \longmapsto\prod_{i=1}^m\lambda_i(v_{\sigma(i)}),
 \qquad \sigma\in S_m .
\]
Scalar matrices $z\id_V$ give the factor $z^{p-q}$, proving the vanishing.
The assertion about spanning holds even when $m>\dim V$, in which
case the pairings are linearly dependent. See also \cite{Weyl}.

We now apply this result to each factor of the gauge group.
Write $x=\sum_{\beta\in I}x_\beta$ according to the block
decomposition of Section~\ref{sec:matrices}. Multilinearity gives
\[
 f(x)=\widehat f(x,\ldots,x)
     =\sum_{\beta_1,\ldots,\beta_r\in I}
       \widehat f(x_{\beta_1},\ldots,x_{\beta_r}).
\]
Fix a tuple $(\beta_1,\ldots,\beta_r)$ of block indices, allowing
repetitions. Recall from Section~\ref{sec:matrices} that $U_L$ and
$U_R$ are block diagonal with respect to the intermediate labels.
Thus a gauge transformation preserves each block space of $F$ and
$F^{-1}$. The formulas for $R$ and $R^{-1}$ likewise preserve each
of their block spaces. Hence the diagonal action of $\ch$ preserves
the product
\[
 \mathcal X_{\beta_1}\times\cdots\times\mathcal X_{\beta_r}.
\]
Since $\widehat f$ is invariant on $\mathcal X^r$, its restriction
to this product is invariant under the same action.

Evaluate this restriction on pure tensors in the $r$ block spaces.
The result is multilinear in the individual vector and covector
arguments. Group these arguments by their ordered types
$\tau=(a,b;c)$ and put $V_\tau=V_c^{ab}$. Since we have suppressed
the unit factors, every type that occurs has $a,b\ne\one$ and
corresponds to a factor $\GL(V_\tau)$ of $\ch$. This factor acts
only on arguments of type $\tau$, by the formulas above with
$g=(u^c_{ab})^{-1}$.
Let $H_\tau$ be the space of multilinear forms on the arguments
of type $\tau$. The restriction thus belongs to
\[
 \left(\bigotimes_\tau H_\tau\right)^{\ch}
 =\bigotimes_\tau H_\tau^{\GL(V_\tau)} .
\]
To see the equality, fix $\tau$ and expand in a basis of the other
factors. Each coefficient in $H_\tau$ must be $\GL(V_\tau)$-invariant.
Repeat for each type. By the first fundamental theorem, the
invariant space for a type is zero unless the numbers of vector
and covector arguments agree. When they agree, the pairings span
that space. Taking products over the types amounts to choosing
pairings $\mathcal P$ as in Definition~\ref{def:contraction}.
Since pure tensors span each block space, there are scalars
$a_{\mathcal P}\in\CC$ such that
\[
 \widehat f(y_1,\ldots,y_r)
 =\sum_{\mathcal P} a_{\mathcal P}\,
   \operatorname{contr}_{\mathcal P}(y_1\otimes\cdots\otimes y_r)
\]
for independent arguments $y_i\in\mathcal X_{\beta_i}$. Now set
$y_i=x_{\beta_i}$ for each $i$. In particular, if $\beta_i=\beta_j$,
we substitute the same block in both positions. Each pairing
then gives a complete contraction evaluated at $x$. Summing over
all tuples of block indices proves the assertion.
\end{proof}

\begin{remark}
For fixed fusion rules, Hagge and Titsworth study the gauge
orbits of the $F$-matrices and the further quotient by relabelings
preserving the fusion rules \cite[Theorems~1.1 and~1.5]{HT}.
In the multiplicity-free case their use of invariant rational
monomials requires keeping track of the zero patterns of the
$F$-matrices \cite[Theorems~1.2--1.3 and Corollary~3.20]{HT}.
Including the entries of the inverse matrices in $\mathcal X$
allows us to use polynomial contractions for arbitrary multiplicities.
\end{remark}

\subsection{Closed gauge orbits and separation}\label{sec:separation}

By Proposition~\ref{prop:spanning}, two points of $\mathcal X$
agree on all complete contractions if and only if they agree on
all invariant polynomials. To see why the closure of an orbit
enters the problem, recall that the Zariski closed subsets of
$\mathcal X$ are the common zero sets of families of polynomials
in $\CC[\mathcal X]$. The Zariski closure $\ol S$ of a subset $S$ is
the common zero set of all polynomials vanishing on $S$. In
particular, every polynomial identity on $S$ holds on $\ol S$.
If $\mathcal O_x$ denotes the orbit of $x$ under $\ch$, an invariant
polynomial $f$ takes the constant value $f(x)$ on $\mathcal O_x$
and hence also on its closure. Thus, if two orbit closures intersect,
no invariant polynomial can distinguish the two orbits.

Here we see the advantage of including the entries of the inverse
matrices as separate coordinates. The condition $\det F\ne0$ is
open and by itself need not persist on taking a closure. The inverse
equations of Section~\ref{sec:matrices} are polynomial and hence
guarantee that $F$ remains invertible. The same holds for $R$.

To prove that the gauge orbits of braided fusion categories are
closed, we will compare their dimensions with those of the orbits
in their boundaries. We first recall the facts about algebraic
group actions that we need.

By Section~\ref{sec:matrices}, each entry of $y\cdot u$ is a
polynomial in the entries of $y$, the gauge matrices $u^c_{ab}$
and their inverses. Recall that $A^{-1}=\operatorname{adj}(A)/\det A$.
Thus each entry of $A^{-1}$ is a quotient of polynomials whose
denominator never vanishes on the general linear group. Hence
matrix inversion is regular on this group. It follows that the
action map $\mathcal X\times\ch\to\mathcal X$, $(y,u)\mapsto y\cdot u$,
is a morphism of algebraic varieties, i.e., the action is algebraic.

For $y\in\mathcal X$, let $\ch_y=\{u\in\ch:y\cdot u=y\}$ be the
stabilizer of $y$. By \cite[Proposition~1.11]{Brion}, the orbit
$\mathcal O_y$ is open in its Zariski closure and
\[
 \dim\mathcal O_y=\dim\ch-\dim\ch_y.
\]
By the same proposition, the \emph{boundary} of $\mathcal O_x$,
defined as $\ol{\mathcal O_x}\setminus\mathcal O_x$, is a union
of orbits of strictly smaller dimension. Since $\dim\ch$ is fixed,
we obtain
\[
 y\in\ol{\mathcal O_x}\setminus\mathcal O_x
 \quad\Longrightarrow\quad
 \dim\mathcal O_y<\dim\mathcal O_x
 \quad\Longrightarrow\quad
 \dim\ch_y>\dim\ch_x .
\]
We will show that all braided fusion categories with the given
labeled fusion rules have gauge orbits of the same dimension.
It will then suffice to show that every point in the closure of
such an orbit again gives a braided fusion category.

\begin{lemma}\label{lem:orbitdimension}
Let $x\in\mathcal X$ be the point associated to a braided fusion
category over $\CC$ with the given labeled fusion rules. Then
\[
 \dim\ch_x=|L|-1,\qquad
 \dim\mathcal O_x=\dim\ch-|L|+1.
\]
\end{lemma}

\begin{proof}
By Section~\ref{sec:matrices}, each $u\in\ch_x$ gives a braided
tensor structure $J$ on the identity functor of the category at
$x$, with unit constraint equal to the identity. Conversely,
by semisimplicity and naturality, any such $J$ is determined by
the maps $J_{a,b}:a\otimes b\to a\otimes b$ on pairs of simple
objects. Write $u^c_{ab}=J^c_{ab}$ for the matrix of $J_{a,b}$
on the multiplicity space $V_c^{ab}$. The unit axioms give
$u^c_{ab}=\id$ if $a$ or $b$ is the unit. Compatibility with
the associator and the braiding gives
\[
 FU_L=U_R F,\qquad R^{ba}_c u^c_{ab}=u^c_{ba}R^{ba}_c .
\]
These are precisely the conditions for $u$ to fix $F$ and $R$,
and hence their inverses. Thus $u\in\ch_x$.

By \cite[Theorem~2.31]{ENO}, there are only finitely many such
structures up to tensor isomorphism. We compute the dimension of
each isomorphism class.

A natural automorphism $\eta$ of the identity functor is determined
by its values
$\eta_a=\lambda_a\id_a$ on simple objects, where
$\lambda_a\in\CC^\times$. Conversely, any such choice of scalars
defines a natural automorphism by acting on each copy of $a$ by
$\lambda_a$. For $J,J'\in\ch_x$, the automorphism $\eta$ is a
monoidal natural isomorphism from $(\id,J)$ to $(\id,J')$ if and
only if $\lambda_{\one}=1$ and
\[
 \eta_{a\otimes b}J_{a,b}=J'_{a,b}(\eta_a\otimes\eta_b).
\]
On the multiplicity space of $c$ this reads
\[
 \lambda_c J^c_{ab}=\lambda_a\lambda_b (J')^c_{ab}.
\]
By additivity it suffices to check these equations on simple
objects. Setting $\lambda_{\one}=1$, define the homomorphism
of algebraic groups
\[
 \rho:(\CC^\times)^{|L|-1}\longrightarrow\ch,\qquad
 (\lambda_a)_{a\ne\one}\longmapsto
 \left(\frac{\lambda_a\lambda_b}{\lambda_c}
                  \id_{V_c^{ab}}\right)_{a,b,c}.
\]
Thus $J$ and $J'$ are isomorphic if and only if
$J=J'\rho(\lambda)$ for some $\lambda\in(\CC^\times)^{|L|-1}$.

We claim that $\operatorname{im}\rho$ acts trivially on all of
$\mathcal X$. For $u=\rho(\lambda)$ the scalars on the two
splitting trees for $F^{abc}_d$ are
\[
 \frac{\lambda_a\lambda_b}{\lambda_n}
 \frac{\lambda_n\lambda_c}{\lambda_d}
 =\frac{\lambda_a\lambda_b\lambda_c}{\lambda_d}
 =\frac{\lambda_b\lambda_c}{\lambda_m}
  \frac{\lambda_a\lambda_m}{\lambda_d}.
\]
Hence $U_L$ and $U_R$ act by the same scalar, independently of
$n$ and $m$. Likewise, $u^c_{ab}$ and $u^c_{ba}$ act by the same
scalar $\lambda_a\lambda_b/\lambda_c$. The change of basis
formulas in Section~\ref{sec:matrices} therefore fix all four
families of matrices. In particular, every $J'\rho(\lambda)$
belongs to $\ch_x$, and the isomorphism class of $J'$ is exactly
the coset $J'\operatorname{im}\rho$.

It remains to show that $\ker\rho$ is finite.
If $\lambda\in\ker\rho$, then $\lambda_c=\lambda_a\lambda_b$
whenever $N_{ab}^c>0$, including the cases with a unit input.
By induction, $\lambda_c=\lambda_a^j$ whenever $c$ is a simple
summand of $a^{\otimes j}$. Since $\one$ is a direct summand of
$\bar a\otimes a$, every object $X$ is a direct summand of
$\bar a\otimes(a\otimes X)$. Thus $a\otimes X\ne0$ whenever
$X\ne0$, so all tensor powers of $a$ are nonzero. Among the
$|L|+1$ powers with $0\le j\le |L|$, two must have a simple
summand in common. If their exponents are $i<j$, then
$\lambda_a^i=\lambda_a^j$. Hence each $\lambda_a$ is a root of
unity of order at most $|L|$, so $\ker\rho$ is finite.

Now $(\CC^\times)^{|L|-1}$ acts on $\ch$ by right multiplication
through $\rho$. The orbit of the identity is $\operatorname{im}\rho$
and its stabilizer is $\ker\rho$. By the orbit dimension formula,
$\dim\operatorname{im}\rho=|L|-1$. Since $\ch_x$ is a finite
union of translates of this image, it also has dimension $|L|-1$.
Subtracting this from $\dim\ch$ gives the asserted dimension of
$\mathcal O_x$.
\end{proof}

\begin{lemma}\label{cl}
Let $x\in\mathcal X$ be the point associated to a braided fusion
category over $\CC$ with the given labeled fusion rules. Then
$\mathcal O_x$ is Zariski closed in $\mathcal X$.
\end{lemma}

\begin{proof}
Let $y\in\ol{\mathcal O_x}$. The unit, inverse, pentagon and
hexagon equations and the equalities $r_a=s_a$ of
Section~\ref{sec:matrices} hold on $\mathcal O_x$ since a change
of bases preserves the category. Being polynomial equations,
they hold at $y$ as well. It remains to check the nonvanishing
condition in \eqref{eq:rigiditycriterion}.

Fix $a\in L$ and let $u\in\ch$. Write
$u^{\one}_{a\bar a}=\xi$ and $u^{\one}_{\bar a a}=\xi'$. Since the
bases on unit inputs are fixed, the change of basis formula in
Section~\ref{sec:matrices} gives, for every $z\in\mathcal X$,
\[
 r_a(z\cdot u)=\frac{\xi}{\xi'}r_a(z),\qquad
 r_{\bar a}(z\cdot u)=\frac{\xi'}{\xi}r_{\bar a}(z).
\]
Thus $r_a r_{\bar a}$ is an invariant polynomial. This includes
the case $a=\bar a$, when $\xi=\xi'$. It follows that
\[
 r_a(y)r_{\bar a}(y)=r_a(x)r_{\bar a}(x)\ne0
 \qquad\text{for every }y\in\ol{\mathcal O_x}.
\]
In particular, $r_a(y)=s_a(y)\ne0$ for every $a\in L$. Thus $y$
satisfies all the conditions of Section~\ref{sec:matrices} and
gives rise to a braided fusion category.

By Lemma~\ref{lem:orbitdimension},
\[
 \dim\mathcal O_y=\dim\ch-|L|+1=\dim\mathcal O_x.
\]
Since every orbit in the boundary of $\mathcal O_x$ has strictly
smaller dimension, the boundary is empty.
\end{proof}

We now show that complete contractions determine the braided
fusion category up to an equivalence inducing the given bijection
of labels.

\begin{proposition}\label{prop:reconstructioncriterion}
Let $\pi$ be a bijection of the simple labels of two braided fusion
categories over $\CC$ which identifies their fusion rules. If all
complete contractions agree under $\pi$, there is a braided
equivalence inducing $\pi$. If the categories are ribbon and
$\pi$ also preserves the twists, this equivalence is ribbon.
\end{proposition}

\begin{proof}
Relabel $\pi(a)$ in the second category by $a$. The common fusion
rules determine the unit and all block sizes. Thus we omit the
same blocks in both categories and obtain two points $x,x'$ of
the same affine space $\mathcal X(L,\mathbf N)$. By
Proposition~\ref{prop:spanning}, every $f\in\CC[\mathcal X]^{\ch}$
is a linear combination of complete contractions $C_j$. By
hypothesis,
\[
 f(x)=\sum_j\alpha_j C_j(x)=\sum_j\alpha_j C_j(x')=f(x').
\]

The gauge group $\ch$ is a product of general linear groups and
hence is reductive. It acts algebraically on $\mathcal X$, and
both $\mathcal O_x$ and $\mathcal O_{x'}$ are Zariski closed by
Lemma~\ref{cl}. Recall that invariant polynomials separate
distinct closed orbits of a reductive algebraic group acting on
an affine variety \cite[Theorem~1.24(v)]{Brion}. If the two
orbits were distinct, we could therefore choose an invariant
polynomial $P$ with $P(x)=0$ and $P(x')=1$ by subtracting a
constant and rescaling. Taking $f=P$ in the displayed equality
above gives the contradiction
\[
 0=P(x)=P(x')=1.
\]

Thus $x'=x\cdot u$ for some $u\in\ch$. Since $u$ fixes the
omitted entries, the same change of bases relates the full
matrices. The braided equivalence constructed in
Section~\ref{sec:matrices} sends the simple object labeled $a$
to the one originally labeled $\pi(a)$. If the categories are
ribbon and $\pi$ preserves the twists, then by naturality and
semisimplicity the equivalence preserves the twist on every
object and is therefore ribbon.
\end{proof}

\section{Recovering complete contractions from framed links}\label{sec:local}

In this section $\C$ is a modular tensor category. In view of
Propositions~\ref{prop:modulardata} and~\ref{prop:reconstructioncriterion},
it remains to recover the complete contractions from link invariants. A matrix
entry is easy to represent by a closed ribbon diagram if we allow
trivalent vertices. How can we remove these vertices? We first
consider one pair of vertices with a common index. We then show
how to arrange all the pairs in a complete contraction so that
the same calculation applies to each of them.

\subsection{Matrix entries as ribbon diagrams}\label{sec:matrixdiagrams}

Consider a column of $F^{abc}_d$. To extract its coefficient in a
given row, stack the fusion tree dual to that row above the splitting
tree of the column. The resulting endomorphism of the simple object
$d$ is the desired coefficient times $\id_d$. Closing the $d$ strand
takes the ribbon trace, so we obtain
\[
 F^{abc}_{d;(m,\kappa,\lambda)(n,\mu,\nu)}
 =\frac{1}{d_d}\tr_d\!\left(
 w^{d,\lambda}_{am}(\id_a\otimes w^{m,\kappa}_{bc})\,
 \alpha_{a,b,c}\,(v^{ab}_{n,\mu}\otimes\id_c)v^{nc}_{d,\nu}\right).
\]
Similarly, a positive crossing between a splitting and a fusion gives
\[
 (R^{ba}_c)_{\nu\mu}=\frac{1}{d_c}
         \tr_c\!\left(w^{c,\nu}_{ba}\,c_{a,b}\,v^{ab}_{c,\mu}\right).
\]
For $F^{-1}$ we exchange the two trees and use $\alpha^{-1}$.
For $(R^{ba}_c)^{-1}$ we start with the splitting into $b,a$
and apply $c_{a,b}^{-1}$ before fusing $a,b$ to $c$. In each case,
a column index is attached to a splitting and a row index to a
fusion. Suppressing a unit factor amounts to erasing the unit
strand and identifying the corresponding canonical vertex with
the identity. Each pair in Definition~\ref{def:contraction} thus
consists of a splitting and a fusion, possibly in different diagrams.

\subsection{The vacuum projector and meridians}\label{sec:vacuum}

We would like to move a splitting and its paired fusion next to
each other. To do this, we bend the $c$ strand at each vertex so
that the splitting has no inputs and the fusion has no outputs.
For a fixed type write $v_\mu=v^{ab}_{c,\mu}$, $w^\mu=w^{c,\mu}_{ab}$,
$A=a\otimes b$ and $Y=A\otimes\bar c$. Using the maps in
Figure~\ref{fig:generators}, set
\[
 U_\mu=(v_\mu\otimes\id_{\bar c})\cu_c:\one\to Y,\qquad
 V^\mu=\widetilde{\eu}_c(w^\mu\otimes\id_{\bar c}):Y\to\one .
\]
The inverse bends are
\begin{equation}\label{bends}
 v_\mu=(\id_A\otimes\eu_c)(U_\mu\otimes\id_c),\qquad
 w^\mu=(V^\mu\otimes\id_c)(\id_A\otimes\widetilde{\cu}_c).
\end{equation}
In the diagrams below, the three strands at each boundary are
colored by $a,b,c$ from left to right. The first two point down
and the third points up, so the corresponding object is
$Y=(a\otimes b)\otimes\bar c$.
We call $U_\mu$ a \emph{source} and $V^\mu$ a \emph{sink}.

By adjunction, the $U_\mu$ form a basis of $\Hom(\one,Y)$. On
composing a source and a sink we find
\[
 V^\mu U_\nu=\tr_c(w^\mu v_\nu)\id_\one
              =d_c\delta_{\mu\nu}\id_\one.
\]
Thus the basis dual to $U_\mu$ is $V^\mu/d_c$. Denote by $\vac(Y)$
the projection onto the direct sum of all copies of $\one$ in $Y$,
called the \emph{vacuum projector}. For any object $W$ and $x\in L$,
let $M_x(W)$ be the endomorphism of $W$ obtained by closing the $x$
strand on the right in $c_{x,W}c_{W,x}$. For $W=Y$ this gives a
zero-framed meridian around all three strands, oriented
from right to left in front of them. The following identity is a
special case of the killing property of the Kirby color
(see, e.g., \cite[Lemmas~2.46--2.47]{BB}). We include a proof to make
the normalization explicit.
\begin{equation}\label{project}
 \sum_\mu U_\mu V^\mu=d_c\vac(Y)
   =\frac{d_c}{D^2}\sum_{x\in L}d_x\,M_x(Y).
\end{equation}
\begin{center}
\begin{tikzpicture}[ribbon picture,baseline=0pt]
 \node at (0,0) {$\displaystyle\sum_\mu$};
 \node at (113,0) {$\displaystyle=$};
 \node at (158,0) {$\displaystyle\frac{d_c}{D^2}\sum_x d_x$};
 \foreach \x/\lab in {30/a,60/b,90/c,219/a,249/b,279/c}{
   \node at (\x,46) {$\lab$};
   \node at (\x,-46) {$\lab$};}
 \foreach \x in {30,60}{
   \draw (\x,-38)--(\x,-29)--(45,-16);
   \draw (45,16)--(\x,29)--(\x,38);}
 \draw (45,16)--(45,13) .. controls (45,0) and (90,0) .. (90,14)--(90,38);
 \draw (45,-16)--(45,-13) .. controls (45,0) and (90,0) .. (90,-14)--(90,-38);
 \foreach \y in {-16,16}{\fill[ink] (45,\y) circle (1.8pt);}
 \node[anchor=east] at (43,12) {$v_\mu$};
 \node[anchor=east] at (43,-12) {$w^\mu$};
 \begin{scope}[xshift=249pt]\threemeridian\end{scope}
 \foreach \x in {219,249,279}{\draw (\x,-38)--(\x,-16) (\x,16)--(\x,38);}
 \foreach \x/\dir in {30/<-,60/<-,90/->,219/<-,249/<-,279/->}{
    \draw[\dir] (\x,29)--(\x,38);
    \draw[\dir] (\x,-38)--(\x,-29);}
 \node[teal,right] at (292,0) {$x$};
\end{tikzpicture}
\end{center}

The first equality in \eqref{project} follows from the dual basis
calculation. For the second, let $z$ be a simple summand of $Y$.
Closing the $z$ strand and using cyclicity \eqref{eq:cyclicity}, we get
\[
 \tr_z(M_x(z))=\tr_{z\otimes x}(c_{x,z}c_{z,x})
              =H_{zx}=H_{xz}=\St_{\bar x z}.
\]
By Schur's lemma, $M_x(z)=(H_{xz}/d_z)\id_z$. By naturality with
respect to each inclusion $z\to Y$, $M_x(Y)$ acts by this scalar
on every copy of $z$. Since
\[
 \sum_x d_x H_{xz}=(H^2)_{\one z}=D^2\delta_{z,\one},
\]
the weighted sum $D^{-2}\sum_x d_x M_x(Y)$ acts as the identity
on every copy of $\one$ and vanishes on the other simple summands.
Note that there is no factor involving the multiplicity $N_{ab}^c$
in \eqref{project}.

\subsection{Separating and pairing trivalent vertices}\label{sec:pair}

Equation~\eqref{project} applies to the sum $\sum_\mu U_\mu V^\mu$
in $\End(Y)$. In a general contraction the two vertices may be in
different connected components, or the sink may occur above the
source with many other vertices in between. We first move all
sources to the bottom and all sinks to the top of the diagram.

A \emph{word} is an ordered list of signed colors. We use the same
notation for a word and its tensor product. A block crossing braids
two entire words. We write $\id$ for the identity on strands which
are left untouched.

\begin{lemma}\label{blocks}
Consider a closed ribbon diagram with empty lower and upper
boundaries. Its coupons occur in $q$ pairs
$U_j:\one\to Y_j$, $V_j:Y_j\to\one$, $1\le j\le q$.
We number the pairs by occurrence, even when their labels agree.
The source $U_j$ has no input strands and the sink $V_j$ has no
output strands. The output of $U_j$ and the input of $V_j$ have
the same signed word $Y_j$. The two coupons may lie at arbitrary
heights and in different connected components.
For $Y=Y_1\otimes\cdots\otimes Y_q$ there is a coupon-free tangle
$\tangle:Y\to Y$, independent of the morphisms labeling the coupons,
such that the diagram evaluates to
\[
 (V_1\otimes\cdots\otimes V_q)\,\tangle\,
 (U_1\otimes\cdots\otimes U_q).
\]
\end{lemma}
\begin{proof}
By an ambient isotopy, move the sources to the bottom of the
diagram and the sinks to the top, both in the order $1,\ldots,q$
from left to right. We can do this one coupon at a time by bringing
it in front of the diagram and moving it to its prescribed position,
carrying the attached ribbons as a block and preserving their order
and framings.

Cut just above the sources and just below the sinks. The intervening
tangle $\tangle:Y\to Y$ contains no coupons and retains all crossings
and twists introduced by the isotopy. Its construction is independent
of the morphisms labeling the coupons. Reading the diagram from
bottom to top gives the desired formula by framed isotopy invariance
(Section~\ref{sec:rt}).
\end{proof}

\subsection{Recovery of complete contractions}\label{sec:recovery}

Once the sources and sinks are arranged as in Lemma~\ref{blocks},
cyclicity of the ribbon trace brings each sink next to its paired
source. We can then apply \eqref{project} to each pair.

\begin{proposition}\label{recover}
Fix a tuple of blocks and a pairing as in Definition~\ref{def:contraction},
and let $C$ be the corresponding complete contraction. For any modular
tensor category $\C$ realizing the given labeled fusion rules, let
$x_\C\in\mathcal X$ be its point in the chosen bases. Then $C(x_\C)$
is a finite weighted sum of entries of the tensor of one oriented
framed link. The link diagram and fixed colors can be chosen
independently of $\C$, and the weights depend only on the quantum
dimensions of the simple objects.
\end{proposition}

\begin{proof}
Each retained block contributes at least one factor to be paired.
Thus only the empty contraction has no pairs. It is the evaluation
of the empty link.

Let $(\beta_1,\ldots,\beta_r)$ and $\mathcal P$ be the tuple of
blocks and the pairing defining $C$. Number the pairs from $1$
to $q$. For the $j$th pair of
type $(a_j,b_j;c_j)$, choose an index $1\le\mu_j\le N_{a_j b_j}^{c_j}$.
These indices vary independently, even when several pairs have the
same type.

For each fixed $\vec\mu=(\mu_1,\ldots,\mu_q)$, the corresponding
summand of $C(x_\C)$ is a product of $r$ matrix entries, one for
each occurrence of a block. Juxtapose the closed diagrams of
Section~\ref{sec:matrixdiagrams} for these entries. If $s_i$ labels
the strand closed in the $i$th diagram, we divide its evaluation by
$d_{s_i}$ to recover the entry. Erase the unit strands and canonical
vertices.

Use \eqref{bends} to express the splitting and fusion in the $j$th
pair in terms of a source $U_{j,\mu_j}$ and a sink $V_j^{\mu_j}$.
Their common signed word $((a_j,+),(b_j,+),(c_j,-))$ represents
$Y_j=(a_j\otimes b_j)\otimes\bar c_j$. If $c_j=\one$, omit the last
strand. The two vertices are already a source and a sink, so we take
$Y_j=a_j\otimes b_j$,
$U_{j,\mu_j}=v^{a_j b_j}_{\one,\mu_j}$ and
$V_j^{\mu_j}=w^{\one,\mu_j}_{a_j b_j}$.

Write
\[
 Y=\bigotimes_{j=1}^q Y_j,\qquad
 U_{\vec\mu}=\bigotimes_{j=1}^q U_{j,\mu_j},\qquad
 V^{\vec\mu}=\bigotimes_{j=1}^q V_j^{\mu_j}.
\]
Lemma~\ref{blocks} gives the same tangle $\tangle:Y\to Y$ for all
values of $\vec\mu$. Thus
\[
 C(x_\C)=\left(\prod_{i=1}^r d_{s_i}^{-1}\right)
          \sum_{\vec\mu}V^{\vec\mu}\tangle U_{\vec\mu}.
\]
By cyclicity \eqref{eq:cyclicity} applied to $\one$ and $Y$,
\[
 V^{\vec\mu}\tangle U_{\vec\mu}
 =\tr_Y(\tangle U_{\vec\mu}V^{\vec\mu}).
\]
Since $U_{\vec\mu}V^{\vec\mu}
=\bigotimes_{j=1}^q(U_{j,\mu_j}V_j^{\mu_j})$, we can sum over
each $\mu_j$ separately to obtain
\begin{equation}\label{cyclic}
 \sum_{\vec\mu}V^{\vec\mu}\tangle U_{\vec\mu}
  =\tr_Y\!\left(\tangle\,\bigotimes_{j=1}^q
          \left(\sum_{\mu_j}U_{j,\mu_j}V_j^{\mu_j}\right)\right).
\end{equation}
Applying \eqref{project} to each factor places a zero-framed
meridian around each word $Y_j$ at the input of $\tangle$. The
two boundary words agree, so closing corresponding strands
preserves their colors and orientations. Denote the resulting
oriented framed link by $\link$, the color of the $j$th meridian
by $x_j$ and the fixed colors of the other components by $\vec a$.
We obtain
\begin{equation}\label{weighted}
 C(x_\C)=
 \left(\prod_{i=1}^r d_{s_i}^{-1}\right)
 \left(\prod_{j=1}^q\frac{d_{c_j}}{D^2}\right)
 \sum_{x_1,\ldots,x_q\in L}\left(\prod_{j=1}^q d_{x_j}\right)
 \RT_\C(\link;\vec a,x_1,\ldots,x_q).
\end{equation}
The tuple of blocks and the pairing determine the diagrams and
their strand colors before we choose the category or the indices
$\vec\mu$. We can therefore use the same isotopy in Lemma~\ref{blocks}
and the same link $\link$ with fixed colors $\vec a$ for every
realization of the labeled fusion rules. All weights in
\eqref{weighted} are determined by the quantum dimensions, which
we recover from the zero-framed unknot.
\end{proof}

\section{Proof of Theorem~\ref{rec} and applications}\label{sec:separate}

We now combine the algebraic criterion of Section~\ref{sec:gauge}
with the recovery formula \eqref{weighted}.

\subsection{Proof of Theorem~\ref{rec}}

\begin{proof}
Let $\pi:L\to L'$ identify the link tensors of $\C$ and $\D$ on
all oriented framed links in $S^3$. Applying
Proposition~\ref{prop:modulardata} to the two framed unknots and
the Hopf link, we see that $\pi$ preserves the unit, duality, the
quantum dimensions, the twists and the fusion rules. In particular,
\[
 N_{ab}^c=(N')_{\pi(a),\pi(b)}^{\pi(c)}.
\]
Thus after relabeling by $\pi$, the two categories have the same
block sizes and the same unit factors. By Section~\ref{sec:matrices}
we omit the same blocks, and the remaining entries give points of
the same affine space $\mathcal X(L,\mathbf N)$ with the same
gauge group $\ch(L,\mathbf N)$.

For a given contraction, Proposition~\ref{recover} gives the same
link in both categories. The weights in \eqref{weighted} agree
since the dimensions agree. The summands agree by hypothesis after
reindexing the meridian colors by $\pi$. Thus all complete
contractions agree. By Proposition~\ref{prop:reconstructioncriterion}
there is a ribbon equivalence inducing $\pi$.

For fixed labeled fusion rules, the group $\ch$ is a product of
general linear groups and hence reductive. It follows that
$\CC[\mathcal X]^{\ch}$ is finitely generated
\cite[Theorem~1.24]{Brion}. By Proposition~\ref{prop:spanning},
we can express each member of a finite generating set as a finite
linear combination of complete contractions. Take one link from
\eqref{weighted} for each nonempty contraction occurring in these
expressions. Together with the two unknots and the Hopf link, these
links suffice. Indeed, agreement on them implies equality of the
generators, hence of all invariant polynomials and in particular
of all complete contractions.

Finally, fix the rank $r$. By \cite[Theorem~3.1]{BNRW}, there are
only finitely many modular tensor categories over $\CC$ of rank $r$
up to equivalence. In particular, they realize only finitely many
fusion rules. Fix a set of $r$ labels and take the union of the
finite collections above over all these rules and all their
labelings by this set.
Let $\link_r$ be the split union of the links in this collection,
with a fixed ordering of the components.

Suppose that $\pi$ identifies the two tensors of $\link_r$.
We would like to recover the tensor of each link by coloring all
other components by the unit. At this point, however, we do not
yet know that $\pi$ preserves the unit. To see that it does, note
that the tensor of a split union is the tensor product of the
individual tensors. Each factor is nonzero since its all-unit
entry is $1$. Equality of two nonzero pure tensors implies
proportionality of the corresponding factors. In particular, the
zero-framed unknot and the Hopf link give nonzero scalars
$\lambda,\mu$ such that
\[
 d'_{\pi(a)}=\lambda d_a,\qquad
 H'_{\pi(a),\pi(b)}=\mu H_{ab}.
\]
Taking $a=\one$ in the second equality, we obtain
\[
 H'_{\pi(\one),\pi(b)}=\mu H_{\one b}=\mu d_b
   =\frac{\mu}{\lambda}d'_{\pi(b)}
   =\frac{\mu}{\lambda}H'_{\one',\pi(b)} .
\]
Thus the rows of $H'$ indexed by $\pi(\one)$ and $\one'$ are
proportional. Since $H'$ is invertible, we have
$\pi(\one)=\one'$. We can now use the unit coloring outside each
factor, recovering equality of the individual tensors. The result
for fixed fusion rules completes the proof.
\end{proof}

\subsection{Constructing a single link from the fusion rules}\label{sec:finitelinks}

In the proof of Theorem~\ref{rec} we used finite generation of
the invariant ring to obtain a finite collection of links for
fixed fusion rules. We now show how to construct such a collection
and hence a single link, starting with the fusion rules alone.

\begin{proposition}\label{prop:constructlink}
There is an algorithm which, given labeled fusion rules
$(L,\mathbf N)$, constructs an oriented framed link
$\link_{\mathbf N}$ in $S^3$ with the following property.
Let $\C$ and $\D$ be modular tensor categories realizing these
fusion rules. If a bijection $\pi$ of their simple labels
identifies their tensors on $\link_{\mathbf N}$, then there is
a ribbon equivalence $F:\C\to\D$ inducing $\pi$.
\end{proposition}

\begin{proof}
If $N_{ab}^c\ne N_{ba}^c$ for some $a,b,c$, we return the zero-framed
unknot since no braided fusion category realizes these rules.

Otherwise, we use Derksen's algorithm \cite[\S5]{Derksen} to compute
a finite set of homogeneous generators of $\CC[\mathcal X]^{\ch}$.
Indeed, $\ch$ is a product of general linear groups over $\CC$,
hence linearly reductive \cite[Theorem~1.23]{Brion}. The left action
$u\cdot x=x\cdot u^{-1}$ has the same invariants as the right action
of Section~\ref{sec:matrices}. In the entries of the gauge matrices
and their inverses, the defining equations of $\ch$ and the entries
of this representation are polynomials over $\mathbb Z$ determined
by the labeled fusion rules.

To compute the Reynolds operator in each homogeneous degree, we
first find a basis of the invariant subspace and then the unique
$\ch$-equivariant projection onto it. In both steps the adjugate
formula and clearing denominators give polynomial identities in the
entries of the original gauge matrices alone. Since $\ch$ is Zariski
dense in the product of the corresponding matrix spaces, comparing
coefficients reduces both computations to linear algebra over $\mathbb Q$.

Let $d$ be the largest degree of the nonzero generators obtained
above, with $d=0$ if the invariant ring consists of constants.
By Proposition~\ref{prop:spanning}, each homogeneous generator is
a linear combination of complete contractions of the same degree.
Consequently, the complete contractions of degree at most $d$
generate $\CC[\mathcal X]^{\ch}$. We need not compute the linear
combinations. For each $1\le k\le d$, list all tuples of $k$ blocks
and all pairings in Definition~\ref{def:contraction}. This is a
finite list, and we keep the tuple and pairing even when different
choices give the same polynomial.

For each entry of the list, draw the matrix diagrams and bend
the vertices as in Proposition~\ref{recover}. Number the pairs by
reading the splitting indices from left to right through the tuple.
As in Lemma~\ref{blocks}, move the coupons one at a time in front
of the diagram, placing the sources at the bottom and the sinks at
the top in this order. Insert the meridians and close the tangle.
The quantum dimensions enter only in the weights in \eqref{weighted}.
Let $\link_{\mathbf N}$ be the split union of the resulting links,
the unknots of framings $0$ and $+1$, and the zero-framed positive
Hopf link, with a fixed ordering of the components.

Suppose $\pi$ identifies the two tensors of $\link_{\mathbf N}$.
As in the proof of Theorem~\ref{rec}, $\pi$ preserves the unit and
hence identifies the individual link tensors. By
Proposition~\ref{prop:modulardata}, $\pi$ preserves the fusion
rules, quantum dimensions and twists. After relabeling by $\pi$,
the weights in \eqref{weighted} therefore agree, so the two
categories agree on every contraction in our list. Since these
generate the invariant ring, all complete contractions agree.
Proposition~\ref{prop:reconstructioncriterion} now gives a ribbon
equivalence inducing $\pi$.
\end{proof}

\subsection{A five-component link for Bonderson's invariant}\label{sec:bond}

Bonderson \cite[p.~6]{Bon} asks whether all the gauge-invariant
information in the $F$-symbols of a unitary modular tensor category
can be recovered from link diagrams. He singles out the invariant
$I_{abc}$ of Example~\ref{ex:bond}. For $N_{ab}^b N_{bc}^b\ne0$,
it is given in our convention by
\begin{equation}\label{bonddef}
 I_{abc}=\sum_{\mu,\nu}
 F^{abc}_{b;(b,\nu,\mu)(b,\mu,\nu)} .
\end{equation}
Bonderson's diagram in \cite[Eq.~(44)]{Bon} is a closed ribbon
graph with four trivalent vertices. One pair of vertices carries
the index $\mu$ and the other carries $\nu$.
We apply Proposition~\ref{recover} to remove these vertices and
obtain an ordinary framed link with five components.

Bonderson lists the input tree first \cite[Eq.~(8)]{Bon}.
Thus his entry $[F_b^{abc}]_{(b,\mu,\nu),(b,\nu,\mu)}$ has
\emph{column} $(b,\mu,\nu)$ and \emph{row} $(b,\nu,\mu)$ here.
In Bonderson's unitary convention \cite[Eqs.~(2)--(3)]{Bon}, the
two vertices of each splitting tree contribute the same product
of normalization factors,
\[
 \left(\frac{d_b}{d_a d_b}\right)^{1/4}
 \left(\frac{d_b}{d_b d_c}\right)^{1/4}=(d_a d_c)^{-1/4}.
\]
The common factor cancels in the change of basis. To evaluate the
closed graph, however, we stack the fusion tree dual to the
right-associated tree above the left-associated splitting tree
and close the $b$ strand. The four vertices together contribute
$(d_a d_c)^{-1/2}$. Since closing the $b$ strand multiplies the
matrix entry by $d_b$, the coefficient of the graph in
\cite[Eq.~(44)]{Bon} is
\[
 \frac{1}{d_b}(d_a d_c)^{-1/2}
 =\frac{1}{\sqrt{d_a d_b^2 d_c}} .
\]
This comparison uses Bonderson's unitary convention. In the proof
below we use only bases dual with respect to composition.

To use the same link for all $a,b,c$, we keep both pairs of
vertices in \eqref{bonddef}, including those with a unit input.

Let $Y=a b\bar b$, $Z=b c\bar b$ and $B=b\bar b$. In each word
the last strand is colored by $b$ and points up. The other strands
point down. To compose the two splittings, we join the last strand
of $Y$ to the first strand of $Z$ by a cap. A cup supplies the
intermediate $b$ for the two fusions. Finally, passing $Z$ over $B$
puts the two words in the order $YZ$ required by the paired sinks.
Suppressing associators, we obtain the composite
\begin{equation}\label{bondtangle}
 \begin{aligned}
 YZ=a b\bar b b c\bar b
   &\xrightarrow{\ \id_{ab}\otimes\eu_b\otimes\id_{c\bar b}\ } a b c\bar b  \\
   &\xrightarrow{\ \id_{abc}\otimes\widetilde{\cu}_b\otimes\id_{\bar b}\ }
             a\, Z\, B\\
   &\xrightarrow{\ \id_a\otimes c_{Z,B}\ } YZ .
 \end{aligned}
\end{equation}
Write $\tangle_{44}$ for this composite. Place zero-framed meridians
around $Y$ and $Z$ at the input, then take the ribbon trace.
The resulting five-component link $\link_{44}$ is drawn in
Figure~\ref{fig:bond}.

\begin{proposition}\label{prop:bond}
Let $a,b,c$ be simple labels of a modular tensor category with
$N_{ab}^b N_{bc}^b\ne0$. Then
\begin{equation}\label{bondformula}
 I_{abc}=\frac{d_b}{D^4}\sum_{x,y\in L}d_xd_y\,
 \RT_{\C}(\link_{44};a,b,c,x,y).
\end{equation}
The sums over the two meridian colors are independent, even when
the two vertex types agree.
\end{proposition}

\begin{proof}
Use $Y,Z$ as subscripts for the vertex types $(a,b;b)$ and $(b,c;b)$,
respectively. The trace formula in Section~\ref{sec:matrixdiagrams}
gives
\[
 d_b I_{abc}=\sum_{\mu,\nu}\tr_b\!\left(
 w_Y^\mu(\id_a\otimes w_Z^\nu)\alpha_{a,b,c}
 (v_{Y,\mu}\otimes\id_c)v_{Z,\nu}\right).
\]
Bend the four vertices as in Section~\ref{sec:vacuum}. By the
first identity in \eqref{bends}, the cap in \eqref{bondtangle} gives
\[
 (\id_{ab}\otimes\eu_b\otimes\id_{c\bar b})
 (U_{Y,\mu}\otimes U_{Z,\nu})
 =\bigl(((v_{Y,\mu}\otimes\id_c)v_{Z,\nu})
       \otimes\id_{\bar b}\bigr)\cu_b .
\]
At the other end, naturality of the braiding gives
\[
 (\id_B\otimes V_Z^\nu)c_{Z,B}=V_Z^\nu\otimes\id_B .
\]
We can therefore apply $V_Z^\nu$ to $Z$ before the crossing.
Together with the cup in \eqref{bondtangle} this recovers $w_Z^\nu$
by the second identity in \eqref{bends}. The remaining $V_Y^\mu$
applies $w_Y^\mu$ and closes the $b$ strand, giving the ribbon
trace above. Thus the summand indexed by $\mu,\nu$ is
\[
 (V_Y^\mu\otimes V_Z^\nu)\,\tangle_{44}\,
 (U_{Y,\mu}\otimes U_{Z,\nu}).
\]
Summing over $\mu,\nu$ and applying \eqref{cyclic} and \eqref{project}
gives
\[
 d_b I_{abc}=d_b^2\tr_{YZ}\!\left(
       \tangle_{44}(\vac(Y)\otimes\vac(Z))\right).
\]
Expanding the two projectors contributes a factor $D^{-4}$ and
the two weights $d_x,d_y$. Dividing by $d_b$ gives
\eqref{bondformula}. If $a$ or $c$ is the unit, the corresponding
canonical splitting and fusion are both $\id_b$ and their index
has only one value. Keeping this pair thus leaves the evaluation
unchanged. When $a=c=\one$, this applies to both pairs and the
formula gives $I_{\one b\one}=1$.
\end{proof}

Proposition~\ref{prop:bond} answers Bonderson's question for the
invariant in \cite[Eq.~(44)]{Bon} by expressing the full complex
value of $I_{abc}$ as a weighted sum of entries of the tensor of
$\link_{44}$, even when fusion multiplicities occur. Once the unit
label is known, the same tensor gives all the weights in \eqref{bondformula}.
Coloring every component except the first meridian by the unit
leaves a zero-framed unknot, so
\[
 d_x=\RT_\C(\link_{44};\one,\one,\one,x,\one)
 \qquad\text{for every }x\in L.
\]
Bonderson also asks whether the modular data together with
the punctured-torus $S$-matrix determine all the gauge-invariant
information in the $F$-symbols \cite[p.~6]{Bon}. Our argument does
not address this second question.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[ribbon picture,yscale=.84]
 \foreach \x/\r/\h in {0/243/47,30/231/40,60/219/33,90/207/26,120/195/19,150/183/12}{
   \draw[rounded corners=9pt] (\x,186)--(\x,186+\h)--(\r,186+\h)
                            --(\r,-\h)--(\x,-\h)--(\x,0);}
 \foreach \x in {30,120}{
   \begin{scope}[shift={(\x,37)}]\threemeridian\end{scope}}
 \node[teal,left] at (-13,37) {$x$};
 \node[teal,right] at (163,37) {$y$};
 \foreach \x/\lab/\dir in {0/a/<-,30/b/<-,60/b/->,
                             90/b/<-,120/c/<-,150/b/->}{
   \draw (\x,0)--(\x,21);
   \draw[\dir] (\x,4)--(\x,15);
   \node[right] at (\x,10) {$\lab$};}
 \draw (0,53)--(0,186) (30,53)--(30,94) (150,53)--(150,94);
 \draw (60,53)--(60,59) .. controls (60,74) and (90,74) .. (90,59)--(90,53);
 \draw (120,53)--(120,59) .. controls (120,84) and (60,69) .. (60,94);
 \draw (90,94) .. controls (90,80) and (120,80) .. (120,94);
 \braid[width=30pt,height=21pt,border height=4pt,control factor=.38,
        gap=.095] at (30,186)
   s_2^{-1} s_3^{-1}-s_1^{-1} s_4^{-1}-s_2^{-1} s_3^{-1};
\end{tikzpicture}
\caption{The link $\link_{44}$ with the blackboard framing.
The block $Z$ passes over $B$.}\label{fig:bond}
\end{figure}

\clearpage
\part{The number of components of a distinguishing link}\label{part:components}

For the group $G$ we construct in Theorem~\ref{counter}, the
abelianization is a vector space $V$ of dimension $3n$ over
$\FF_p$. A simple object of either $\C_0=\Zc(\VEC_G)$ or
$\C_\omega=\Zc(\VEC_G^\omega)$ is supported on a conjugacy class
of $G$, whose elements all have the same image in $V$. Thus each
component of a link colored by simple objects contributes one
vector to $V$. Fewer than $3n$ such vectors span a proper subspace.

Both assertions of Theorem~\ref{counter} depend on the same
linear map. In Section~\ref{sec:space} we construct a Jacobi map
$\Jac:\Lambda^3 V\to V\otimes W$ for a suitable space $W$.
It has a nonzero kernel, but its restriction to $\Lambda^3 U$
is injective for every proper subspace $U$ of $V$. We choose
$0\ne\tau\in\ker\Jac$ and an alternating trilinear form $\phi$
with $\phi(\tau)=1$. Thus $\phi$ factors through $\Jac$ on
each such $U$, whereas it cannot do so on $V$.

In Section~\ref{sec:group} we construct $G$ and use $\phi$ to
define $\omega$. Each local factorization gives a trivialization
of $\omega$ on the inverse image of $U$ in $G$. The trivialization
is symmetric on commuting pairs. In Sections~\ref{sec:center} and~\ref{sec:agreement}
we use this symmetry to show that a single bijection of simple
labels identifies the link tensors for all links with fewer
than $3n$ components.

In Sections~\ref{sec:braids}--\ref{sec:trace} we lift the coordinates
of $\tau$ to integers and use them as exponents in a product of
commutators of pure braids. The zero-framed closure of this braid
has $3n$ components and distinguishes the two centers under every
bijection of simple labels. We complete the proof of
Theorem~\ref{counter} in Section~\ref{sec:proofcounter}.

Readers interested first in the comparison of the centers can
start with Section~\ref{sec:center}, using Theorem~\ref{local}(1)
and Proposition~\ref{prop:centralizers} for the local trivializations
and centralizers, respectively. Theorem~\ref{local}(2) gives the
global obstruction used in the independent proof of inequivalence
in Appendix~\ref{sec:cohom}.

\section{Alternating trilinear forms over finite fields}\label{sec:space}

Let $V$ be a vector space of dimension $d=3n$ over $k=\FF_p$,
where $n\ge2$ and $p\ge5$ is prime. Since any three vectors in $V$
span a proper subspace, a trilinear form that vanishes on every
proper subspace vanishes on $V$. In this section we give a
factorization condition which every alternating trilinear form
satisfies on each proper subspace of $V$. The forms satisfying
the condition on $V$ constitute a subspace of codimension $n$.
In Section~\ref{sec:group}, we use this distinction
to construct a nonzero cohomology class of a finite group which
restricts to zero on every proper subgroup.

\subsection{Exterior powers and the Jacobi map}\label{sec:exterior}

We first recall some notation for exterior powers. Unless otherwise
specified, we take duals, tensor products and exterior powers over
$k$. For a finite-dimensional vector space $S$, denote its dual
by $S^*=\Hom_k(S,k)$. We write $S^r$ for the Cartesian product of
$r$ copies of $S$ and $S^{\otimes r}$ for their tensor product.

Let $Y$ be another $k$-space. A map $F:S^r\to Y$ which is linear
in each argument is called \emph{alternating} if it vanishes
whenever two arguments coincide. Expanding with $x+y$ in two
positions shows that interchanging those arguments negates the
value. An alternating $r$-linear map with values in $k$ is called
an \emph{$r$-form}.

For $r=2,3$ let $\Lambda^r S$ be the quotient of $S^{\otimes r}$
by the span of pure tensors with two equal factors. Denote the
class of $x_1\otimes\cdots\otimes x_r$ by $x_1\wedge\cdots\wedge x_r$.
By the universal property, each alternating $r$-linear map $F:S^r\to Y$
induces a unique linear map $\widetilde F:\Lambda^r S\to Y$ with
\[
 \widetilde F(x_1\wedge\cdots\wedge x_r)=F(x_1,\ldots,x_r).
\]
Indeed, the linear map $S^{\otimes r}\to Y$ given by multilinearity
kills the defining relations, and wedges span the quotient.
Conversely, evaluating a linear map on wedges gives an alternating map.

The rule $x\otimes(y\wedge z)\mapsto x\wedge y\wedge z$ defines
a linear map $S\otimes\Lambda^2 S\to\Lambda^3 S$ since the right
side is linear in $x$ and alternating in $y,z$. For $x\in S$
and $t_2\in\Lambda^2 S$ write $x\wedge t_2$ for the image of
$x\otimes t_2$. For subspaces $R\subseteq S$, $T\subseteq\Lambda^2 S$
let $R\wedge T$ be the span of all $x\wedge t_2$ with $x\in R$, $t_2\in T$.

We use the determinant pairing
\[
 \ip{\alpha_1\wedge\cdots\wedge\alpha_r}
    {x_1\wedge\cdots\wedge x_r}
 =\det\big(\alpha_i(x_j)\big)_{i,j=1}^r
\]
for $\alpha_i\in S^*$ and $x_j\in S$. The determinant is alternating
and multilinear in each list. Given a basis of $S$ and the dual
basis of $S^*$, the corresponding wedges with increasing indices
span and pair by the identity matrix. Thus we identify
$\Lambda^r S^*$ with $(\Lambda^r S)^*$. Note that there is no
factor of $r!$ in this identification.

In particular, a $3$-form $\psi\in\Lambda^3 V^*$ acts trilinearly on
vectors $x,y,z\in V$ and linearly on a \emph{trivector}
$t\in\Lambda^3 V$. We write
\[
 \psi(x,y,z)=\ip{\psi}{x\wedge y\wedge z},\qquad
 \psi(t)=\ip{\psi}{t}.
\]
A trivector $t$ can be a sum of wedges. It defines a $3$-form
on $V^*$ by sending a triple of covectors $\alpha,\beta,\gamma$
to $\ip{\alpha\wedge\beta\wedge\gamma}{t}$.

We now describe the factorization condition. Let $W$ be a vector
space over $k$ and fix an alternating bilinear map $b:V\times V\to W$.
Given a $3$-form $\psi\in\Lambda^3 V^*$, we seek a bilinear form
$L:V\times W\to k$ such that
\[
 \psi(x,y,z)=L(x,b(y,z))+L(y,b(z,x))+L(z,b(x,y))
 \qquad (x,y,z\in V).
\]
On a subspace $U\subseteq V$, we require this identity only for
$x,y,z\in U$ and replace $L$ by a bilinear form $L_U:U\times W\to k$.
The form $L_U$ may depend on both $\psi$ and $U$, whereas $b$ is
fixed throughout.

By the universal property of $\Lambda^2 V$, the map $b$ induces
a linear map $\Lambda^2 V\to W$, also denoted by $b$, with
$b(x\wedge y)=b(x,y)$. Its image $W_0$ is the span of the values
$b(x,y)$. Only the restriction of $L$ to $V\times W_0$ enters
the formula, and any bilinear form on $V\times W_0$ extends to
$V\times W$ by extending a basis of $W_0$. Thus we may replace
$W$ by $W_0$ and assume that $b:\Lambda^2 V\to W$ is surjective.

The three terms in the expression for $\psi$ suggest the following
map.

\begin{definition}
The \emph{Jacobi map} associated with $b$ is the linear map
\[
 \begin{aligned}
 \Jac:\Lambda^3 V&\longrightarrow V\otimes W,\\
 x\wedge y\wedge z&\longmapsto
 x\otimes b(y,z)+y\otimes b(z,x)+z\otimes b(x,y).
 \end{aligned}
\]
\end{definition}

The expression on the right is trilinear, cyclically invariant
and negated by interchanging $x$ and $y$. Hence it is alternating.
We denote the quotient map by
\[
 q:V\otimes W\longrightarrow Z=(V\otimes W)/\operatorname{im}\Jac .
\]
The relation $q\Jac=0$ will give the Jacobi identity for the
bracket in Section~\ref{sec:gradedgroup}.

\subsection{Factorization on proper subspaces}\label{sec:factorization}

For a subspace $U\subseteq V$, we identify $\Lambda^3 U$ with a
subspace of $\Lambda^3 V$ by extending a basis of $U$. Denote the
restrictions of $\psi$ and $\Jac$ by
\[
 \psi_U:\Lambda^3 U\longrightarrow k,\qquad
 \Jac_U:\Lambda^3 U\longrightarrow U\otimes W .
\]
We identify a bilinear form $L_U$ on $U\times W$ with the linear
functional on $U\otimes W$ given by $L_U(x\otimes w)=L_U(x,w)$.
Thus the condition on $U$ is precisely that
\[
 \psi_U=L_U\circ\Jac_U
 \qquad\text{for some } L_U\in(U\otimes W)^* .
\]
We say in this case that $\psi$ \emph{factors on $U$}.

If $\Jac_U$ is injective, we can set $L_U(\Jac_U(t))=\psi(t)$
for $t\in\Lambda^3 U$ and extend $L_U$ to $U\otimes W$.
Conversely, if $0\ne t\in\ker\Jac_U$, we can choose $\psi$ with
$\psi(t)=1$, and this $\psi$ cannot factor on $U$. Thus every
$3$-form factors on $U$ if and only if $\Jac_U$ is injective.
Since $\ker\Jac_U=\ker\Jac\cap\Lambda^3 U$, we are led to the
following definition.

\begin{definition}
We say that $t\in\Lambda^3 V$ has \emph{full support} if
$t\notin\Lambda^3 U$ for every proper $k$-subspace $U$ of $V$.
\end{definition}

Part~(1) of the following theorem gives the desired factorization
property. We will use both conditions in part~(2) to determine
which pairs of elements of the group in Section~\ref{sec:group}
commute. As usual, $kv$ denotes the line spanned by $v\ne 0$.

\begin{theorem}\label{prop:factorization}
Let $k=\FF_p$ for a prime $p\ge 5$, and let $V$ be a $k$-space
of dimension $d=3n$ with $n\ge 2$.
There exist a $k$-space $W$ of dimension $d(d-3)/2$ and a
surjection $b:\Lambda^2 V\to W$ such that
\begin{enumerate}
\item $\dim_k\ker\Jac=n$ and every nonzero $t\in\ker\Jac$ has
full support.
\item For each $0\ne v\in V$, $\ker b(v,-)=kv$ and the map
$W\to Z$, $w\mapsto q(v\otimes w)$, is injective.
\end{enumerate}
\end{theorem}

We construct $b$ in Section~\ref{sec:pairlinear} and complete
the proof of Theorem~\ref{prop:factorization} at the end of
Section~\ref{sec:jacobi}. We first record its consequence for
factorization.

\begin{corollary}\label{cor:factorization}
For the map $b$ of Theorem~\ref{prop:factorization} and any
$\psi\in\Lambda^3 V^*$, each proper subspace $U$ admits a
factorization $\psi_U=L_U\circ\Jac_U$. On $V$ such a
factorization exists if and only if $\psi$ vanishes on $\ker\Jac$.
In particular, the space of $3$-forms which factor on $V$ has
codimension $n$.
\end{corollary}

\begin{proof}
For a linear map $T:S\to Y$, a functional $\lambda\in S^*$
that factors through $T$ vanishes on $\ker T$. Conversely, if
$\lambda$ vanishes there, $T(x)\mapsto\lambda(x)$ is well defined
on $\operatorname{im}T$ and extends to $Y$ by completing a basis.
Apply this to $\Jac_U$, whose kernel
$\ker\Jac\cap\Lambda^3 U$ is zero for proper $U$ by part~(1)
of the theorem, and then to $\Jac$.
For the codimension assertion, the restriction map from
$\Lambda^3 V^*$ to $(\ker\Jac)^*$ is surjective, and the latter
space has dimension $n$.
\end{proof}

\begin{remark}
One can find $L_U$ by solving a system of linear equations. Choose
bases of $U$ and $W$ of sizes $m$ and $s$, respectively. The matrix
$M_U$ of $\Jac_U$ has $ms$ rows indexed by a tensor basis of
$U\otimes W$ and $\binom m3$ columns indexed by a wedge basis of
$\Lambda^3 U$. Writing functionals as rows, we want to solve
$[L_U]M_U=[\psi_U]$. The row space of $M_U$ has codimension
$\dim\ker\Jac_U$, which is zero for proper $U$ and $n$ for $U=V$.
\end{remark}

\subsection{The trace of a determinant}\label{sec:pairlinear}

To construct $b$, we first express both the full support condition
and the equation $\Jac(t)=0$ in terms of contractions of $t$.

For $a\in V^*$ the \emph{contraction} by $a$ is the linear map
$\iota_a:\Lambda^3 V\to\Lambda^2 V$ given by
\[
 \iota_a(x\wedge y\wedge z)
 =a(x)y\wedge z+a(y)z\wedge x+a(z)x\wedge y .
\]
The expression alternates in $x,y,z$. Expansion of a determinant
along its first row gives
\[
 \ip{\beta\wedge\gamma}{\iota_a t}
 =\ip{a\wedge\beta\wedge\gamma}{t}
 \qquad(\beta,\gamma\in V^*,\ t\in\Lambda^3 V).
\]
For a fixed $t$ put $C_t:V^*\to\Lambda^2 V$, $C_t(a)=\iota_a t$.
Two observations explain the use of this map.

First, $t$ has full support exactly when $C_t$ is injective.
For $a\ne0$ choose $x\in V$ with $a(x)=1$. Adjoining $x$ to a
basis of $\ker a$ gives a unique decomposition
\[
 t=x\wedge t_2+t_3,\qquad
 t_2\in\Lambda^2(\ker a),\quad t_3\in\Lambda^3(\ker a).
\]
Thus $C_t(a)=t_2$ vanishes precisely for $t\in\Lambda^3(\ker a)$.
Every proper subspace lies in such a hyperplane.

Second, let $e_1,\ldots,e_d$ be a basis of $V$ with dual
$e^1,\ldots,e^d$. For $a\in V^*$ the map
$a\otimes\id_W:V\otimes W\to W$ sends $x\otimes w$ to $a(x)w$.
Checking on a single wedge gives
\[
 (a\otimes\id_W)\Jac(t)=b(\iota_a t),\qquad
 \Jac(t)=\sum_{i=1}^d e_i\otimes b(\iota_{e^i}t).
\]
Thus $\Jac(t)=0$ exactly when $\operatorname{im}C_t\subseteq\ker b$.

In particular, if we start with one trivector $t$ of full support,
we can arrange that $\Jac(t)=0$ by taking $b$ to be the quotient
by $\operatorname{im}C_t$. We would like to have an $n$-dimensional
space of such trivectors for which \emph{all} the nonzero elements
give the same quotient.

Let $E=\FF_{p^n}$ and identify $V$ with $E^3$ as a $k$-space.
We use columns for the elements of $E^3$. Recall that $E$ consists
of the roots of $X^{p^n}-X$ in an algebraic closure of $k$.
These roots form a field since the $p^n$th power respects sums
and products, and they are distinct since the derivative is $-1$.

The field trace $\Tr_{E/k}:E\to k$, $c\mapsto\sum_{i=0}^{n-1}c^{p^i}$,
is $k$-linear. Its values lie in $k$ since their $p$th powers equal themselves.
Its polynomial has degree $p^{n-1}<|E|$, so some element has
nonzero trace. For any $c\ne0$ multiplication by $c$ permutes
$E$, giving $\Tr_{E/k}(cu)\ne0$ for some $u\in E$.
Writing $x^{\mathsf T}$ for transpose, the map
\[
 E^3\longrightarrow V^*,\qquad
 x\longmapsto a_x,\qquad a_x(v)=\Tr_{E/k}(x^{\mathsf T}v)
\]
is then injective by varying one coordinate of $v\in V$,
hence an isomorphism by dimension.

For $\lambda\in E$ use the determinant with columns $x,y,z\in E^3$
to define $\tau_\lambda\in\Lambda^3 V$ by
\[
 \ip{a_x\wedge a_y\wedge a_z}{\tau_\lambda}
      =\Tr_{E/k}\big(\lambda\det_E(x,y,z)\big).
\]
Note that the columns $x,y,z$ now represent \emph{covectors} via
the trace isomorphism. The right hand side is alternating and
$k$-trilinear in these covectors, so it defines a unique trivector
by the determinant pairing. The map $\lambda\mapsto\tau_\lambda$
is $k$-linear.

The trace construction for a quadratic extension appears in
Draisma and Shaw \cite[Eqs.~(14)--(15)]{DS}. For the trace of a
determinant over finite fields see also Shen
\cite[Proposition~3.10 and the discussion after Eq.~(3.30)]{Shen},
where Eq.~(3.30) is (51) in the HTML version.

Set $P(x)=\iota_{a_x}\tau_1$ for $x\in E^3$. Since contraction
is linear in the covector, $P:E^3\to\Lambda^2 V$ is $k$-linear. Put
\[
 K=\operatorname{im}P,\qquad W=\Lambda^2 V/K,\qquad
 b:\Lambda^2 V\to W,\quad \xi\mapsto\xi\bmod K .
\]
We claim that all the $\tau_\lambda$ with $\lambda\ne 0$ give
this same subspace $K$ by contraction. We will also need the
action of $\GL_3(E)$ on these trivectors. For $M\in\GL_3(E)$ we
write $\Lambda^r M$ for the map applying $M$ to each factor of
a wedge over $k$.

\begin{lemma}\label{lem:traceform}
The map $P$ identifies $E^3$ with $K$ over $k$. For $x\in E^3$
and $\lambda\in E$ we have $\iota_{a_x}\tau_\lambda=P(\lambda x)$.
Two vectors $x,y\in E^3$ are linearly dependent over $E$ if and
only if
\[
 \ip{a_y\wedge a_z}{P(x)}=0\quad\text{for every }z\in E^3 .
\]
Moreover, if $M\in\GL_3(E)$ then $\Lambda^2 M$ preserves $K$
and $(\Lambda^3 M)\tau_\lambda=\tau_{\lambda\det_E M}$. Thus
$\GL_3(E)$ acts transitively on the $\tau_\lambda$ with $\lambda\ne0$.
\end{lemma}

\begin{proof}
The contraction identity gives
\[
 \ip{a_y\wedge a_z}{\iota_{a_x}\tau_\lambda}
 =\Tr_{E/k}\big(\det_E(\lambda x,y,z)\big)
 =\ip{a_y\wedge a_z}{P(\lambda x)} .
\]
The wedges on the left span $\Lambda^2 V^*$, proving the formula
for contraction. For $\lambda=1$ the determinant vanishes for
dependent $x,y$. For independent $x,y$, the map
$z\mapsto\det_E(x,y,z)$ is a nonzero $E$-linear functional, hence
takes every value in $E$, including one of nonzero trace. This
proves the equivalence. For $x\ne0$ take $y$ outside the
$E$-line $Ex=\{cx:c\in E\}$. Then $P(x)\ne0$, proving injectivity.

For $M\in\GL_3(E)$ the dual map $M^*:V^*\to V^*$ sends $a_x$
to $a_x\circ M=a_{M^{\mathsf T}x}$. Pairing $(\Lambda^3 M)\tau_\lambda$
with $a_x\wedge a_y\wedge a_z$ therefore multiplies the determinant
inside the trace by $\det_E M$. This proves the action formula. The matrices
$\operatorname{diag}(c,1,1)$ realize every determinant $c\in E^\times$.
Finally the contraction formula on wedges gives
\[
 (\Lambda^2 M)(\iota_a t)
   =\iota_{a\circ M^{-1}}\big((\Lambda^3 M)t\big).
\]
For $t=\tau_1$ the right side ranges over $K$ since
$\det_E M\ne0$. Thus $(\Lambda^2 M)K=K$.
\end{proof}

In particular $\dim_k K=d$ and
$\dim_k W=\binom d2-d=d(d-3)/2$. For $\lambda\ne0$,
$C_{\tau_\lambda}$ maps $V^*$ isomorphically onto $K$.
Hence $\tau_\lambda$ has full support and belongs to $\ker\Jac$.
It remains to show that we have found the entire kernel and that
the two maps in part~(2) of Theorem~\ref{prop:factorization} have
the required kernels.

\subsection{Full support and injectivity}\label{sec:jacobi}

Recall that $\Jac(t)=0$ if and only if $C_t(V^*)\subseteq K$.
We prove a slightly stronger assertion. It suffices to test this
inclusion on a hyperplane of $V^*$. The advantage of this formulation
is that if $\Jac(t)=v\otimes w$ with $v\ne 0$, the inclusion
already holds on the hyperplane of covectors vanishing at $v$.

\begin{lemma}\label{full}
Let $D\subseteq V^*$ be a $k$-subspace of codimension at most one
and let $t\in\Lambda^3 V$. If $C_t(D)\subseteq K$, then
$t=\tau_\lambda$ for a unique $\lambda\in E$. In particular, we
have an isomorphism of $k$-spaces
\[
 \ker\Jac=\{\tau_\lambda:\lambda\in E\}\cong E .
\]
Every nonzero element of the kernel has full support.
\end{lemma}

\begin{proof}
Put $D'=\{x\in E^3:a_x\in D\}$. Since $P:E^3\to K$ is an
isomorphism, there is a unique $k$-linear map $F:D'\to E^3$
satisfying
\[
 \iota_{a_x}t=P(F(x))\qquad(x\in D').
\]
For every $z\in E^3$ we have
\[
 \ip{a_x\wedge a_z}{P(F(x))}
 =\ip{a_x\wedge a_x\wedge a_z}{t}=0 .
\]
By Lemma~\ref{lem:traceform}, $F(x)=\lambda_x x$ with
$\lambda_x\in E$ for each nonzero $x\in D'$.

Take nonzero $x,y\in D'$. If they are independent over $E$,
additivity gives
\[
 \lambda_{x+y}(x+y)=\lambda_x x+\lambda_y y ,
\]
so $\lambda_x=\lambda_y$. If $x,y$ lie on the same $E$-line,
choose $z\in D'$ outside that line. This is possible because
$\dim_k D'\ge3n-1$ and an $E$-line has $k$-dimension $n$.
Comparison with $z$ gives $\lambda_x=\lambda_z=\lambda_y$.
Denote the common scalar by $\lambda$.

It follows that $\iota_a(t-\tau_\lambda)=0$ for all $a\in D$.
Extend a basis of $D$ to one of $V^*$. At most one basis vector
lies outside $D$, so every basis wedge of three covectors has
a factor in $D$. Its pairing with $t-\tau_\lambda$ is zero by
the contraction identity. Thus $t=\tau_\lambda$, with uniqueness
since $C_{\tau_\lambda}$ is injective when $\lambda\ne0$.

Taking $D=V^*$ and using Section~\ref{sec:pairlinear} gives the
kernel and full support assertions.
\end{proof}

\begin{lemma}\label{inj}
For $0\ne v\in V$, the kernel of $x\mapsto b(v,x)$ is $kv$,
and the kernel of $w\mapsto q(v\otimes w)$ is zero.
\end{lemma}

\begin{proof}
If $x\in V$ satisfies $b(v,x)=0$, write $v\wedge x=P(y)$ with $y\in E^3$.
Consider all $u\in E^3$ satisfying $a_u(v)=a_u(x)=0$.
These two linear conditions leave a $k$-space of dimension
at least $3n-2$. For each such $u$ and every $z\in E^3$,
\[
 \ip{a_u\wedge a_z}{P(y)}
 =a_u(v)a_z(x)-a_u(x)a_z(v)=0 .
\]
If $y\ne0$, Lemma~\ref{lem:traceform} places all these $u$
in the $E$-line $Ey$. This contradicts $3n-2>n$ for $n\ge2$.
Thus $v\wedge x=0$, which is equivalent to $x\in kv$ by
extending $v$ to a basis. Conversely $b(v,cv)=0$ for $c\in k$.

If $w\in W$ satisfies $q(v\otimes w)=0$, write
$v\otimes w=\Jac(t)$ for some $t\in\Lambda^3 V$.
For every $a$ in the hyperplane $D=\{a\in V^*:a(v)=0\}$,
\[
 b(\iota_a t)=(a\otimes\id_W)\Jac(t)=a(v)w=0 .
\]
Thus $C_t(D)\subseteq K$. Lemma~\ref{full} gives $t\in\ker\Jac$,
so $v\otimes w=0$. Applying a covector taking $v$ to one gives
$w=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prop:factorization}]
Take the quotient $b$ of Section~\ref{sec:pairlinear}, where we
computed $\dim_k W=d(d-3)/2$. Lemma~\ref{full} proves part~(1)
since $[E:k]=n$, and Lemma~\ref{inj} proves part~(2).
\end{proof}

\subsection{The choice of a trivector and a trilinear form}\label{sec:choice}

Fix $0\ne\tau\in\ker\Jac$ and choose $\phi\in\Lambda^3 V^*$ with
$\ip{\phi}{\tau}=1$. Such a form exists since we can complete
$\tau$ to a basis of $\Lambda^3 V$ and take the corresponding
dual basis vector. By
Corollary~\ref{cor:factorization}, $\phi$ factors on every proper
subspace and has no global factorization. We reserve $\phi$
for this choice and use $\psi$ for an arbitrary $3$-form.

One explicit choice is as follows. Take $\tau=\tau_1$. Since the
trace is a nonzero $k$-linear functional, there exists $\lambda\in E$
of trace $1$. Let $x,y,z$ be the columns of
$\operatorname{diag}(\lambda,1,1)$. Then
$\phi=a_x\wedge a_y\wedge a_z$ satisfies
\[
 \ip{\phi}{\tau}=\Tr_{E/k}(\det_E(x,y,z))=1 .
\]
In Appendix~\ref{app:algebra}, we describe the kernel after extending
scalars and identify its annihilator in the notation used in the
study of inflation in degree three.

\section{Essential cocycles on finite groups of nilpotency class three}\label{sec:group}

Our goal is to construct a finite group $G$ and a $3$-cocycle
representing a nonzero cohomology class on $G$ whose restriction
to every proper subgroup is zero. On each such subgroup we also
require a trivializing $2$-cochain that is symmetric on commuting
pairs.

Keep $k=\FF_p$, $p\ge5$, $E=\FF_{p^n}$ and $V=E^3$ of dimension
$d=3n$ over $k$, with $n\ge2$. We use the quotient
$b:\Lambda^2 V\to W=\Lambda^2 V/K$ of Section~\ref{sec:pairlinear}
and the associated maps $\Jac$ and $q$. We will construct $G$
with abelianization $V$ so that a $3$-form on $V$ becomes a
coboundary on $G$ precisely when it factors through $\Jac$.

\subsection{Essential classes and local trivializations}\label{sec:kernel}

We use $k$ for explicit scalar cochains and $A=\mathbb R/\mathbb Z$
for cohomology. For $t\in k$ choose any integer representative
$\widetilde t$. The additive embedding
\[
 \iota:k\longrightarrow A,\qquad t\longmapsto\widetilde t/p\bmod\mathbb Z
\]
has image $A[p]=\{a\in A:pa=0\}$. Under $A\cong U(1)$ via
$a\mapsto\exp(2\pi\mathrm i a)$, the element $\iota(t)$ corresponds
to $\zeta^t$, where $\zeta=\exp(2\pi\mathrm i/p)$. In a formula
involving $\iota$ or a power of $\zeta$, we evaluate products
and fractions in $k$ first.

Let $S$ be a group and $M$ an abelian group, written additively,
on which $S$ acts trivially. For an integer $\ell\ge1$, an
$\ell$-cochain is a function $S^\ell\to M$ on the Cartesian power.
It is normalized if it vanishes when any input is the identity.
For cochains $f,B,c$ of degrees one, two and three, respectively,
the coboundary operator $\delta$ is given for $g,h,r,s\in S$ by
\[
 \begin{aligned}
 (\delta f)(g,h)&=f(h)-f(gh)+f(g),\\
 (\delta B)(g,h,r)&=B(h,r)-B(gh,r)+B(g,hr)-B(g,h),\\
 (\delta c)(g,h,r,s)&=c(h,r,s)-c(gh,r,s)+c(g,hr,s)\\
                    &\hspace{3em}-c(g,h,rs)+c(g,h,r).
 \end{aligned}
\]
Substitution gives $\delta^2=0$, since each term occurs twice
with opposite signs, using associativity for adjacent products.
A cocycle is a cochain with zero coboundary. For a subgroup
$H\le S$, restriction to $H$ means restricting every input to $H$.
The group $H^3(S,A)$ consists of $A$-valued $3$-cocycles modulo
the coboundaries of $A$-valued $2$-cochains.

For a $k$-valued $3$-cocycle $c$ we write $[c]$ for the class of
$\iota\circ c$ in $H^3(S,A)$ and use $[\zeta^c]$ for the same
class in multiplicative notation. Thus $[c]=0$ means that
$\delta B=\iota\circ c$ for some $B:S^2\to A$. We call such a
$B$ a trivialization over $A$. A trivialization over $k$ is a
function $B_k:S^2\to k$ with $\delta B_k=c$. It gives a solution
$B=\iota\circ B_k$ and a multiplicative trivialization
$j:S^2\to U(1)$, $j(g,h)=\zeta^{B_k(g,h)}$, with
\[
 (\delta j)(g,h,r)=\frac{j(h,r)j(g,hr)}{j(gh,r)j(g,h)}
                  =\zeta^{c(g,h,r)} .
\]

\begin{definition}
A nonzero class in $H^3(S,A)$ is called \emph{essential} if its
restriction to every proper subgroup of $S$ is zero.
\end{definition}

Every trilinear map $T:V^3\to k$ is a normalized $3$-cocycle on
the additive group of $V$. Indeed, for $x,y,z,s\in V$ we have
\[
 T(y,z,s)-T(x+y,z,s)+T(x,y+z,s)-T(x,y,z+s)+T(x,y,z)=0
\]
by linearity in each argument. Recall that a group homomorphism
$\theta:S\to S'$ induces a pullback $\theta^*$ on cochains by
applying $\theta$ to each input. Since $\theta$ preserves products,
$\theta^*$ commutes with $\delta$ and hence induces a map on
cohomology. Pullback along a surjection is called \emph{inflation}.

Let $G$ be a group with a surjective homomorphism
$G\to V$, $g\mapsto\bar g$. For a subspace $U\subseteq V$ put
$H_U=\{g\in G:\bar g\in U\}$, the kernel of $G\to V/U$.
For $\psi\in\Lambda^3 V^*$ and $g,h,r\in G$ define
\[
 c_\psi(g,h,r)=-\psi(\bar g,\bar h,\bar r),\qquad
 \omega_\psi(g,h,r)=\zeta^{c_\psi(g,h,r)}.
\]
The inflation of $-\psi$ from $V$ to $G$ is the normalized
$k$-valued $3$-cocycle $c_\psi$. The corresponding $U(1)$-valued
cocycle is $\omega_\psi$.

We use the convention $[g,h]=ghg^{-1}h^{-1}$ for commutators.
For subgroups $S_1,S_2$ of a group $S$, the subgroup $[S_1,S_2]$
is generated by all $[g,h]$ with $g\in S_1$ and $h\in S_2$.
Write $S_{\rm ab}=S/[S,S]$ for the abelianization. Recall that
the lower central series is defined by $\gamma_1(S)=S$ and
$\gamma_{i+1}(S)=[S,\gamma_i(S)]$. The group $S$ has nilpotency
class $m$ if $\gamma_m(S)\ne\{1\}$ and $\gamma_{m+1}(S)=\{1\}$.

The group in the following theorem is independent of $\psi$.
The local cochains in part~(1), like the functional $L_U$ of
Corollary~\ref{cor:factorization}, may depend on both $\psi$ and
$U$. We suppress the dependence on $\psi$ in the notation.

\begin{samepage}
\begin{theorem}\label{local}
There is a finite group $G$ of exponent $p$ and nilpotency
class three with $G_{\rm ab}\cong V$ such that the following
hold for every $\psi\in\Lambda^3 V^*$. We use the abelianization
map $G\to V$ to define $H_U$ and $c_\psi$.
\begin{enumerate}
\item For each proper subspace $U$ of $V$ there is a normalized
$2$-cochain $B_U:H_U^2\to k$ satisfying
\[
 \delta B_U=c_\psi|_{H_U},\qquad
 B_U(g,h)=B_U(h,g)\quad\text{if }gh=hg .
\]
Every proper subgroup $H<G$ lies in some such $H_U$. The
restriction of $j_U=\zeta^{B_U}$ to $H$ trivializes $\omega_\psi$
and is symmetric on commuting pairs.
\item The class $[c_\psi]$ vanishes in $H^3(G,A)$ if and only if
$\psi$ vanishes on $\ker\Jac$.
\end{enumerate}
In particular, for the fixed $\tau\in\ker\Jac$ and $\phi$ with
$\ip{\phi}{\tau}=1$, the cocycle $\omega=\omega_\phi$ represents
an essential class of order $p$.
\end{theorem}
\end{samepage}

We prove Theorem~\ref{local} in Section~\ref{sec:pullback}.
The construction proceeds in two steps. We use surjections
\[
 G\xrightarrow{\ \rho\ }Q\xrightarrow{\ \pi\ }V
\]
where the underlying sets of $G$ and $Q$ are $V\oplus W\oplus Z$
and $V\oplus W$, respectively, and each map drops the last
coordinate. In Section~\ref{sec:localcochains} we use the
$W$-coordinate to turn a factorization on $U$ into a trivialization
over $k$ on the inverse image of $U$ in $Q$. In
Section~\ref{sec:inflationkernel} we recover a factorization on
$V$ from an arbitrary trivialization over $A$ on $Q$.

The difficulty with $Q$ is that if $\psi_U\ne0$, every
trivialization on the inverse image of $U$ fails to be symmetric
on some commuting pair. In Sections~\ref{sec:gradedgroup}
and~\ref{sec:centralizers} we use the $Z$-coordinate to ensure
that pairs on which our cochain fails to be symmetric have no
commuting lifts in $G$. To prove part~(2), we must also show
that a nonzero class obtained from a $3$-form on $V$ remains
nonzero on passing from $Q$ to $G$.

\subsection{The class-two group and local trivializations}\label{sec:localcochains}

Let $U$ be a subspace of $V$. We first explain why a nonzero
$3$-form on $U$ cannot be a coboundary on the additive group of
$U$, even when it factors through $\Jac_U$. For an abelian group $M$ and a
function $F:U^3\to M$, define its \emph{alternation} by the signed
sum over the permutations of the three arguments,
\[
 (\operatorname{Alt}F)(x_1,x_2,x_3)
 =\sum_{\sigma\in S_3}\operatorname{sgn}(\sigma)
   F(x_{\sigma(1)},x_{\sigma(2)},x_{\sigma(3)}).
\]
We use the signed sum without dividing by $6$. For any $D:U^2\to A$,
$\operatorname{Alt}(\delta D)=0$. Indeed in
\[
 (\delta D)(x,y,z)=D(y,z)-D(x+y,z)+D(x,y+z)-D(x,y)
\]
the outer terms cancel under cyclic permutation and each middle
term is symmetric in two inputs. For a $3$-form $\psi_U\in\Lambda^3 U^*$
we have $\operatorname{Alt}(\iota\circ\psi_U)=\iota\circ(6\psi_U)$.
Since $6$ is invertible in $k$, the map
$\psi_U\mapsto[\psi_U]$ from $\Lambda^3 U^*$ to $H^3(U,A)$ is injective.

In particular, the form $\phi$ of Section~\ref{sec:choice} has
$\phi(x,y,z)\ne 0$ for some triple, since wedges span $\Lambda^3 V$
and $\ip{\phi}{\tau}=1$. These vectors are linearly independent
by alternation. Hence $U_0=\operatorname{span}_k\{x,y,z\}$ has
dimension $3<d$, and $[\phi_{U_0}]\ne 0$ in $H^3(U_0,A)$ even
though $\phi_{U_0}$ factors through $\Jac_{U_0}$.

To obtain a coboundary from a factorization, we pass to a central
extension of $V$ by $W$. For $x,y\in V$ and $u,v\in W$ define
multiplication on the set $Q=V\oplus W$ by
\[
 (x,u)(y,v)=(x+y,u+v+\tfrac12 b(x,y)).
\]
The identity $b(x,y)+b(x+y,z)=b(y,z)+b(x,y+z)$ proves
associativity. The identity element is $(0,0)$ and the inverse
of $(x,u)$ is $(-x,-u)$. Write $\pi:Q\to V$ for the first
projection and identify $W$ with the central subgroup $\ker\pi$.
For $g=(x,u)$ and $h=(y,v)$ the products $gh,hg$ differ by
$(0,b(x,y))$, so
\[
 [g,h]=ghg^{-1}h^{-1}=(0,b(x,y)).
\]
The values $b(x,y)$ span $W$ and $k$ is the prime field, so they
generate $W$ additively. Thus $[Q,Q]=W$ and $Q_{\rm ab}\cong V$.
Since $W$ is central and nonzero, $Q$ has class two.
For $x\ne0$ there is a $y\notin kx$, and Lemma~\ref{inj} gives
$b(x,y)\ne0$. Hence $W$ is also the center of $Q$.

For $\psi\in\Lambda^3 V^*$ put $c_{Q,\psi}=-\pi^*\psi$.
For any subspace $U\subseteq V$,
including $V$ itself, let $Q_U=\pi^{-1}(U)$ and let
$\pi_U:Q_U\to U$ be the restricted projection. Then
$c_{Q,\psi}|_{Q_U}=-\pi_U^*\psi_U$. We will realize the map
$(x,y,z)\mapsto\Jac_U(x\wedge y\wedge z)$ as a coboundary after
pullback to $Q_U$. For $g=(x,u)$ and $h=(y,v)$, the
coboundary of $(g,h)\mapsto x\otimes v$ at $(g,h,r)$, where
$r=(z,w)$, is $\tfrac12 x\otimes b(y,z)$. We want the sum of
the three cyclic permutations of $x\otimes b(y,z)$. For this
purpose we define $D_U:Q_U^2\to U\otimes W$ by
\[
 D_U(g,h)=6x\otimes v+(2x+y)\otimes b(x,y).
\]
Note that this cochain is independent of the $3$-form.

\begin{lemma}\label{lem:cycliccorrection}
For $g=(x,u)$, $h=(y,v)$ and $r=(z,w)$ in $Q_U$,
\[
 (\delta D_U)(g,h,r)=\Jac_U(x\wedge y\wedge z).
\]
Consequently, if $\psi_U=L_U\circ\Jac_U$, the normalized cochain
$B_U^Q=-L_U\circ D_U:Q_U^2\to k$ satisfies
$\delta B_U^Q=-\pi_U^*\psi_U$.
\end{lemma}

\begin{proof}
For the first summand $D'(g,h)=6x\otimes v$, the product in $Q$ gives
\[
 \begin{aligned}
 (\delta D')(g,h,r)
 &=6\big(y\otimes w-(x+y)\otimes w\big)\\
 &\quad +6\big(x\otimes(v+w+\tfrac12 b(y,z))-x\otimes v\big)\\
 &=3x\otimes b(y,z).
 \end{aligned}
\]
The second summand is the pullback of $D'':U^2\to U\otimes W$,
$D''(x,y)=(2x+y)\otimes b(x,y)$. Expanding by bilinearity gives
\[
 \begin{aligned}
 (\delta D'')(x,y,z)
 &=(2y+z)\otimes b(y,z)\\
 &\quad -(2x+2y+z)\otimes\big(b(x,z)+b(y,z)\big)\\
 &\quad +(2x+y+z)\otimes\big(b(x,y)+b(x,z)\big)\\
 &\quad -(2x+y)\otimes b(x,y)\\
 &=-2x\otimes b(y,z)+y\otimes b(z,x)+z\otimes b(x,y).
 \end{aligned}
\]
Adding yields the claimed identity. Both terms of $D_U$ vanish
when either argument is the identity, and composition with
$-L_U$ commutes with $\delta$ by linearity.
\end{proof}

For proper $U$, Corollary~\ref{cor:factorization} supplies $L_U$
for every $\psi$. Thus the class $[c_{Q,\psi}]$ vanishes
on each such $Q_U$. In particular, inflating to $Q_{U_0}$ kills
the nonzero class $[\phi_{U_0}]$ considered above.

The cochain $D_U$ need not be symmetric on commuting pairs.
Indeed, if $g=(x,u)$ and $h=(y,v)$ commute in $Q_U$, then
$b(x,y)=0$, so
\[
 D_U(g,h)-D_U(h,g)=6(x\otimes v-y\otimes u).
\]
For the commuting pair $(x,0),(0,v)$ this difference is
$6x\otimes v\ne 0$ when $x,v\ne 0$. The functional $L_U$ might
vanish on this particular tensor. We show next that if $\psi_U\ne 0$,
no choice of trivialization of $-\pi_U^*\psi_U$ is symmetric on
\emph{all} commuting pairs.

\subsection{The obstruction to global trivialization}\label{sec:inflationkernel}

We now show that if $[c_{Q,\psi}]=0$ in $H^3(Q,A)$, then $\psi$
factors through $\Jac$. To see how to find the functional $L$,
suppose first that $\psi=L\circ\Jac$. The trivialization
$B_V^Q=-L\circ D_V$ of Lemma~\ref{lem:cycliccorrection} satisfies,
for $u\in W$ and $g\in Q$,
\[
 B_V^Q((0,u),g)-B_V^Q(g,(0,u))=6L(\pi(g)\otimes u).
\]
Since $\pi$ is surjective and $6$ is invertible in $k$, the
difference on the left determines $L$. To apply this observation
to an arbitrary $A$-valued trivialization, we first study the
analogous difference for a general central subgroup. We will use
the following lemma for both $Q\to V$ and $G\to Q$.

\begin{lemma}\label{lem:qcochain}
Let $S$ be a group, $N$ a central subgroup and $\theta:S\to S/N$
the quotient map. Suppose $B:S^2\to A$ and $\delta B$ vanishes
whenever one argument belongs to $N$. Then the map
\[
 \chi_B:N\times S\to A,\qquad \chi_B(u,g)=B(u,g)-B(g,u)
\]
is a homomorphism in each variable and factors through
$N\times S_{\rm ab}$. It vanishes identically if and only if
$B=\theta^*D+\delta f$ for some $D:(S/N)^2\to A$ and $f:S\to A$.
\end{lemma}

\begin{proof}
From $(\delta B)(g,1,h)=0$ we get $B(g,1)=B(1,h)$ for all $g,h$.
Subtract this constant, the coboundary of a constant $1$-cochain,
to normalize $B$. Adding a coboundary does not change $\chi_B$,
since $\delta f$ is symmetric on commuting pairs. For $u,v\in N$
and $g,h\in S$, expand
\[
 \begin{aligned}
 0&=(\delta B)(u,g,h)-(\delta B)(g,u,h)+(\delta B)(g,h,u),\\
 0&=(\delta B)(g,u,v)-(\delta B)(u,g,v)+(\delta B)(u,v,g).
 \end{aligned}
\]
Using centrality to cancel terms in these two identities, we
obtain, respectively,
\[
 \begin{aligned}
 \chi_B(u,gh)&=\chi_B(u,g)+\chi_B(u,h),\\
 \chi_B(uv,g)&=\chi_B(u,g)+\chi_B(v,g).
 \end{aligned}
\]
In particular $\chi_B(u,-)$ kills $[S,S]$. If $B=\theta^*D+\delta f$,
then $\chi_B(u,g)=\chi_B(1,g)=0$ since $\theta(u)=1$.

Conversely, suppose $\chi_B=0$. We first adjust $B$ by a
coboundary to make it zero on $N^2$. Its restriction there is a
symmetric cocycle, so
\[
 (a,u)+(a',v)=(a+a'+B(u,v),uv)
\]
makes $A\times N$ an abelian group. The cocycle identity gives
associativity, normalization gives the identity $(0,1)$, and the
inverse of $(a,u)$ is $(-a-B(u,u^{-1}),u^{-1})$.

We seek a homomorphism $s:N\to A\times N$ with
$s(u)\in A\times\{u\}$ for every $u\in N$. Start on the trivial
subgroup. Given such a section $s_0$ on $N_0<N$, choose
$u\in N\setminus N_0$ and a lift $e$ of $u$.
If $uN_0$ has finite order $m$ in $N/N_0$, write
$me-s_0(u^m)=(a,1)$. Choose $a'\in A$ with $ma'=a$ by dividing
a real representative by $m$. Replacing $e$ by $e-(a',1)$ gives
$me=s_0(u^m)$. Thus $xu^j\mapsto s_0(x)+je$ for $x\in N_0$,
$j\in\mathbb Z$, is well defined and extends $s_0$ to
$\langle N_0,u\rangle$. For finite $N$ this gives $s$ by induction.

For arbitrary $N$ the same formula works without adjustment
if $uN_0$ has infinite order. Order these sections by extension.
Every chain has an upper bound by union, so Zorn's lemma gives
a maximal section, defined on all of $N$ by the extension step.

Writing $s(u)=(f_0(u),u)$ for $f_0:N\to A$ gives
$f_0(uv)=f_0(u)+f_0(v)+B(u,v)$. Extend $f_0$ to a function on $S$
and replace $B$ by $B+\delta f_0$. Now $B|_{N^2}=0$.
Choose representatives $r(x)$ of the cosets $x\in S/N$, with
$r(1)=1$. Each element of $S$ is uniquely $r(x)u$ with $u\in N$.
Define $f_1:S\to A$ by $f_1(r(x)u)=B(r(x),u)$. It vanishes
on $N$ and on the representatives. Adding $\delta f_1$ therefore
makes $B(r(x),u)=0$ while keeping $B|_{N^2}=0$.

The equation $(\delta B)(r(x),u,v)=0$ now gives $B(r(x)u,v)=0$.
By $\chi_B=0$ the adjusted $B$ vanishes with either input in $N$.
Thus $(\delta B)(u,g,h)=(\delta B)(g,h,u)=0$ yields
$B(ug,h)=B(g,h)=B(g,hu)$. This $B$ depends only on the two
cosets. Undoing the adjustments gives the decomposition.
\end{proof}

We apply the lemma to the central subgroup $W$ of $Q$.
The following result recovers the calculation of the inflation
kernel on $3$-forms in
\cite[proof of Proposition~5.2 and Eq.~(5.16) in the preprint]{Peyre}.
We give a direct proof using the cochain of
Lemma~\ref{lem:cycliccorrection}. See Appendix~\ref{app:algebra}
for a comparison in terms of cup products.

\begin{lemma}\label{prop:inflation}
Let $\psi\in\Lambda^3 V^*$. Then $[c_{Q,\psi}]=0$ in $H^3(Q,A)$
if and only if $\psi=L\circ\Jac$ for some $L\in(V\otimes W)^*$.
When these conditions hold, $c_{Q,\psi}$ has a trivialization
over $k$.
\end{lemma}

\begin{proof}
The factorization gives the stated trivialization by
Lemma~\ref{lem:cycliccorrection}. Conversely, take $B:Q^2\to A$
with $\delta B=\iota\circ c_{Q,\psi}$. This coboundary vanishes
whenever one argument belongs to $W$. By Lemma~\ref{lem:qcochain},
$\chi_B$ induces a pairing on $W\times Q_{\rm ab}\cong W\times V$.
Its values lie in $A[p]$ since $pW=0$. Applying
$\iota^{-1}:A[p]\to k$ gives a $k$-bilinear form by additivity
over the prime field. Since $6\ne0$ in $k$, the tensor product
universal property gives a unique $L\in(V\otimes W)^*$ with
\[
 \iota\big(6L(x\otimes u)\big)=\chi_B((0,u),g)
 \qquad(\pi(g)=x).
\]
Put $B'=-L\circ D_V:Q^2\to k$. Its pairing agrees with that of $B$ after
applying $\iota$, and $\delta B'=-\pi^*(L\circ\Jac)$ by
Lemma~\ref{lem:cycliccorrection}. In this formula $L\circ\Jac$
on three vectors means evaluation on their wedge. Applying
Lemma~\ref{lem:qcochain} to $B-\iota\circ B'$ gives
\[
 B-\iota\circ B'=\pi^*D+\delta f,\qquad D:V^2\to A,\quad f:Q\to A.
\]
Take coboundaries and use surjectivity of $\pi$. On $V$ this gives
\[
 (\delta D)(x,y,z)
 =\iota\big(L(\Jac(x\wedge y\wedge z))-\psi(x,y,z)\big).
\]
Applying $\operatorname{Alt}$ gives zero on the left and six
times the right side. Since $6$ is invertible in $k$ and $\iota$
is injective, $\psi=L\circ\Jac$.
\end{proof}

In particular, $[c_{Q,\phi}]\ne 0$ since $\ip{\phi}{\tau}=1$.
The same descent argument explains why symmetry fails on $Q_U$
when $\psi_U\ne0$.

\begin{corollary}\label{cor:qsymmetry}
Let $U\subseteq V$ and $\psi_U\ne 0$. No trivialization of
$-\pi_U^*\psi_U$ over $A$ is symmetric on all commuting pairs in
$Q_U$.
\end{corollary}

\begin{proof}
Suppose that $B:Q_U^2\to A$ is such a trivialization. Since $W$
is central, $\chi_B$ vanishes on $W\times Q_U$.
Lemma~\ref{lem:qcochain} gives $B=\pi_U^*D+\delta f$ for some
$D:U^2\to A$ and $f:Q_U\to A$. Taking coboundaries and using the
surjectivity of $\pi_U$, we obtain $\delta D=-\iota\circ\psi_U$.
This contradicts the injectivity of $\psi_U\mapsto[\psi_U]$ proved
in Section~\ref{sec:localcochains}.
\end{proof}

\subsection{Construction of the class-three group}\label{sec:gradedgroup}\label{sec:groupcoordinates}

By Corollary~\ref{cor:qsymmetry}, when $\psi_U\ne0$ we cannot
obtain symmetry by changing the trivialization on $Q_U$. Instead
we construct a central extension $G$ of $Q$ by $Z$. The calculation
at the end of Section~\ref{sec:localcochains} shows that it suffices
to arrange that whenever $(x,u),(y,v)\in Q$ have commuting lifts,
we have $x\otimes v=y\otimes u$. The Lie bracket below will first
give equality after applying $q$. In Section~\ref{sec:centralizers}
we use Theorem~\ref{prop:factorization}(2) to deduce equality in
$V\otimes W$.

Put $\fg=V\oplus W\oplus Z$, giving the summands degrees $1,2,3$
respectively. For $x,y\in V$, $u,v\in W$ and $s,t\in Z$ define
the Lie bracket by
\[
 [x+u+s,y+v+t]=b(x,y)+q(x\otimes v-y\otimes u).
\]
This alternating bilinear map $\fg\times\fg\to\fg$ adds degrees
and vanishes when their sum exceeds three. Thus every bracket
of length four vanishes. By trilinearity it suffices to check
the Jacobi identity for $x,y,z\in V$, where
\[
 [x,[y,z]]+[y,[z,x]]+[z,[x,y]]
 =q\Jac(x\wedge y\wedge z)=0 .
\]
Thus $\fg$ is a Lie algebra of nilpotency class at most three.

In nilpotency class less than $p$, the Lazard correspondence
\cite[Chap.~II, Theorem~(4.6), pp.~179--180]{Laz} associates to
a finite-dimensional Lie algebra over $\FF_p$ a finite group
of exponent dividing $p$. Its product is the
Baker--Campbell--Hausdorff formula. Here $3<p$, all brackets
of length four vanish, and $2,12$ are invertible in $k$.
We give the resulting product and check it directly.

Let $G$ be a copy of the underlying set of $\fg$.
Write $\exp:\fg\to G$ for the identifying bijection and $\log$
for its inverse. For $R\subseteq\fg$ put
$\exp R=\{\exp X:X\in R\}$.

\begin{lemma}\label{lem:grouplaw}
For $X,Y\in\fg$ set $(\exp X)(\exp Y)=\exp(X*Y)$, where
\[
 X*Y=X+Y+\tfrac12[X,Y]
       +\tfrac1{12}\big([X,[X,Y]]+[Y,[Y,X]]\big).
\]
This makes $G$ a finite group of exponent $p$ with identity
$\exp 0$ and inverse $(\exp X)^{-1}=\exp(-X)$.
\end{lemma}

\begin{proof}
For $X,Y,T\in\fg$ compare $(X*Y)*T$ and $X*(Y*T)$.
Terms omitting an input agree by setting it to zero. Since brackets
of length four vanish, the remaining terms contain each input
once. Put
\[
 P_X=[X,[Y,T]],\quad P_Y=[Y,[T,X]],\quad P_T=[T,[X,Y]] .
\]
In $(X*Y)*T$ the outer single bracket contributes
$\tfrac14[[X,Y],T]=-\tfrac14 P_T$. The double brackets contribute
$\tfrac1{12}([X,[Y,T]]+[Y,[X,T]])=\tfrac1{12}(P_X-P_Y)$.
In $X*(Y*T)$ the corresponding terms are $\tfrac14 P_X$ and
$\tfrac1{12}(P_Y-P_T)$. Hence
\[
 (X*Y)*T-X*(Y*T)=-\tfrac16(P_X+P_Y+P_T)=0
\]
by the Jacobi identity. Zero is a two-sided identity, and
$(sX)*(tX)=(s+t)X$ for $s,t\in k$ by alternation.
This gives the inverse and $(\exp X)^m=\exp(mX)$ for each
integer $m$. Every nonidentity element therefore has order $p$,
and $|G|=p^{\dim_k\fg}$.
\end{proof}

For $g\in G$ denote the three coordinates of $\log g$ by
$\bar g\in V$, $w(g)\in W$ and $z(g)\in Z$, so
$\log g=\bar g+w(g)+z(g)$. By Lemma~\ref{lem:grouplaw},
for $g,h\in G$ we have
\begin{equation}\label{prod}
 \ol{gh}=\bar g+\bar h,\qquad
 w(gh)=w(g)+w(h)+\tfrac12 b(\bar g,\bar h).
\end{equation}
Thus $\rho:G\to Q$, $g\mapsto(\bar g,w(g))$, is a surjective
homomorphism with $\pi(\rho(g))=\bar g$. Its kernel $\exp Z$
is central, since adding a vector in $Z$ to either input of
$*$ adds it to the output. The third coordinate is
\[
 \begin{aligned}
 z(gh)={}&z(g)+z(h)
  +\tfrac12 q\big(\bar g\otimes w(h)-\bar h\otimes w(g)\big)\\
 &+\tfrac1{12}q\big((\bar g-\bar h)\otimes b(\bar g,\bar h)\big),
 \end{aligned}
\]
since only the $V$-coordinates can enter the double brackets.

\begin{lemma}\label{lem:groupcomm}
For $X,Y\in\fg$ put $g=\exp X$, $h=\exp Y$ and $C=[X,Y]$.
For the group commutator $[g,h]=ghg^{-1}h^{-1}$ we have
\[
 \begin{aligned}
 \Ad_g(Y):=\log(ghg^{-1})&=Y+C+\tfrac12[X,C],\\
 \log[g,h]&=C+\tfrac12[X+Y,C].
 \end{aligned}
\]
In particular $gh=hg$ if and only if $[X,Y]=0$.
\end{lemma}

\begin{proof}
The double bracket term in $X*Y$ is symmetric in $X,Y$, so
$X*Y-Y*X=C$. This proves the commutation criterion. To compute
the conjugate we seek $D\in W\oplus Z$ with $(Y+D)*X=X*Y$.
All double brackets involving $D$ vanish, so
\[
 (Y+D)*X=Y*X+D+\tfrac12[D,X] .
\]
Taking $D=C+\tfrac12[X,C]$ makes the last two terms sum to $C$.
Thus $gh=\exp(Y+D)g$, giving the first formula. Since $[Y,D]$
is central, we obtain
\[
 \log[g,h]=(Y+D)*(-Y)=D+\tfrac12[Y,D]=C+\tfrac12[X+Y,C].\qedhere
\]
\end{proof}

To pass from proper subspaces to proper subgroups we need to
know that a subgroup mapping onto $V$ is already $G$. The same
calculation determines the lower central series.

\begin{lemma}\label{prop:lowercentral}
We have
\[
 \gamma_2(G)=\exp(W\oplus Z),\qquad
 \gamma_3(G)=\exp Z\ne\{1\},\qquad \gamma_4(G)=\{1\}.
\]
Thus $G_{\rm ab}\cong V$. Every proper subgroup of $G$ lies in
$H_U$ for some proper $k$-subspace $U\subset V$.
\end{lemma}

\begin{proof}
The product on $\exp(W\oplus Z)$ is addition in logarithmic
coordinates. For $g,h,r\in G$, Lemma~\ref{lem:groupcomm} puts
$[g,h]$ in this subgroup with $W$-coordinate $b(\bar g,\bar h)$ and gives
\[
 [g,\exp(u+z)]=\exp\big(q(\bar g\otimes u)\big)
 \qquad(u\in W,\ z\in Z).
\]
In fact the Lie bracket with $u+z$ is already central, so the
correction term in the commutator formula is zero. Substituting
the $W$-coordinate of $[g,h]$ gives
\[
 [r,[g,h]]=\exp\big(q(\bar r\otimes b(\bar g,\bar h))\big).
\]
As $\bar r,\bar g,\bar h$ vary over $V$, the displayed logarithms
span $Z$ by surjectivity of $b$ and $q$. They generate $Z$
additively since $k$ is the prime field. Also $W\ne0$ and
$q(v\otimes u)\ne0$ for $0\ne v\in V$, $0\ne u\in W$ by Lemma~\ref{inj}.
Thus $\exp Z\ne\{1\}$ and $\exp Z\subseteq\gamma_3(G)$.
The reverse inclusion follows from
$\gamma_2(G)\subseteq\exp(W\oplus Z)$ and the formula for
$[g,\exp(u+z)]$. Centrality of $\exp Z$ gives $\gamma_4(G)=\{1\}$.

It remains to identify $\gamma_2(G)$. Under the isomorphism
$\exp(W\oplus Z)/\exp Z\cong W$, the images of the commutators
$[g,h]$ are the vectors $b(\bar g,\bar h)$, which span $W$.
Since $\gamma_2(G)$ contains $\gamma_3(G)=\exp Z$, we conclude
that $\gamma_2(G)=\exp(W\oplus Z)$, the kernel of $G\to V$.

If a subgroup maps onto $V$, we may choose all the lifts
$r,g,h$ in that subgroup. The same triple and pairwise
commutators then generate the kernel of $G\to V$ inside it,
so the subgroup equals $G$. Thus a proper subgroup has proper
image $U$, a $k$-subspace since $k=\FF_p$, and lies in $H_U$.
\end{proof}

\subsection{Commuting pairs and centralizers}\label{sec:centralizers}

We now determine which pairs have commuting lifts. In fact, we
can describe the centralizer $Z_G(g)=\{h\in G:gh=hg\}$ for every
$g\in G$. We write $k\log g+Z$ for the subspace of $\fg$ consisting
of the elements $s\log g+z$ with $s\in k$ and $z\in Z$.

\begin{proposition}\label{prop:centralizers}
Let $g,h\in G$. If $\bar g\ne0$, then $h\in Z_G(g)$ if and only if
\begin{equation}\label{cent}
 \bar h=s\bar g,\qquad w(h)=s w(g)
 \quad\text{for some }s\in k .
\end{equation}
In all cases,
\[
 Z_G(g)=
 \begin{cases}
  \exp(k\log g+Z),&\bar g\ne0,\\
  \exp(W\oplus Z),&\bar g=0,\ w(g)\ne0,\\
  G,&\bar g=0,\ w(g)=0 .
 \end{cases}
\]
The first two centralizers are abelian and the center of $G$
is $\exp Z$. For every commuting pair we have
\[
 b(\bar g,\bar h)=0,\qquad
 \bar g\otimes w(h)=\bar h\otimes w(g)\quad\text{in }V\otimes W .
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:groupcomm}, commutation is equivalent to the
vanishing of the two components of $[\log g,\log h]$, namely
\[
 b(\bar g,\bar h)=0,\qquad
 q\big(\bar g\otimes w(h)-\bar h\otimes w(g)\big)=0 .
\]
If $\bar g\ne0$, Lemma~\ref{inj} gives $\bar h=s\bar g$ from
the first equation. The second becomes
$q(\bar g\otimes(w(h)-s w(g)))=0$, so the same lemma gives
$w(h)=s w(g)$. Conversely these equalities imply both equations.
The third coordinate is free, and $k\log g+Z$ has zero bracket.

If $\bar g=0$, the sole condition is $q(\bar h\otimes w(g))=0$.
For $w(g)\ne0$ it forces $\bar h=0$ by Lemma~\ref{inj}, giving
the abelian subgroup $\exp(W\oplus Z)$. For $w(g)=0$ it imposes
no condition. Only this last case gives the whole group.
Finally, \eqref{cent} gives the tensor equality if either
projection is nonzero, by putting that element first. If both
projections vanish, both tensors are zero.
\end{proof}

\begin{example}
Consider the commuting pair $(x,0),(0,v)$ in $Q_U$ from
Section~\ref{sec:localcochains}, with $U$ proper and $x,v\ne0$.
Any lifts $g,h$ to $G$ satisfy $[g,h]=\exp(q(x\otimes v))\ne1$
by Lemmas~\ref{lem:groupcomm} and~\ref{inj}. Thus this pair imposes
no symmetry condition on the pullback of $B_U^Q$.
\end{example}

For arbitrary $g,h$ the conjugation formula of
Lemma~\ref{lem:groupcomm} gives
\[
 \overline{ghg^{-1}}=\bar h,\qquad
 w(ghg^{-1})=w(h)+b(\bar g,\bar h).
\]
In particular each conjugacy class has a single image in $V$.

To compare global trivializations on $G$ and $Q$, we need an
automorphism inverting both $\ker\rho=\exp Z$ and $G_{\rm ab}=V$.
Multiplication by $(-1)^j$ in degree $j$ preserves the Lie bracket
because degrees add. It therefore preserves the product in
Lemma~\ref{lem:grouplaw} and gives the involution
\[
 \eta(\exp(x+u+z))=\exp(-x+u-z)
 \qquad(x\in V,\ u\in W,\ z\in Z).
\]

\subsection{Proof of Theorem~\ref{local}}\label{sec:pullback}

Fix $\psi\in\Lambda^3 V^*$. For a subspace $U\subseteq V$
let $\rho_U:H_U\to Q_U$ be the restriction of $\rho$. Then
\[
 H_U=\rho^{-1}(Q_U),\qquad
 H_U\xrightarrow{\ \rho_U\ } Q_U\xrightarrow{\ \pi_U\ } U,
 \qquad c_\psi=\rho^*c_{Q,\psi}.
\]

\begin{proof}
Lemmas~\ref{lem:grouplaw} and~\ref{prop:lowercentral} give the
assertions about the group and its proper subgroups.

For part~(1), let $U$ be a proper subspace of $V$. Choose $L_U$
with $\psi_U=L_U\circ\Jac_U$ by Corollary~\ref{cor:factorization}.
Pulling back the cochain of Lemma~\ref{lem:cycliccorrection} to
$H_U$, we obtain
\[
 \begin{aligned}
 B_U(g,h)&=(\rho_U^*B_U^Q)(g,h)\\
 &=-6L_U(\bar g\otimes w(h))
   -L_U\big((2\bar g+\bar h)\otimes b(\bar g,\bar h)\big).
 \end{aligned}
\]
It is normalized and satisfies
$\delta B_U=-\rho_U^*\pi_U^*\psi_U=c_\psi|_{H_U}$ over $k$.
When $gh=hg$, Proposition~\ref{prop:centralizers} makes the
second term zero in both orders and gives
$\bar g\otimes w(h)=\bar h\otimes w(g)$ for the first.
Hence $B_U(g,h)=B_U(h,g)$. In multiplicative notation,
$j_U=\zeta^{B_U}$ satisfies $\delta j_U=\omega_\psi|_{H_U}$
and is symmetric on commuting pairs. Restricting $j_U$ to any
subgroup of $H_U$ proves part~(1).

For part~(2), if $\psi$ vanishes on $\ker\Jac$, then it factors
through $\Jac$ by Corollary~\ref{cor:factorization}. Taking $U=V$
in the preceding construction gives a global trivialization over
$k$ and hence over $A$. Conversely, suppose $B:G^2\to A$ satisfies
$\delta B=\iota\circ c_\psi$. By Lemma~\ref{prop:inflation}, it
suffices to show that $[c_{Q,\psi}]=0$. We use the involution
$\eta$ of Section~\ref{sec:centralizers} to descend a trivialization
of $2c_\psi$ to $Q$.

Since $\ker\rho=\exp Z$ maps to zero in $V$, the coboundary
vanishes on triples with an entry in $\exp Z$.
By Lemma~\ref{lem:qcochain}, $\chi_B:\exp Z\times G\to A$
factors through $\exp Z\times V$. For $u\in\exp Z$ and $g\in G$,
we obtain
\[
 \chi_{\eta^*B}(u,g)=\chi_B(\eta(u),\eta(g))=\chi_B(u,g)
\]
by biadditivity, since $\eta$ inverts both inputs of the pairing.
On the other hand $\eta^*c_\psi=-c_\psi$ by trilinearity.
Thus $B-\eta^*B$ has zero pairing and its coboundary $2\delta B$
still vanishes whenever an argument belongs to $\ker\rho$.
Applying Lemma~\ref{lem:qcochain} again gives
\[
 B-\eta^*B=\rho^*D+\delta f,\qquad D:Q^2\to A,\quad f:G\to A .
\]
Taking coboundaries and using surjectivity of $\rho$ yields
$\delta D=2(\iota\circ c_{Q,\psi})$ on $Q$.
Hence $2[c_{Q,\psi}]=0$. This class is killed by $p$, so it
vanishes since $p$ is odd. We have canceled $2$ on the
$p$-torsion subgroup of cohomology, without dividing any
$A$-valued cochain. Lemma~\ref{prop:inflation} now gives a
factorization of $\psi$ through $\Jac$, proving part~(2).

Finally $\ip{\phi}{\tau}=1$ with $\tau\in\ker\Jac$ gives
$[c_\phi]\ne0$. The class is killed by $p$ and thus has order
$p$. Part~(1) gives essentiality and the asserted symmetry.
\end{proof}

Thus the classes obtained in $H^3(G,A)$ are parametrized by
the $n$-dimensional space $(\ker\Jac)^*$. For
$\psi_1,\psi_2\in\Lambda^3 V^*$ we have
$c_{\psi_1}-c_{\psi_2}=c_{\psi_1-\psi_2}$, so part~(2) gives
\[
 [c_{\psi_1}]=[c_{\psi_2}]
 \quad\Longleftrightarrow\quad
 \psi_1|_{\ker\Jac}=\psi_2|_{\ker\Jac}.
\]
Every functional on $\ker\Jac$ extends to $\Lambda^3 V$ by
completing a basis. Each nonzero parameter therefore gives an
essential class with the local symmetry in part~(1).

\section{Drinfeld centers of categories of graded vector spaces}\label{sec:center}

Let $G$ and $\omega$ be as in Theorem~\ref{local}. To prove the
first assertion of Theorem~\ref{counter}, we need a single bijection
between the simple labels of $\C_0=\Zc(\VEC_G)$ and
$\C_\omega=\Zc(\VEC_G^\omega)$ that works for all links with fewer
than $3n$ components. We construct this bijection in
Proposition~\ref{prop:commonlabels}.

We match simple objects with the same conjugacy class $C=[g]$
and the same irreducible representation $\chi$ of the centralizer
$Z_G(g)$. Upon restriction to a subgroup, $C$ may split into
several conjugacy classes. For this reason we will show that the
two objects have the same underlying graded space and that the
actions of $Z_G(x)$ on the component of degree $x$ agree for
\emph{every} $x\in C$.

For a general $3$-cocycle $\nu$, the representation $\chi$ is
projective, with a multiplier determined by $\nu$. We first recall
the description of $\Zc(\VEC_G^\nu)$ in our conventions. We then
compute the braiding and twist for $\nu=1,\omega$ and show why
ordinary representations suffice in both cases.

\subsection{Graded vector spaces and their Drinfeld center}\label{sec:gradedcenter}

In the first three subsections $G$ is any finite group and
$\nu:G^3\to U(1)$ is any normalized $3$-cocycle. Thus $\nu$ is
one when any argument is the identity, and
\[
 \nu(b,g,h)\nu(a,bg,h)\nu(a,b,g)
 =\nu(ab,g,h)\nu(a,b,gh).
\]
We write $\VEC_G$ for $\VEC_G^1$, where $1$ denotes the constant
cocycle. All graded vector spaces in this section are over $\CC$.

An object $X$ of $\VEC_G^\nu$ is a finite-dimensional vector space
$X=\bigoplus_{a\in G}X_a$. We call $X_a$ the \emph{fiber} of
degree $a$ and $\{a:X_a\ne0\}$ the \emph{support} of $X$.
Morphisms are degree-preserving linear maps.
Degrees multiply from left to right, so
\[
 (X\otimes Y)_g=\bigoplus_{ab=g} X_a\otimes Y_b .
\]
Let $L_a$ be the one-dimensional space concentrated in degree $a$.
The unit is $L_1$ and $L_a\otimes L_b\cong L_{ab}$.
The forward associator of \cite[Exercise~3.7]{CRW} acts on
homogeneous vectors $x_a\in X_a$, $y_b\in Y_b$ and $m_g\in M_g$ by
\[
 \alpha_{X,Y,M}\big((x_a\otimes y_b)\otimes m_g\big)
   =\nu(a,b,g)\,x_a\otimes(y_b\otimes m_g).
\]
The cocycle identity above is precisely the pentagon on four
graded lines, and normalization gives the triangle identity with
the usual unit isomorphisms. The dual is graded by
$(X^*)_a=(X_{a^{-1}})^*$. The $L_a$ are the simple objects,
all of which are invertible.

For noncommuting $a,b$ the ordinary flip on $L_a\otimes L_b$
would change degree. An object of the center comes with a choice
of maps that exchange the factors while preserving degree.
By \cite[Definition~3.57]{CRW}, such an object is a pair $(M,\sigma^M)$
consisting of a graded space and a \emph{half-braiding}, a family
of isomorphisms
\[
 \sigma_X^M:M\otimes X\longrightarrow X\otimes M
 \qquad (X\in\VEC_G^\nu)
\]
natural in $X$. Moving $M$ past the unit is the identity. Moving
it past $X\otimes Y$ must agree with moving it first past $X$ and
then past $Y$, inserting the associators to change parentheses.
Explicitly, reading composites from right to left, the
half-braiding hexagon is
\[
 \sigma^M_{X\otimes Y}
 =\alpha^{-1}_{X,Y,M}(\id_X\otimes\sigma^M_Y)
    \alpha_{X,M,Y}(\sigma^M_X\otimes\id_Y)\alpha^{-1}_{M,X,Y}.
\]
A morphism $f:M\to N$ in the center is a graded map satisfying
\[
 (\id_X\otimes f)\circ\sigma_X^M=\sigma_X^N\circ(f\otimes\id_X)
 \qquad\text{for every }X .
\]
We often denote $(M,\sigma^M)$ simply by $M$. The braiding of the
center is $c_{M,N}=\sigma_N^M$. The half-braiding of $M\otimes N$
moves $N$ past $X$ first and then $M$ past $X$.

Since $\nu$ takes values in $U(1)$, graded Hilbert spaces give the
standard realization of $\VEC_G^\nu$ as a unitary fusion category
\cite[Proposition~5.15]{GHR}. Its center with the canonical ribbon
structure is a unitary modular tensor category up to ribbon
equivalence \cite[Theorems~1.2 and~6.4]{Mug},
\cite[Theorem~3.58 and the discussion following Remark~3.61]{CRW}.
We work with all half-braidings. A half-braiding need not be
unitary for a given inner product, but the inclusion of the full
subcategory with unitary half-braidings is a monoidal equivalence
\cite[Theorem~6.4]{Mug}. It preserves the braiding by definition
and the pivotal structure inherited from $\VEC_G^\nu$ by
\cite[Proposition~3.9]{Mug}, hence also the twist.

\subsection{Half-braidings and projective representations}\label{sec:halfbraidings}

Since every graded space is a direct sum of graded lines, naturality
determines $\sigma^M$ from the maps $\sigma^M_{L_a}$. We use their
\emph{inverses} to obtain operators acting on the left
\cite[Proposition~2.20]{HLR}. For the corresponding right action
see \cite[Proposition~3.2]{Maj}.

Write ${}^ag=aga^{-1}$. Moving a vector of degree $a$ past one
of degree $g$ by the inverse half-braiding changes the latter
degree to ${}^ag$, since $ag=({}^ag)a$. To compare moving two
lines separately with moving their tensor product, put
\[
 K^\nu_g(a,b)=
 \frac{\nu(a,b,g)\,\nu({}^{ab}g,a,b)}{\nu(a,{}^bg,b)}
 \qquad(a,b,g\in G).
\]

\begin{lemma}\label{lem:halfoperators}
An object of $\Zc(\VEC_G^\nu)$ is equivalently a $G$-graded space
$M$ with invertible linear operators $A_a^M$ for $a\in G$ such that,
writing $A_a=A_a^M$, we have
\[
 A_1=\id_M,\qquad A_a(M_g)=M_{{}^ag},\qquad
 A_a A_b\big|_{M_g}=K^\nu_g(a,b)^{-1} A_{ab}\big|_{M_g}.
\]
The inverse half-braiding is given on homogeneous vectors by
\[
 (\sigma_X^M)^{-1}(x_a\otimes m_g)=A_a^M m_g\otimes x_a .
\]
Morphisms are precisely the graded maps intertwining the operators.
\end{lemma}
\begin{proof}
Take $0\ne x_a\in L_a$. Writing the image of $x_a\otimes m_g$
under $(\sigma_{L_a}^M)^{-1}$ as $A_a^M m_g\otimes x_a$ defines
$A_a^M$ independently of the choice of $x_a$. Preservation of
degree gives an isomorphism $M_g\to M_{{}^ag}$. Naturality for
maps $L_a\to X$ gives the formula for every $x_a\in X_a$.
The unit condition gives $A_1=\id_M$.

Consider the inverse half-braiding on $(L_a\otimes L_b)\otimes M$.
Moving the two lines together past $M_g$ gives $A_{ab}$.
To move them one at a time,
first reassociate forward and apply $A_b$. The degree in $M$ is
now ${}^bg$. Reassociate back, apply $A_a$, and reassociate
forward to put the two lines back together. The hexagon gives
\[
 A_{ab}=\nu(a,b,g)\,\nu(a,{}^bg,b)^{-1}\,
           \nu({}^{ab}g,a,b)\,A_a A_b
 \qquad\text{on }M_g .
\]
This gives the asserted multiplication law.

Conversely, the formula for $(\sigma_X^M)^{-1}$ defines a natural
graded isomorphism for every $X$. The multiplication law gives
the hexagon on every pair of graded lines and hence on all graded
spaces by linearity. On the $L_a$ the morphism condition is precisely
the intertwining relation.
\end{proof}

\begin{remark}\label{rem:inverses}
Hannah, Laugwitz and Ros Camacho use the inverse cocycle in the
forward associator. Substituting $\nu^{-1}$ in \cite[Eq.~(2.7)]{HLR}
gives $K^\nu_g(a,b)^{-1}$. For abelian groups see also
\cite[Eqs.~(2.5)--(2.6)]{LT}.

Kulkarni, Mignard and Schauenburg \cite[pp.~5--6]{KMS} use our
forward associator and the direction $X\otimes M\to M\otimes X$
of our inverse half-braiding. With $K^\nu_g(a,b)$ as in their
Eq.~(2.4), their Eq.~(2.3) as printed reads
$A_a A_b=K^\nu_g(a,b)A_{ab}$ on $M_g$. Our calculation from the
hexagon gives $A_{ab}=K^\nu_g(a,b)A_a A_b$.
\end{remark}

We next compute the operators on a tensor product. For
$m_g\in M_g$ and $n_h\in N_h$, the vector $m_g\otimes n_h$ has
degree $gh$. The inverse half-braiding moves $L_a$ past $M$
and then past $N$. Starting with $L_a\otimes(M\otimes N)$, the
three changes of parentheses use
an inverse, a forward and an inverse associator. Hence
\[
 A_a^{M\otimes N}(m_g\otimes n_h)
 =\nu(a,g,h)^{-1}\nu({}^ag,a,h)\nu({}^ag,{}^ah,a)^{-1}
    (A_a^M m_g\otimes A_a^N n_h).
\]
This is \cite[Eq.~(2.8) and Lemmas~2.17--2.18]{HLR} with the
same substitution $\nu^{-1}$. Inverting the map in
Lemma~\ref{lem:halfoperators} gives the braiding
\[
 c_{M,N}(m_g\otimes n_h)=n_h\otimes(A_h^M)^{-1}m_g .
\]
In general, $(A_h^M)^{-1}$ and $A_{h^{-1}}^M$ can differ. Indeed,
applying the multiplication law to $h,h^{-1}$ gives
\[
 (A_h^M)^{-1}\big|_{M_g}
   =K_g^\nu(h,h^{-1})\,A_{h^{-1}}^M\big|_{M_g}.
\]

We use the canonical positive spherical structure.
The forgetful functor to $\VEC_G^\nu$ preserves pivotal traces
\cite[Proposition~3.9]{Mug}. Each $L_g$ is invertible and has
positive dimension, hence dimension one. Decomposing the
underlying space into copies of the $L_g$ therefore gives
\[
 \tr(f)=\sum_{g\in G}\Tr(f|_{M_g}),\qquad
 d_M=\tr(\id_M)=\sum_{g\in G}\dim_\CC M_g
\]
for every endomorphism $f$ of $M$ in the center, where $\Tr$ is
the ordinary linear trace \cite[p.~5]{KMS}.

\subsection{Simple objects}\label{sec:simples}

For $g\in G$ write $[g]=\{{}^ag:a\in G\}$ and
$Z_G(g)=\{a\in G:ag=ga\}$. Let $M$ be an object of
$\Zc(\VEC_G^\nu)$. By Lemma~\ref{lem:halfoperators}, the sum of
the fibers of $M$ over a conjugacy class is a subobject of $M$.
Since $A_a$ maps $M_g$ isomorphically onto $M_{{}^ag}$, a simple
object is supported on exactly one conjugacy class. We will show
that if $M$ is supported in $[g]$, the projective representation
of $Z_G(g)$ on $M_g$ determines $M$ up to isomorphism.

We first establish the twisted $2$-cocycle identity for $K_g^\nu$.
Its restriction to $Z_G(g)$ shows that the multiplier
$(K_g^\nu)^{-1}$ of this representation is a $2$-cocycle.
In Proposition~\ref{prop:projectiveclassification} we will use
the full identity to reconstruct $M$ from the representation.

Write the $3$-cocycle identity for $\nu$ as
\[
 (\delta\nu)(a,b,c,d)
 =\frac{\nu(b,c,d)\nu(a,bc,d)\nu(a,b,c)}
        {\nu(ab,c,d)\nu(a,b,cd)}=1.
\]
For $a,b,c,g\in G$ put $x={}^cg$, $y={}^bx$ and $z={}^ay$.
Moving $g$ to the left one place at a time and conjugating it
at each step as in the definition of $K_g^\nu$ gives
\[
 (a,b,c,g)\longrightarrow(a,b,x,c)\longrightarrow(a,y,b,c)
 \longrightarrow(z,a,b,c).
\]
Taking the alternating product of the $3$-cocycle identities
for these four tuples, we obtain
\[
 1=\frac{(\delta\nu)(a,b,c,g)(\delta\nu)(a,y,b,c)}
         {(\delta\nu)(a,b,x,c)(\delta\nu)(z,a,b,c)}
  =\frac{K_g^\nu(a,bc)K_g^\nu(b,c)}
         {K_g^\nu(ab,c)K_x^\nu(a,b)}.
\]
Indeed, the factors involving $cg=xc$, $bx=yb$ and $ay=za$
cancel in pairs, as do the two copies of $\nu(a,b,c)$.
Grouping the remaining factors by the definition of $K_g^\nu$
gives the second equality. Thus
\[
 K^\nu_g(a,bc)K^\nu_g(b,c)
 =K^\nu_g(ab,c)K^\nu_{{}^cg}(a,b).
\]
See also \cite[Eq.~(8)]{DavSim}. On $Z_G(g)$ we have ${}^cg=g$,
so this is the ordinary $2$-cocycle identity. Since
$K_g^\nu(1,a)=K_g^\nu(a,1)=1$ by normalization of $\nu$,
both $K_g^\nu$ and its reciprocal are normalized $2$-cocycles
on $Z_G(g)$.

By a \emph{projective representation} with multiplier $(K_g^\nu)^{-1}$
we mean a map $\chi:Z_G(g)\to\GL(W_\chi)$ on a finite-dimensional
complex vector space $W_\chi$ satisfying
\[
 \chi(1)=\id_{W_\chi},\qquad
 \chi(s)\chi(t)=K^\nu_g(s,t)^{-1}\chi(st)
 \qquad(s,t\in Z_G(g)).
\]
We use $\chi(s)$ for the operator itself. A morphism is a linear
map intertwining the operators for every $s$. For an object $M$
of the center, Lemma~\ref{lem:halfoperators} gives a projective
representation
\[
 \chi_M:Z_G(g)\longrightarrow\GL(M_g),\qquad
 \chi_M(s)=A_s^M|_{M_g}
\]
with multiplier $(K_g^\nu)^{-1}$. We call $\chi_M$ the
\emph{charge} of $M$ at $g$.

We recall the classification of simple objects
\cite[Lemmas~2.3--2.4, Corollary~2.5 and Proposition~3.1]{DavSim}
and give the construction in our coordinates. Davydov and Simmons
use our inverse half-braiding and the opposite direction for the
associator. Taking their cocycle to be $\alpha=\nu^{-1}$ gives
$\alpha(a,b\mid g)=K^\nu_g(a,b)$ in \cite[Eqs.~(4)--(6)]{DavSim},
so their Lemma~2.4 uses the same reciprocal multiplier.

\begin{proposition}\label{prop:projectiveclassification}
Fix $g$ in a conjugacy class $C$ of $G$. Taking the fiber of degree
$g$ gives a $\CC$-linear equivalence between the full subcategory
of $\Zc(\VEC_G^\nu)$ consisting of objects supported in $C$ and
the category of finite-dimensional projective representations of $Z_G(g)$ with
multiplier $(K_g^\nu)^{-1}$. Consequently the simple objects with
support $C$ are parametrized by the isomorphism classes of irreducible
representations with this multiplier.
\end{proposition}
\begin{proof}
Write $\Zc_C$ and $\mathcal R_g$ for the two categories in the
statement. Taking the fiber at $g$ gives the $\CC$-linear functor
\[
 F_g:\Zc_C\longrightarrow\mathcal R_g,\qquad
 F_g(M)=(M_g,\chi_M),\qquad F_g(T)=T|_{M_g},
\]
where $T:M\to N$ is a morphism in $\Zc_C$.

To prove full faithfulness and essential surjectivity, we first
express the operators $A_a^M$ in terms of the charge $\chi_M$.
For each $x\in C$ choose $t_x\in G$ with ${}^{t_x}g=x$, taking
$t_g=1$. Use $A_{t_x}^M:M_g\to M_x$ to identify each fiber with
$M_g$. For $a\in G$ and $x\in C$ put
\[
 y={}^ax,\qquad s(a,x)=t_y^{-1}at_x\in Z_G(g).
\]
Indeed, $at_x$ and $t_y$ both conjugate $g$ to $y$. Applying
Lemma~\ref{lem:halfoperators} to the two factorizations
$at_x=t_y s(a,x)$ gives, on $M_g$,
\[
 K^\nu_g(a,t_x)A_a^M A_{t_x}^M
 = A_{at_x}^M
 = K^\nu_g(t_y,s(a,x))A_{t_y}^M A_{s(a,x)}^M .
\]
Thus in the chosen coordinates the map $A_a^M:M_x\to M_y$ is given by
\[
 (A_{t_y}^M)^{-1} A_a^M A_{t_x}^M\big|_{M_g}
 =q_\nu(a,x)\,\chi_M(s(a,x)),\qquad
 q_\nu(a,x)=\frac{K^\nu_g(t_y,s(a,x))}{K^\nu_g(a,t_x)} .
\]
For fixed $g$, $q_\nu$ depends only on $\nu$ and the $t_x$, so it
is independent of~$M$.

For full faithfulness, let $S:M_g\to N_g$ intertwine $\chi_M$
and $\chi_N$. Any morphism $T:M\to N$ with $F_g(T)=S$
intertwines $A_{t_x}^M$ and $A_{t_x}^N$, so
\[
 T_x:=T|_{M_x}=A_{t_x}^N\,S\,(A_{t_x}^M)^{-1}:M_x\longrightarrow N_x .
\]
Conversely, define $T=\bigoplus_{x\in C}T_x$ by this formula.
Then $T_g=S$ since $t_g=1$. In the chosen coordinates $T_x$
is represented by $S$ for every $x$. Thus, after canceling
$q_\nu(a,x)$, the condition $T_y A_a^M=A_a^N T_x$ for $y={}^ax$
reduces to
\[
 S\chi_M(s(a,x))=\chi_N(s(a,x))S,
\]
which holds by hypothesis. Hence $S$ extends uniquely to a
morphism in $\Zc_C$, proving full faithfulness.

For essential surjectivity, let $(W_\chi,\chi)\in\mathcal R_g$.
We use the coordinate formula to construct an object with charge
$\chi$ at $g$. Place a copy of $W_\chi$ in each degree $x\in C$
and zero in all other degrees. Denote the inclusions by $\iota_x$
and set
\[
 M=\bigoplus_{x\in C}\iota_x(W_\chi),\qquad
 A_a\iota_x(w)=q_\nu(a,x)\,\iota_y\big(\chi(s(a,x))w\big)
 \quad (y={}^ax).
\]
Each $A_a$ is invertible since it permutes the summands by
isomorphisms, and normalization gives $A_1=\id_M$. To apply
Lemma~\ref{lem:halfoperators}, it remains to verify the
multiplication law on $M_x$. For $a,b\in G$ put
\[
 x'={}^bx,\qquad z={}^ax',\qquad u=s(b,x),\qquad r=s(a,x').
\]
Then $ru=t_z^{-1}abt_x=s(ab,x)$. Since
$\chi(r)\chi(u)=K^\nu_g(r,u)^{-1}\chi(ru)$, the maps
$A_aA_b$ and $K^\nu_x(a,b)^{-1}A_{ab}$ from $M_x$ to $M_z$
are represented, respectively, by
\[
 \frac{q_\nu(a,x')q_\nu(b,x)}{K^\nu_g(r,u)}\,\chi(ru)
 \qquad\text{and}\qquad
 \frac{q_\nu(ab,x)}{K^\nu_x(a,b)}\,\chi(ru).
\]

To compare the coefficients, note that $bt_x=t_{x'}u$ and
$at_{x'}=t_zr$. Expanding $q_\nu$ and applying the twisted
$2$-cocycle identity successively to $(a,b,t_x)$, $(a,t_{x'},u)$
and $(t_z,r,u)$, we obtain
\[
 \begin{aligned}
 K^\nu_x(a,b)q_\nu(a,x')q_\nu(b,x)
 &=\frac{K^\nu_x(a,b)K^\nu_g(t_z,r)K^\nu_g(t_{x'},u)}
         {K^\nu_g(a,t_{x'})K^\nu_g(b,t_x)}\\
 &=\frac{K^\nu_g(a,bt_x)K^\nu_g(t_{x'},u)K^\nu_g(t_z,r)}
         {K^\nu_g(ab,t_x)K^\nu_g(a,t_{x'})}\\
 &=\frac{K^\nu_g(at_{x'},u)K^\nu_g(t_z,r)}
         {K^\nu_g(ab,t_x)}\\
 &=\frac{K^\nu_g(t_z,ru)K^\nu_g(r,u)}{K^\nu_g(ab,t_x)}\\
 &=q_\nu(ab,x)K^\nu_g(r,u).
 \end{aligned}
\]
Here the first application uses ${}^{t_x}g=x$ and the other two
use ${}^ug=g$ since $u\in Z_G(g)$.
Thus the two coefficients agree, proving the multiplication law.

By Lemma~\ref{lem:halfoperators} we now have an object
$X^\nu_{(C,\chi)}=(M,\sigma^M)$ of $\Zc_C$ with half-braiding
\[
 \sigma_Y^M(\iota_x(w)\otimes u_a)
   =u_a\otimes A_a^{-1}\iota_x(w)
 \qquad(u_a\in Y_a,\ Y\in\VEC_G^\nu).
\]
Since $t_g=1$ and $K^\nu_g$ is normalized, we have
$A_s\iota_g=\iota_g\chi(s)$ for $s\in Z_G(g)$. Hence $\iota_g$
identifies $(W_\chi,\chi)$ with $F_g(X^\nu_{(C,\chi)})$. Thus
$F_g$ is essentially surjective and hence an equivalence.
In particular, the isomorphism class of $X^\nu_{(C,\chi)}$ is
independent of the choices of $t_x$.

Since $\Zc_C$ is closed under subobjects, $F_g$ identifies the
simple objects of the center supported in $C$ with the irreducible
representations in $\mathcal R_g$.
\end{proof}

\begin{remark}
For $\nu=1$ all the scalars $q_\nu(a,x)$ in
Proposition~\ref{prop:projectiveclassification} are one. The
operators $A_a$ then give the usual induced representation
$\operatorname{Ind}_{Z_G(g)}^G W_\chi$. In the $D(G)$ convention of
\cite[Appendix~D, Eqs.~(D.3)--(D.5) and Proposition~D.2]{CRW},
a vector of degree~$x$ has \emph{flux}~$x^{-1}$. Indeed, the
fluxes in a tensor product multiply in reverse order, in agreement
with $(xy)^{-1}=y^{-1}x^{-1}$.

Thus the label $([g],\chi)$ corresponds to the flux class
$[g^{-1}]$ with charge $\chi$ on $Z_G(g^{-1})=Z_G(g)$. If we use
$r=ug^{-1}u^{-1}$ as the flux representative, $A_u$ identifies
$M_g$ with $M_{r^{-1}}$. Under this identification the action of
$Z_G(r)$ on $M_{r^{-1}}$ is given by
$h\mapsto\chi(u^{-1}hu)$, since $A_h A_u=A_u A_{u^{-1}hu}$.
\end{remark}

\subsection{Ribbon structures for the two cocycles}\label{sec:centeroperators}

We return to the group $G$ of Theorem~\ref{local} and the alternating
$3$-form $\phi$ chosen in Section~\ref{sec:choice}. Recall that
$k=\FF_p$, $p\ge5$, and $d=\dim_k V=3n$. By
Lemma~\ref{prop:lowercentral} the abelianization map is
$G\to V$, $g\mapsto\bar g$, where $V$ is written additively.
With $\zeta=\exp(2\pi\mathrm i/p)$ we have
\[
 \omega(g,h,r)=\zeta^{c_\phi(g,h,r)},\qquad
 c_\phi(g,h,r)=-\phi(\bar g,\bar h,\bar r)\in k.
\]
From now on $\nu$ denotes either $1$ or $\omega$. For these two
cocycles the operators of Lemma~\ref{lem:halfoperators} give a
projective representation of $G$ on each simple object. We first
compute the multiplier and then the braiding and twist.

Let $M,N\in\Zc(\VEC_G^\nu)$ and write $A_a=A_a^M$ when working
with $M$ alone. For $x=tgt^{-1}$ we have
$\bar x=\bar t+\bar g-\bar t=\bar g$. Since a simple object is
supported on one conjugacy class, all its degrees have the same
image in $V$. We call this image its \emph{projected degree}.

Since $\nu$ factors through $V$, conjugating any one of its arguments
does not change its value. Hence
\[
 K_g^\nu(a,b)
 =\nu(a,b,g)\,\nu(a,g,b)^{-1}\,\nu(g,a,b)
 =\nu(g,a,b)^3 .
\]
Indeed, a cyclic permutation preserves $\phi$ and a transposition
negates it. In particular, $K_g^\nu$ depends on $g$ only through
$v=\bar g$. Write $\mu_v^\nu(a,b)=K_g^\nu(a,b)^{-1}$. Taking the
reciprocal cancels the minus sign in $c_\phi$, so
Lemma~\ref{lem:halfoperators} gives
\begin{equation}\label{projrep}
 A_a A_b\big|_{M_g}=\mu_{\bar g}^\nu(a,b)\,A_{ab}\big|_{M_g},\qquad
 \mu_v^\nu(a,b)=
 \begin{cases}
  1 &\text{if }\nu=1,\\
  \zeta^{3\phi(v,\bar a,\bar b)} &\text{if }\nu=\omega .
 \end{cases}
\end{equation}
Here and below exponents of $\zeta$ are computed in $k$. We omit
the superscript in $\mu_v^\nu$ when $\nu$ is understood.
Remark~\ref{rem:checksign} gives an independent check of the sign
in \eqref{projrep} using the braid relation.

In Section~\ref{sec:simples} we restricted $K_g^\nu$ to $Z_G(g)$
to obtain a $2$-cocycle. Here $K_{{}^cg}^\nu=K_g^\nu$ for every
$c\in G$, so the twisted identity gives the ordinary $2$-cocycle
identity on all of $G$,
\[
 \mu_v(a,b)\mu_v(ab,c)=\mu_v(b,c)\mu_v(a,bc),\qquad
 \mu_v(1,a)=\mu_v(a,1)=1 .
\]
In fact, $\mu_v$ is multiplicative in each argument by bilinearity
of the exponent in $\bar a,\bar b$. Since each $A_a$ preserves
$\bigoplus_{\bar g=v}M_g$, equation~\eqref{projrep} gives a projective
representation of $G$ on this sum with multiplier $\mu_v$. If $M$
is simple of projected degree $v$, the sum is all of $M$.

We also need the action on a tensor product. The scalar in the
tensor product formula of Section~\ref{sec:halfbraidings} reduces to
\[
 \nu(a,g,h)^{-1}\nu(g,a,h)\nu(g,h,a)^{-1}
 =K_a^\nu(g,h)^{-1}=\mu_{\bar a}(g,h).
\]
Thus for $m_g\in M_g$ and $n_h\in N_h$ we have
\[
 A_a^{M\otimes N}(m_g\otimes n_h)
 =\mu_{\bar a}(g,h)\,(A_a^M m_g\otimes A_a^N n_h).
\]
For the duality maps we will use $\mu_{\bar a}(g,g^{-1})=1$,
which follows by alternation.

\begin{lemma}\label{lem:crossingtwist}
In both centers we have
\[
 c_{M,N}(m_g\otimes n_h)=n_h\otimes A^M_{h^{-1}}m_g,\qquad
 \theta_M(m_g)=A^M_{g^{-1}}m_g .
\]
\end{lemma}
\begin{proof}
For the braiding, it suffices by Section~\ref{sec:halfbraidings}
to compute $(A_a^M)^{-1}$. Since $\mu_v(a,a^{-1})=\mu_v(a^{-1},a)=1$
for all $v$, equation~\eqref{projrep} gives
$(A_a^M)^{-1}=A_{a^{-1}}^M$. This proves the first formula.

For the twist we use $\theta_M=u_M^{-1}j_M$ as in
Section~\ref{sec:ribbon} and \cite[Lemma~3.43]{CRW}. We first
identify $j_M$ and then compute $u_M$. Both steps use the fact
that $\nu$ is one whenever the three degrees have linearly
dependent images in $V$.

\emph{Step 1.} We show that the duality and pivotal maps are the
usual ones on the underlying vector spaces. In $\VEC_G^\nu$ take
$(M^*)_{g^{-1}}=(M_g)^*$ with the ordinary evaluation and
coevaluation. In each triangle identity two of the degrees come
from the coevaluation and are inverses of one another. Thus the
associator acts by the scalar one and the identity reduces to that
for vector spaces.

For the dual in the center, regard $f\in(M_g)^*$ as zero on the
other fibers. Since the tensor product scalar on inverse degrees
is one, equivariance of evaluation requires
$(A_a^{M^*}f)(A_a^M m_g)=f(m_g)$. Accordingly, put
\[
 A_a^{M^*}f=f\circ(A_a^M)^{-1}\in(M_{{}^ag})^* .
\]
This has the required degree $({}^ag)^{-1}={}^a(g^{-1})$.
For $a,b\in G$, equation~\eqref{projrep} on $M_g$ gives
\[
 A_a^{M^*}A_b^{M^*}f
 =f\circ(A_a^M A_b^M)^{-1}
 =\mu_{\bar g}(a,b)^{-1}A_{ab}^{M^*}f
 =\mu_{-\bar g}(a,b)A_{ab}^{M^*}f .
\]
Thus the dual operators satisfy \eqref{projrep} in degree $g^{-1}$.
Evaluation is equivariant by construction on $(M_g)^*\otimes M_g$
and vanishes on $(M_g)^*\otimes M_h$ for $h\ne g$ both before and
after conjugation. For coevaluation, $A_a^{M\otimes M^*}$ carries
the tensor representing $\id_{M_g}$ to the one representing
$\id_{M_{{}^ag}}$. Hence their sum over $g$ is invariant.

To identify the canonical pivotal map, first consider a graded
line $L_g$ in $\VEC_G^\nu$. Write $j_{L_g}$ as $\lambda_g$ times
the usual map to the double dual. With the duality maps just
chosen, the right trace formula of Section~\ref{sec:ribbon} gives
\[
 \lambda_g=\eu_{L_g^*}(j_{L_g}\otimes\id_{L_g^*})\cu_{L_g}
           =d_{L_g}=1,
\]
where the last equality follows from Section~\ref{sec:halfbraidings}.
Naturality for the maps $L_g\to M$ in $\VEC_G^\nu$ now gives
$j_M(m)(f)=f(m)$. The center inherits this pivotal structure
from $\VEC_G^\nu$ \cite[Proposition~3.9]{Mug}.

\emph{Step 2.} We compute the Drinfeld isomorphism $u_M$ on $M_g$.
Choose a basis $e_{h,i}$ of each $M_h$ with dual basis $e^{h,i}$.
The first map in \eqref{eq:drinfeldmap} inserts
\[
 \cu_{M^*}(1)=\sum_{h,i} e^{h,i}\otimes j_M(e_{h,i})
\]
to the right of $m_g$. Since $e^{h,i}$ has degree $h^{-1}$,
the crossing sends $m_g\otimes e^{h,i}$ to
$e^{h,i}\otimes A_h^M m_g$. All degrees in the reassociations
project into $k\bar g+k\bar h$, so the associators act by the
scalar one. Evaluation gives
\[
 (j_M^{-1}u_M)(m_g)
 =\sum_{h,i} e^{h,i}(A_h^M m_g)e_{h,i}=A_g^M m_g .
\]
Indeed, the pairing vanishes unless ${}^hg=h$, or equivalently
$h=g$. Since $A_g^M$ preserves $M_g$, taking the inverse on
this fiber gives $\theta_M(m_g)=A_{g^{-1}}^M m_g$.
\end{proof}

\begin{remark}\label{rem:reverse}
For the reverse braiding $c^{\rm rev}_{M,N}=(c_{N,M})^{-1}$ we
keep the pivotal structure. Then
\[
 c^{\rm rev}_{M,N}(m_g\otimes n_h)=A_g^N n_h\otimes m_g,\qquad
 \theta^{\rm rev}_M(m_g)=A_g^M m_g .
\]
Indeed, $c^{\rm rev}_{M,N}$ is the inverse half-braiding of $N$
evaluated at $M$. In the calculation of $u_M^{\rm rev}$ the
crossing now acts on the dual vector. Using the same basis as
above, we obtain
\[
 (A_g^{M^*}e^{h,i})(m_g)=e^{h,i}(A_{g^{-1}}^M m_g),
\]
which vanishes unless $h=g$. Thus $j_M^{-1}u_M^{\rm rev}$ acts
on $M_g$ by $A_{g^{-1}}^M$, proving the second formula. In
particular, $\theta_M^{\rm rev}=\theta_M^{-1}$.

With the substitution of Remark~\ref{rem:inverses}, the formulas
for $c^{\rm rev}$ and $\theta^{\rm rev}$ agree with those in
\cite[Lemma~2.19 and Proposition~2.21]{HLR}, respectively.
The braiding used for the center in \cite[Proposition~2.20]{HLR}
is the reverse of the one in their Lemma~2.19 and hence agrees
with our $c$.
\end{remark}

\subsection{A common labeling of simple objects}\label{sec:charges}

By Proposition~\ref{prop:projectiveclassification}, to obtain the
same labels for $\C_0$ and $\C_\omega$ it suffices to show that
$\mu_{\bar g}^\omega$ is trivial on $Z_G(g)\times Z_G(g)$ for each $g$.
To compare the actions on every fiber we need a stronger
statement. Indeed, for $x\in[g]$ and $a\in Z_G(x)$ the numerator
of $q_\nu(a,x)$ in Section~\ref{sec:simples} is
$K_g^\nu(t_x,t_x^{-1}at_x)$. The second argument centralizes $g$,
but the first need not.

\begin{lemma}\label{lem:chargemultiplier}
Let $g\in G$ and $v=\bar g\in V$. In either center, for any $x\in[g]$ we have
\[
 \mu_v(a,b)=\mu_v(b,a)=1
 \qquad(a\in Z_G(x),\ b\in G).
\]
In particular, for every object $M$ in either center, the map
$a\mapsto A_a^M|_{M_x}$ is an ordinary representation of $Z_G(x)$.
\end{lemma}
\begin{proof}
Let $x\in[g]$ and $a\in Z_G(x)$. We have $\bar x=\bar g=v$.
If $v=0$, i.e., $g\in[G,G]$, then $\mu_0$ is identically one
by \eqref{projrep}. If $v\ne0$, Proposition~\ref{prop:centralizers}
applied to $x$ gives $\bar a\in kv$ by \eqref{cent}. Hence
\[
 \phi(v,\bar a,\bar b)=\phi(v,\bar b,\bar a)=0
 \qquad(b\in G)
\]
by alternation. This proves both identities by \eqref{projrep}.
For $a,b\in Z_G(x)$ the operators preserve $M_x$ and their product
on $M_x$ is $A_{ab}$.
\end{proof}

For a finite group $S$ let $\Irr(S)$ be a full set of inequivalent
irreducible complex representations of $S$. For each conjugacy
class $C$ fix $g\in C$
and choose $t_x\in G$ with ${}^{t_x}g=x$ for $x\in C$, taking $t_g=1$.
For $\chi\in\Irr(Z_G(g))$ write $W_\chi$ for its representation
space and $\dim\chi=\dim_\CC W_\chi$. We use the same choices in
both centers.

\begin{proposition}\label{prop:commonlabels}
The simple objects of both centers are labeled by the pairs
\[
 (C,\chi),\qquad C=[g],\qquad \chi\in\Irr(Z_G(g)).
\]
The object with label $(C,\chi)$ has support $C$, dimension
$|C|\dim\chi$ and projected degree $\bar g$. On the copy of
$W_\chi$ in degree $x\in C$, the action of $Z_G(x)$ in either
center is
\[
 a\longmapsto\chi(t_x^{-1}at_x).
\]
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:chargemultiplier} with $x=g$, the multiplier
on $Z_G(g)$ is trivial in both cases. Thus
Proposition~\ref{prop:projectiveclassification} gives the stated
labels. For $(C,\chi)$ we obtain the same graded space $M$ in
both centers, with one copy $\iota_x(W_\chi)$ in each degree
$x\in C$. This gives the support and projected degree, and the
trace formula of Section~\ref{sec:halfbraidings} gives the dimension.

We next compare the two actions on $M$. For $a\in G$ and $x\in C$
put $y={}^ax$ and $v=\bar g$. Recall from the proof of
Proposition~\ref{prop:projectiveclassification} that
$s(a,x)=t_y^{-1}at_x\in Z_G(g)$. Hence
Lemma~\ref{lem:chargemultiplier} applied at $g$ gives
$K_g^\nu(t_y,s(a,x))=1$. Using \eqref{projrep}, we obtain
\[
 q_\nu(a,x)=\frac{K_g^\nu(t_y,s(a,x))}{K_g^\nu(a,t_x)}
           =\mu_v^\nu(a,t_x).
\]
Substituting in the formula for $A_a$ gives, for $w\in W_\chi$,
\begin{equation}\label{fiber}
 A_a\iota_x(w)=\mu_v^\nu(a,t_x)\,
     \iota_y\big(\chi(t_y^{-1}at_x)w\big).
\end{equation}
If $a\in Z_G(x)$, then $y=x$. Applying the lemma now at $x$
gives $\mu_v^\nu(a,t_x)=1$, proving the assertion on every fiber.
\end{proof}

Write $X^0_{(C,\chi)}$ for the object constructed with $\nu=1$.
We fix the bijection
\[
 X^0_{(C,\chi)}\longleftrightarrow X^\omega_{(C,\chi)}
\]
independently of the link and its coloring.
For a fixed label write $X^0$ and $X^\omega$ for the matched
objects. Since $x^{-1}\in Z_G(x)$, Lemma~\ref{lem:crossingtwist}
and Proposition~\ref{prop:commonlabels} show that on the copy of
$W_\chi$ in degree $x\in C$ both twists act by
\[
 \chi(t_x^{-1}x^{-1}t_x)=\chi(g^{-1}),
\]
a scalar by Schur's lemma since $g^{-1}$ is central in $Z_G(g)$.

By \eqref{fiber} the two actions can differ by a scalar when $a$
carries one fiber to another. Now let $H$ be a proper subgroup
containing $C$. Even if $C$ splits into several conjugacy classes
in $H$, the $Z_H(x)$-actions agree for every $x\in C$. In
Section~\ref{sec:agreement} we use the symmetry in
Theorem~\ref{local}(1) to preserve these actions when we
trivialize $\omega|_H$.

\section{Agreement of link invariants}\label{sec:agreement}

We now prove the first assertion of Theorem~\ref{counter} using
the bijection of Proposition~\ref{prop:commonlabels}. In fact, we
will show that the two RT evaluations agree whenever the projected
degrees of the colors span a proper subspace $U$ of $V$.

The idea is to compute both evaluations in the same ribbon category.
Since all the colors are supported in
$H_U=\{g\in G:\bar g\in U\}$, we can first restrict the half-braidings
to $H_U$-graded spaces. We then use Theorem~\ref{local}(1) to
trivialize $\omega|_{H_U}$. The main point is to show that under
these operations each pair of matched colors gives rise to
isomorphic objects of $\Zc(\VEC_{H_U})$.

\subsection{Restriction to subgroups}\label{sec:localcenter}

For the restriction we can take any subgroup $H$ of $G$. As in
Section~\ref{sec:centeroperators}, let $\nu=1$ or $\omega$.
Write $\nu|_H$ for the restriction of $\nu$ to $H\times H\times H$.
We identify $\VEC_H^{\nu|_H}$ with the full subcategory of
$\VEC_G^\nu$ consisting of spaces supported in $H$. We denote by
$\Zc(\VEC_G^\nu)_H$ the full subcategory of $\Zc(\VEC_G^\nu)$
with the same support condition. It contains the tensor unit and
is closed under tensor products and duals since $H$ is closed
under products and inverses. Thus it inherits the ribbon structure
of $\Zc(\VEC_G^\nu)$.

Restricting the argument $X$ of $\sigma_X^M$ to $\VEC_H^{\nu|_H}$
gives the functor to the relative center in
\cite[Definition~2.1 and Remark~2.4(iv), Eq.~(5)]{GNN}. When
$M$ itself is supported in $H$, the image lies in the center of
$\VEC_H^{\nu|_H}$. For finite abelian groups Luo and Tian proved
the following lemma \cite[Proposition~4.5]{LT}. Both references
use $(\sigma_X^M)^{-1}$, and inversion commutes with restriction.

\begin{lemma}\label{lem:restriction}
Restriction of the half-braiding gives
a $\CC$-linear ribbon functor
\[
 \operatorname{Res}_H:\Zc(\VEC_G^\nu)_H
       \longrightarrow\Zc(\VEC_H^{\nu|_H}),\qquad
 (M,\sigma^M)\longmapsto
 (M,\sigma^M|_{\VEC_H^{\nu|_H}}).
\]
\end{lemma}
\begin{proof}
For $M$ supported in $H$, naturality and the half-braiding hexagon
continue to hold when the arguments are restricted to
$\VEC_H^{\nu|_H}$. In the notation of Lemma~\ref{lem:halfoperators},
we keep every fiber of $M$ and retain the operators $A_h^M$ for
$h\in H$. A morphism still intertwines these operators, so
$\operatorname{Res}_H$ acts as the identity on morphisms.

For $h\in H$ write $\bar h$ for its image under $H\hookrightarrow
G\to V$. The formulas of Section~\ref{sec:centeroperators} apply
over $H$ since $\omega|_H$ is given by the same alternating form
pulled back along this homomorphism. In particular, for $M,N$
supported in $H$, the formula for $A_h^{M\otimes N}$ is the same
whether we restrict before or after taking the tensor product.
Thus the tensorator and the unit constraint are identities.
The braiding and the twist in Lemma~\ref{lem:crossingtwist} involve
only the retained operators, so restriction is ribbon.
\end{proof}

\subsection{Ribbon equivalences induced by local trivializations}\label{sec:trivialization}

In the abelian examples of Luo and Tian the two cocycles agree
on the span of the degrees of any two simple colors
\cite[Lemma~3.3 and Theorem~4.7]{LT}. Thus restriction alone
gives a common target for the two functors.

In our case fix a proper subspace $U$ of $V$ and put $H=H_U$.
The cocycles $1$ and $\omega|_H$ are cohomologous but need not
be equal. By Theorem~\ref{local}(1) with $\psi=\phi$ there is
a normalized $2$-cochain $B_U:H\times H\to k$ such that
$j_U(g,h)=\zeta^{B_U(g,h)}$ satisfies
\[
 \delta j_U=\omega|_H,\qquad j_U(g,h)=j_U(h,g)\quad\text{if }gh=hg.
\]
The first identity allows us to change the associator. The second
will ensure that this change preserves the centralizer actions
computed in Proposition~\ref{prop:commonlabels}.

\begin{lemma}\label{lem:removeomega}
The cochain $j_U$ induces a $\CC$-linear ribbon equivalence
\[
 \widehat F:\Zc(\VEC_H^{\omega|_H})\longrightarrow\Zc(\VEC_H)
\]
which preserves the underlying graded space. For
$M\in\Zc(\VEC_H^{\omega|_H})$, write $A_h=A_h^M$ and
$A'_h=A_h^{\widehat F(M)}$. Then
\[
 A'_h\big|_{M_x}=\frac{j_U(h,x)}{j_U({}^hx,h)}\,A_h\big|_{M_x}
 \qquad(h,x\in H).
\]
In particular $A'_h$ and $A_h$ agree on $M_x$ for
$h\in Z_H(x)=H\cap Z_G(x)$.
\end{lemma}
\begin{proof}
We first change the associator on graded spaces and then compute
the induced equivalence on the centers.

\emph{Step 1.} To construct a monoidal equivalence
$F:\VEC_H^{\omega|_H}\to\VEC_H$, we follow \cite[Lemma~2.16]{HLR}.
Take $F$ to be the identity on graded spaces and maps with
tensorator
\[
 J_{X,Y}:F(X)\otimes F(Y)\longrightarrow F(X\otimes Y),\qquad
 x_g\otimes y_h\longmapsto j_U(g,h)\,x_g\otimes y_h .
\]
Since $j_U$ is normalized, we take the unit constraint to be the
identity. On vectors of degrees $g,h,r$ the compatibility of $J$
with the associators amounts to
\[
 \omega(g,h,r)j_U(g,h)j_U(gh,r)=j_U(h,r)j_U(g,hr).
\]
This is precisely $\delta j_U=\omega|_H$ in the convention of
Section~\ref{sec:kernel}. In \cite[Appendix~A.1]{HLR} the
differential on $j_U$ is $(\delta j_U)^{-1}$, and the forward
associator uses the inverse cocycle. The inverse equivalence
has tensorator given by $j_U^{-1}$.

\emph{Step 2.} We compute the half-braiding on $\widehat F(M)$.
Transport of half-braidings along $F$ gives a braided equivalence
of centers \cite[Lemma~2.1 and the discussion following its proof]{Wak}.
Wakui uses half-braidings $X\otimes M\to M\otimes X$. Passing to
our convention reverses the braiding in both centers, so the
functor remains braided.

Here $\widehat F$ acts by $F$ on spaces and maps, with tensorator
$J$. Every $H$-graded space is of the form $F(X)$, and the
inverse half-braiding at $F(X)$ is
\[
 F(X)\otimes F(M)
 \xrightarrow{\ J_{X,M}\ } F(X\otimes M)
 \xrightarrow{\ F((\sigma_X^M)^{-1})\ } F(M\otimes X)
 \xrightarrow{\ J_{M,X}^{-1}\ } F(M)\otimes F(X).
\]
Take $X=L_h$ and apply the composite to $\ell_h\otimes m_x$,
where $0\ne\ell_h\in L_h$ and $m_x\in M_x$. The first map
contributes $j_U(h,x)$. The middle map sends $\ell_h\otimes m_x$
to $A_h m_x\otimes\ell_h$ by Lemma~\ref{lem:halfoperators}.
Since $A_h m_x$ has degree ${}^hx$, the last map contributes
$j_U({}^hx,h)^{-1}$. This gives the stated formula.

\emph{Step 3.} We compare the centralizer actions and the twists.
For $h\in Z_H(x)$ we have ${}^hx=x$, so symmetry on commuting
pairs gives
\[
 A'_h m_x=\frac{j_U(h,x)}{j_U(x,h)}\,A_h m_x=A_h m_x .
\]
Taking $h=x^{-1}$ gives equality of twists on $M_x$ by
Lemma~\ref{lem:crossingtwist}. Thus $\widehat F$ is ribbon.
\end{proof}

\subsection{Comparison of the restricted colors}\label{sec:linkagreement}

Write $\operatorname{Res}_H^\omega$ and $\operatorname{Res}_H^0$
for the functors of Lemma~\ref{lem:restriction} with $\nu=\omega$
and $\nu=1$, respectively. As in \cite[Lemma~4.6]{LT}, we now
compare the images of matched colors in a common ribbon category.

The restricted colors need not be simple. A $G$-conjugacy class
in $H$ may split into several $H$-conjugacy classes, and an
irreducible representation of $Z_G(x)$ may become reducible on
$Z_H(x)$. We compare the full centralizer actions on one fiber
in each class.

\begin{proposition}\label{prop:restrictedcolors}
Let $U$ be a proper subspace of $V$ and put $H=H_U$.
Restriction and the equivalence of Lemma~\ref{lem:removeomega}
give $\CC$-linear ribbon functors
\[
 \begin{aligned}
 \Zc(\VEC_G^\omega)_H
 &\xrightarrow{\ \operatorname{Res}_H^\omega\ }
 \Zc(\VEC_H^{\omega|_H})\xrightarrow{\ \widehat F\ }\Zc(\VEC_H),\\
 \Zc(\VEC_G)_H
 &\xrightarrow{\ \operatorname{Res}_H^0\ }\Zc(\VEC_H).
 \end{aligned}
\]
For every pair of simple objects $X^\omega,X^0$ matched as in
Section~\ref{sec:charges} and supported in $H$, we have
\[
 \widehat F(\operatorname{Res}_H^\omega X^\omega)
 \cong \operatorname{Res}_H^0 X^0
 \qquad\text{in }\Zc(\VEC_H).
\]
\end{proposition}
\begin{proof}
The assertion about the functors follows from
Lemmas~\ref{lem:restriction} and~\ref{lem:removeomega}. Let
$(C,\chi)$ be the common label of $X^\omega$ and $X^0$, where
$C=[g]$ is a conjugacy class of $G$ contained in $H$. The two
images have the same underlying graded space
\[
 M=\bigoplus_{x\in C}M_x,\qquad M_x=\iota_x(W_\chi).
\]
Write $A'_h$ and $A_h^0$ for the operators on the images of
$X^\omega$ and $X^0$, respectively. By \eqref{projrep} with
$\nu=1$ both actions of $H$ are ordinary representations.

\emph{Step 1.} We reduce the comparison to one fiber in each
$H$-conjugacy class. Let $D$ be such a class in $C$. For $y\in D$
and $h\in H$, both $A'_h$ and $A_h^0$ carry $M_y$ to $M_{{}^hy}$.
Thus $\bigoplus_{y\in D}M_y$ is a direct summand of each image
in $\Zc(\VEC_H)$. Fix $x\in D$. By
Proposition~\ref{prop:projectiveclassification} with group $H$
and cocycle $1$, the two summands are isomorphic if and only if
the two representations of $Z_H(x)$ on $M_x$ are isomorphic.

\emph{Step 2.} We identify the two representations and extend
the resulting intertwiner to $D$. Recall that $t_x\in G$ was
chosen so that ${}^{t_x}g=x$. Although $t_x$ need not belong to $H$,
we have $t_x^{-1}ht_x\in Z_G(g)$ for $h\in Z_H(x)$. Thus
Proposition~\ref{prop:commonlabels} gives the same action of
$Z_H(x)$ on both original fibers. By Lemma~\ref{lem:removeomega}
this action is unchanged by $\widehat F$, so
\[
 A'_h\iota_x=\iota_x\chi(t_x^{-1}ht_x)=A_h^0\iota_x
 \qquad(h\in Z_H(x)).
\]
Thus $T_x=\id_{M_x}$ intertwines the two actions. As in the proof
of Proposition~\ref{prop:projectiveclassification}, for $y={}^u x$
with $u\in H$ put
\[
 T_y=A^0_u\,T_x\,(A'_u)^{-1}:M_y\longrightarrow M_y .
\]
Replacing $u$ by $uh$ with $h\in Z_H(x)$ leaves this map
unchanged since $A_h^0 T_x=T_x A'_h$ on $M_x$. For $a\in H$,
using $au$ to carry $x$ to ${}^ay$ gives
$T_{{}^ay}A'_a=A_a^0 T_y$ on $M_y$. Thus the direct sum of the
$T_y$ over $D$ is an isomorphism in $\Zc(\VEC_H)$. Taking the
direct sum over all such $D$ proves the proposition.
\end{proof}

\subsection{Agreement for links with fewer than \texorpdfstring{$3n$}{3n} components}\label{sec:smalllinks}

For each coloring we use the same $H_U$ and $j_U$ for all
components. These choices may vary with the coloring, whereas
the bijection of simple labels is fixed.

\begin{corollary}\label{agree}
Match the simple objects of $\C_0$ and $\C_\omega$ by the same
pairs $(C,\chi)$ of Proposition~\ref{prop:commonlabels}. For any
oriented framed link and any coloring by simple objects whose
projected degrees span a proper subspace of $V$, the two
corresponding RT evaluations are equal. In particular
$\C_0\sim_{3n-1}\C_\omega$.
\end{corollary}
\begin{proof}
Let $X_i^\omega,X_i^0$ be the matched colors on component $i$
of an $m$-component link $\link$, and let $v_i$ be their common
projected degree. Put $U=\operatorname{span}_k\{v_1,\ldots,v_m\}$
and $H=H_U$.
Both colors on component $i$ are supported in the preimage of
$v_i$, hence in $H$. We can compute the two RT evaluations in
$\Zc(\VEC_G^\omega)_H$ and $\Zc(\VEC_G)_H$ since these are full
ribbon subcategories with the same tensor units as the respective
centers.

Denote the images of the two colors in $\Zc(\VEC_H)$ by
\[
 Y_i^\omega=\widehat F(\operatorname{Res}_H^\omega X_i^\omega),
 \qquad Y_i^0=\operatorname{Res}_H^0 X_i^0 .
\]
Since $U$ is proper, Proposition~\ref{prop:restrictedcolors} gives
$Y_i^\omega\cong Y_i^0$ for every $i$. Consequently
\[
 \begin{aligned}
 \RT_{\C_\omega}(\link;X_1^\omega,\ldots,X_m^\omega)
 &=\RT_{\Zc(\VEC_H)}(\link;Y_1^\omega,\ldots,Y_m^\omega)\\
 &=\RT_{\Zc(\VEC_H)}(\link;Y_1^0,\ldots,Y_m^0)\\
 &=\RT_{\C_0}(\link;X_1^0,\ldots,X_m^0).
 \end{aligned}
\]
The first and last equalities follow from Lemma~\ref{lem:rtfunctor}
for $\widehat F\circ\operatorname{Res}_H^\omega$ and
$\operatorname{Res}_H^0$, respectively. The middle one follows
by replacing each color by an isomorphic object
(Section~\ref{sec:rt}).

If $m<3n$, then $\dim_k U\le m<3n=\dim_k V$ for every coloring.
Thus the fixed bijection identifies the two link tensors.
\end{proof}

\section{Pure braid actions and a criterion for distinguishing the centers}\label{sec:braids}

We turn to the second assertion of Theorem~\ref{counter}. By
Corollary~\ref{agree}, on a link with $d=3n$ components the
evaluations of matched simple colors can differ only when their
projected degrees form a basis of $V$. We want a single link
which distinguishes the two centers under \emph{every} bijection
of simple labels.

We will take the closure of a pure braid. We first compute its
action on homogeneous tensors in the two centers. By coloring
every strand with the Kirby color we can then compare two
weighted sums of entries of the link tensors. The diagonal entries
of the same tensors will allow us to recover the weights. We give
the resulting criterion in Proposition~\ref{prop:criterion} for
an arbitrary number of strands.

\subsection{The action of a pure braid on homogeneous tensors}\label{sec:transporters}

Let $P$ be a braid on $m\geq 1$ downward strands with the
blackboard framing. We denote the positive crossing at positions
$i,i+1$ by $\sigma_i$. As in Section~\ref{sec:ribbon}, we read
the braid from bottom to top. Thus in $PQ$ we place $P$ above $Q$
and $Q$ acts first \cite[\S1.2.2]{CRW}. We call $P$ \emph{pure}
if each strand ends in its original position.

For a pure braid $P$, denote by $\widehat P$ its closure obtained
by joining each top endpoint to the corresponding bottom endpoint
by nested arcs outside the braid. Number the components by the
positions at the lower cut. Every crossing is between
distinct components and the closing arcs introduce no crossings or
twists. In particular, the framing of each component is zero.

Let $\C$ be either $\C_0$ or $\C_\omega$. Starting at the lower
cut, color the strands from left to right by
objects $X^{(1)},\ldots,X^{(m)}$ of $\C$, which need not be simple.
Using the same parenthesization at both ends of a pure braid $P$,
we obtain an endomorphism $R_P$ of
$X^{(1)}\otimes\cdots\otimes X^{(m)}$. Closing $P$ takes the
categorical trace of $R_P$, which is the ordinary trace by
Section~\ref{sec:halfbraidings}. Hence
\[
  \RT_\C(\widehat P;X^{(1)},\ldots,X^{(m)})=\Tr(R_P).
\]

To compute this trace, let us follow a homogeneous tensor
$x_1\otimes\cdots\otimes x_m$ through the braid. Write
\[
 x_i\in X^{(i)}_{g_i},\qquad
 g=(g_1,\ldots,g_m)\in G^m,\qquad
 v=\bar g=(v_1,\ldots,v_m)\in V^m,\quad v_i=\bar g_i.
\]
For two adjacent colors $M,N$ and vectors $m_a\in M_a$,
$n_b\in N_b$, Lemma~\ref{lem:crossingtwist} and
Remark~\ref{rem:reverse} give the positive and negative crossings
\[
 \begin{aligned}
 c_{M,N}(m_a\otimes n_b)&=n_b\otimes A^M_{b^{-1}}m_a,\\
 c_{N,M}^{-1}(m_a\otimes n_b)&=A^N_a n_b\otimes m_a.
 \end{aligned}
\]
Thus each crossing interchanges the two vectors and applies an
operator $A_s$ to one of them. The successive operators on a
given strand combine to a single operator up to a scalar by
\eqref{projrep}. We keep track of the group element indexing this
operator and the scalar separately.

\subsection{Transporters and cocycle phases}\label{sec:braidphase}

On each strand we record the current degree of its vector and
an element $h\in G$ called its \emph{transporter}. Up to a scalar,
the current vector is $A_h$ applied to the initial vector on that
strand. Initially $h=1$. When we apply $A_s$ on a strand whose
transporter is $h$, we replace $h$ by $sh$. We call the list of
degrees and transporters, in order of position, the \emph{state}.
For adjacent degrees $a,b$ and transporters $h,h'$ in their
current order, the crossing formulas give
\begin{equation}\label{hur}
\begin{aligned}
 \sigma_i:\quad (a,b\,;\,h,h')&\longmapsto
                  (b,b^{-1}ab\,;\,h',b^{-1}h),\\
 \sigma_i^{-1}:\quad (a,b\,;\,h,h')&\longmapsto
                  (aba^{-1},a\,;\,a h',h).
\end{aligned}
\end{equation}
The index $i$ in $\sigma_i$ specifies a position in the braid.
We number the strands themselves by their initial positions.
Since $A_s$ conjugates degrees by $s$, strand $j$ has degree
$h g_j h^{-1}$ whenever its transporter is $h$, regardless of
its current position. Its projected degree remains $v_j$.

These rules define a braid group action on states. The two maps
in \eqref{hur} are inverse and operations on disjoint pairs commute.
For the braid relation, both $\sigma_1\sigma_2\sigma_1$ and
$\sigma_2\sigma_1\sigma_2$ send $(a,b,c\,;\,h_1,h_2,h_3)$ to
\[
 \big(c,c^{-1}bc,(bc)^{-1}a(bc)\,;\,
       h_3,c^{-1}h_2,(bc)^{-1}h_1\big).
\]

For a pure braid $P$, let $l_i^P(g)$ be the final transporter on
strand $i$ and $Pg$ the output tuple of degrees. Thus
\[
 (Pg)_i=l_i^P(g)g_i(l_i^P(g))^{-1}.
\]
The recursion \eqref{hur} expresses $l_i^P(g)$ as a group word
in the $g_s$. Hence its projection $u_i^P(v)=\ol{l_i^P(g)}$
depends only on $v$. Write
$u^P(v)=(u_i^P(v))_i$ and omit the argument when it is clear.

Thus the transporters are the same in both centers, although
the corresponding operators can differ even for matched simple
colors by \eqref{fiber}.
Write $A_a^{(i)}=A_a^{X^{(i)}}$ in the center under consideration.
The following proposition gives the additional scalar contributed
by the associators and the multipliers in \eqref{projrep}.

\begin{proposition}\label{prop:braidphase}
In $\C_\omega$, for each pure braid $P$ there is a scalar
$\kappa_P(v)\in\langle\zeta\rangle\subset U(1)$ depending only
on $P$ and the projected degrees $v$ such that for
$x_i\in X^{(i)}_{g_i}$,
\[
 R_P(x_1\otimes\cdots\otimes x_m)
   =\kappa_P(v)\bigotimes_{i=1}^m A_{l_i^P(g)}^{(i)}x_i .
\]
The output has degree tuple $Pg$. For pure braids $P,Q$ these
scalars satisfy
\begin{equation}\label{phase}
 \kappa_{PQ}(v)=\kappa_P(v)\kappa_Q(v)
 \zeta^{3\sum_i\phi(v_i,u_i^P,u_i^Q)} .
\end{equation}
In $\C_0$ the same operator formula holds with scalar $1$.
\end{proposition}
\begin{proof}
We compute the scalar for a braid word, show that it is
independent of the choices and then compare two successive braids.

\emph{Step 1.} There are two sources of scalars. First, in order
to apply a crossing we may have to reassociate the tensor product.
The projected degree of a block is the sum of the projected
degrees of its strands. Thus the current order of the strands
and $v$ determine the scalar for each associator.

For example, in a left-associated product let $t\in G$ be the
product, in order, of the degrees to the left of the crossing. For a
positive crossing of adjacent degrees $a,b$ we reassociate
forward, cross and reassociate back. The
two associators contribute
\[
 \omega(t,a,b)\,\omega(t,b,b^{-1}ab)^{-1}
 =\zeta^{-2\phi(\bar t,\bar a,\bar b)} .
\]
For the first pair there is no reassociation, in agreement with
the formula for $t=1$.
The negative crossing gives the same reassociation factor on
these input degrees, since its output also projects to
$(\bar b,\bar a)$.

Second, on strand $i$, equation~\eqref{projrep} gives a factor
$\mu_{v_i}^\omega(s,h)$ when we replace $A_s A_h$ by $A_{sh}$.
By \eqref{hur} the projections of $s$ and $h$ are signed sums
of the original projected degrees.
Thus all the factors are powers of $\zeta$ determined by $v$ and
the braid word. Denote their product by $\kappa_P(v)$. Purity brings
each factor back to its original position, giving the displayed
operator formula.

\emph{Step 2.} We check that $\kappa_P(v)$ is well defined.
The braid relations hold
for $R_P$ by the braiding axioms and for the transporters by
\eqref{hur}. For any $v\in V^m$, choose a lift $g\in G^m$ and then colors
with all $X^{(i)}_{g_i}$ nonzero by
Proposition~\ref{prop:commonlabels}.
On this tensor of fibers the operator product is invertible onto
the output fibers, so the scalar is determined uniquely. Changing
the bracketing conjugates the action by reassociations. Their
scalars at the two ends agree since $P$ preserves the ordered
tuple $v$, and hence cancel.

\emph{Step 3.} We prove \eqref{phase}. In $PQ$, the braid $P$
acts on the degrees
$Qg$ with initial transporters $l_i^Q(g)$. All subsequent factors
multiply on the left, so the resulting transporter is
$l_i^P(Qg)l_i^Q(g)$. Since $\ol{Qg}=v$, equation~\eqref{projrep}
gives
\[
 A^{(i)}_{l_i^P(Qg)}A^{(i)}_{l_i^Q(g)}
 =\zeta^{3\phi(v_i,u_i^P,u_i^Q)} A^{(i)}_{l_i^{PQ}(g)}
 \quad\text{on }X^{(i)}_{g_i}.
\]
Multiplying over the strands gives \eqref{phase}. In $\C_0$ all
associators and multipliers have scalar one.
\end{proof}

To contribute to the trace, a tuple of degrees must satisfy
$Pg=g$, i.e., $l_i^P(g)\in Z_G(g_i)$ for every $i$. Even a
central transporter can act nontrivially on a fiber. When all
the transporters are $1$, however, the only possible difference
between the two actions on matched fibers is the scalar
$\kappa_P(v)$. We next isolate precisely these tuples.

\subsection{The Kirby color and its basis}\label{sec:kirbymodel}

Let $\Irr(\C)$ denote a set of representatives of the simple
isomorphism classes of $\C$. For a link $\link=\widehat P$,
consider the weighted sum
\[
 \mathcal K_\C(\link)=
 \sum_{X^{(1)},\ldots,X^{(m)}\in\Irr(\C)}
 \left(\prod_{i=1}^m d_{X^{(i)}}\right)
 \RT_\C(\link;X^{(1)},\ldots,X^{(m)}).
\]
By Proposition~\ref{prop:commonlabels}, the $d_X$ in either center
are positive integers. Thus we can use the object
$\Omega_\C=\bigoplus_X X^{\oplus d_X}$ of Section~\ref{sec:modular}
for the Kirby color. By additivity in each color
(Section~\ref{sec:rt}) and the trace formula above,
\[
 \mathcal K_\C(\link)=\RT_\C(\link;\Omega_\C,\ldots,\Omega_\C)
     =\Tr\big(R_P\big|_{\Omega_\C^{\otimes m}}\big).
\]

The action by conjugation on a degree $x$ cannot detect an
element of $Z_G(x)$. In the following basis of $\Omega_\C$ we
have a second index $h\in G$ on which each transporter acts by
left translation. Only the identity fixes this index.

\begin{lemma}\label{lem:kirbybasis}
In either center $\Omega_\C$ has a basis $f_{x,h}$ indexed by
$x,h\in G$, of degree $x$, with operators
\[
 A_a f_{x,h}=\mu_{\bar x}(a,h)\,f_{axa^{-1},ah}.
\]
Here $\mu_{\bar x}(a,h)$ is $1$ in $\C_0$ and
$\zeta^{3\phi(\bar x,\bar a,\bar h)}$ in $\C_\omega$.
\end{lemma}
\begin{proof}
Start with the graded space and operators in the statement.
We have $A_1=\id$, and each $A_a$ permutes the basis up to
nonzero scalars, taking degree $x$ to $axa^{-1}$. As conjugation
preserves $\bar x$, applying $A_b$ and then $A_a$ gives the scalar
\[
 \mu_{\bar x}(b,h)\mu_{\bar x}(a,bh)
 =\mu_{\bar x}(a,b)\mu_{\bar x}(ab,h)
\]
by the two-cocycle identity of Section~\ref{sec:centeroperators}.
The indices become $((ab)x(ab)^{-1},abh)$. This proves
\eqref{projrep}, so Lemma~\ref{lem:halfoperators} gives an object
of the center.

It remains to identify this object with $\Omega_\C$. Fix the
representative $x$ of a conjugacy class and put $S=Z_G(x)$.
For $a\in S$ the scalar $\mu_{\bar x}(a,h)$ is one by
Lemma~\ref{lem:chargemultiplier}. Thus $S$ acts on the fiber at
$x$ by left translation on the second index. Each orbit $Sh$
gives a copy of the regular representation of $S$, and there
are $[G:S]=|[x]|$ such orbits.

The multiplicity of $\chi\in\Irr(S)$ in the regular representation
is $\dim\chi$. Applying the equivalence of
Proposition~\ref{prop:projectiveclassification} to the summand
supported in $[x]$, we see that the simple object labeled by
$([x],\chi)$ occurs with multiplicity $|[x]|\dim\chi$. This is
its dimension by Proposition~\ref{prop:commonlabels}, as desired.
\end{proof}

\subsection{A criterion for distinguishing the two centers}\label{sec:kirbytrace}

Given a pure braid $P$ on $m$ strands, put
\[
 \Acal=\Acal(P)=\{g\in G^m:l_i^P(g)=1\text{ for all }i\}.
\]
The following formulas express both weighted sums in terms of
this same set of tuples.

\begin{proposition}\label{prop:kirbytrace}
Let $\link=\widehat P$ be the zero-framed closure of a pure
braid $P$ on $m$ strands. Then
\[
 \mathcal K_{\C_0}(\link)=|G|^m|\Acal|,\qquad
 \mathcal K_{\C_\omega}(\link)
   =|G|^m\sum_{g\in\Acal}\kappa_P(\bar g).
\]
\end{proposition}
\begin{proof}
For $g,h\in G^m$ write $\mathbf f_{g,h}=\bigotimes_i f_{g_i,h_i}$ for
a basis tensor and put $l_i=l_i^P(g)$. By
Proposition~\ref{prop:braidphase} and Lemma~\ref{lem:kirbybasis},
in $\C_\omega$ we have
\[
 R_P\mathbf f_{g,h}
 =\kappa_P(\bar g)\left(\prod_{i=1}^m
       \mu_{\bar g_i}(l_i,h_i)\right)
       \bigotimes_{i=1}^m f_{l_i g_i l_i^{-1},\,l_i h_i}.
\]
In $\C_0$ both scalar factors are one. In either center, a nonzero
diagonal coefficient requires $l_i h_i=h_i$ on every strand.
Canceling $h_i$ on the right gives $l_i=1$, so $g\in\Acal$.

Conversely, if $g\in\Acal$, both indices on every strand are
unchanged and $\mu_{\bar g_i}(1,h_i)=1$. For each such $g$
all $|G|^m$ choices of $h$ contribute, each with coefficient
$1$ in $\C_0$ and $\kappa_P(\bar g)$ in $\C_\omega$.
Summing these diagonal coefficients gives the two formulas.
\end{proof}

A priori, a bijection identifying the tensors of $\link$ need
not preserve the weights $d_X$. As in the example of the
Borromean rings in the introduction, we will recover the weights
from the diagonal entries of the same tensor.

\begin{proposition}\label{prop:criterion}
Let $P$ be a pure braid on $m\geq 1$ strands and let
$\link=\widehat P$. Suppose the following hold.
\begin{enumerate}
\item In each of the two centers $\C$, for every simple object
$X$ we have $\RT_\C(\link;X,\ldots,X)=d_X^m$.
\item There exists a tuple $g\in G^m$ such that $l_i^P(g)=1$
for every $i$ and $\kappa_P(\bar g)\ne 1$.
\end{enumerate}
Then $\operatorname{Re}\mathcal K_{\C_\omega}(\link)
<\mathcal K_{\C_0}(\link)$, and no bijection of simple labels
identifies the two link tensors on $\link$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:kirbytrace},
\[
 \mathcal K_{\C_0}(\link)-\operatorname{Re}\mathcal K_{\C_\omega}(\link)
 =|G|^m\sum_{g\in\Acal}\big(1-\operatorname{Re}\kappa_P(\bar g)\big).
\]
Since each phase has absolute value one, every summand is
nonnegative. Condition~(2) gives a strictly positive summand.

Now suppose that a bijection $\pi$ identifies the two tensors.
For a simple object $X$ of $\C_0$, write $\pi(X)$ for the simple
object of $\C_\omega$ with the corresponding label. By
condition~(1), $d_{\pi(X)}^m=d_X^m$.
Taking the positive $m$th root gives $d_{\pi(X)}=d_X$.
Reindexing the sum for $\mathcal K_{\C_\omega}(\link)$ by $\pi$
on each component would preserve both the weights and the entries.
Hence the two weighted sums would be equal, a contradiction.
\end{proof}

In particular, for each proposed bijection there is a simple
coloring of this one link for which the two evaluations differ.
The coloring is allowed to depend on the bijection.

\section{Commutators of pure braids and the Jacobi map}\label{sec:commutators}

We now construct the braids needed for the two conditions of
Proposition~\ref{prop:criterion}. Recall that the logarithm of a
transporter has three coordinates in $V,W,Z$, respectively.
Taking a commutator of pure braids kills the $V$-coordinate on
every strand. For the commutators we choose, the $W$-coordinates
give the three terms of the Jacobi map, and the phase is given by
evaluating $\phi$ on the same three vectors. This will allow us to make
the transporters central while keeping the phase nontrivial.

We first compute the effect of composition on the transporters.
At the end of this section we verify the diagonal condition for
all products of the chosen commutators and their mirrors. We
will deal with the remaining $Z$-coordinates in
Section~\ref{sec:trace}.

\subsection{Composition of transporters}\label{sec:transportcomposition}

Let $P$ be a pure braid on $m$ strands. Recall that
$u_i^P(v)=\ol{l_i^P(g)}$ for $v=\bar g$. To compute all these
projections at once, we associate an integer matrix to $P$.
Since \eqref{hur} uses only group operations, we can take the
initial degrees to be the generators $\xi_1,\ldots,\xi_m$ of
the free group $F_m$. Their images in the abelianization
$(F_m)_{\rm ab}\cong\mathbb Z^m$ form the standard basis
$\varepsilon_1,\ldots,\varepsilon_m$. Starting with trivial
transporters, apply \eqref{hur} in $F_m$.
Let row $i$ of $M^P\in\operatorname{Mat}_{m\times m}(\mathbb Z)$
be the image of the resulting transporter on strand $i$ in this
basis. Thus $M^P_{is}$ counts occurrences of $\xi_s$ with
sign $+1$ and $\xi_s^{-1}$ with sign $-1$. When $M^P$ acts on
vectors over $k$, we reduce its entries modulo $p$.

\begin{lemma}\label{lem:transportcomposition}
Let $P,Q$ be pure braids. Then $u^P(v)=M^P v$ and
\begin{equation}\label{transport}
 l_i^{PQ}(g)=l_i^P(Qg)l_i^Q(g).
\end{equation}
In particular $M^{PQ}=M^P+M^Q$ and $u^{PQ}=u^P+u^Q$.
\end{lemma}
\begin{proof}
The assignment $\xi_s\mapsto g_s$ followed by projection to $V$
induces the homomorphism $\mathbb Z^m\to V$ sending $\varepsilon_s$
to $v_s$. Hence $u_i^P(v)=\sum_s M^P_{is}v_s$.
The composition rule \eqref{transport} follows as in the proof
of Proposition~\ref{prop:braidphase}, since $P$ starts at $Qg$
and multiplies each transporter of $Q$ on the left.

Apply this rule in $F_m$ before specializing $\xi_s$ to $g_s$.
By purity, $Q$ replaces each $\xi_s$ by a conjugate of $\xi_s$.
This does not change the exponent sums of the word for $P$.
Abelianizing \eqref{transport} therefore gives $M^{PQ}=M^P+M^Q$
over $\mathbb Z$, whence $u^{PQ}=u^P+u^Q$.
\end{proof}

We next compute the $W$-coordinates of the transporters. In the
notation of Section~\ref{sec:groupcoordinates} put
\[
 r_i^P(g)=w(l_i^P(g)),\qquad r^P(g)=(r_i^P(g))_i,\qquad
 w(g)=(w(g_1),\ldots,w(g_m)).
\]
We claim that there exists a function $f_P:V^m\to W^m$ such that
\[
 r^P(g)=M^P w(g)+f_P(v).
\]
Indeed, consider a word
$g_{s_1}^{\epsilon_1}\cdots g_{s_\ell}^{\epsilon_\ell}$,
where $\epsilon_j=\pm 1$. Its $W$-coordinate is
\[
 \sum_{j=1}^\ell\epsilon_j w(g_{s_j})
 +\tfrac12\sum_{j<t}\epsilon_j\epsilon_t b(v_{s_j},v_{s_t}).
\]
Inversion negates the $V$- and $W$-coordinates. Appending a letter adds its
own $W$-coordinate and the bracket with the preceding projected
sum, with coefficient $1/2$ by \eqref{prod}. This proves the
formula by induction. Applied to $l_i^P$, the first sum gives
row $i$ of $M^P w(g)$ and the second gives $f_P(v)_i$.

To compute $r_i^{PQ}$ we must account for both changes in
\eqref{transport}. First, the conjugation formula of
Section~\ref{sec:centralizers} gives
\[
 w((Qg)_s)=w(g_s)+b(u_s^Q,v_s).
\]
In $r^P(Qg)$ this changes the linear term above and leaves
$f_P(v)$ fixed. Second, multiplying the two transporters adds
a half-bracket by \eqref{prod}. Thus
\begin{equation}\label{eq:transportW}
 r_i^{PQ}(g)=r_i^P(g)+r_i^Q(g)
       +\sum_s M^P_{is} b(u_s^Q,v_s)
       +\tfrac12 b(u_i^P,u_i^Q).
\end{equation}

\subsection{Commutators of pure braids}\label{sec:braidcommutators}

We use the convention $[P,Q]=PQP^{-1}Q^{-1}$ of
Section~\ref{sec:kernel}. Since the matrices add under
composition, $M^{[P,Q]}=0$. We can therefore compute the
$W$-coordinates and the phase of the commutator simply by
comparing $PQ$ with $QP$.

\begin{proposition}\label{prop:generalcomm}
For pure braids $P,Q$ let $M=M^P$, $N=M^Q$ and $C=[P,Q]$. Then $u^C=0$,
\[
 \kappa_C(v)=\zeta^{6\sum_a\phi(v_a,(Mv)_a,(Nv)_a)}
\]
in $\C_\omega$, and in both centers
\begin{equation}\label{row}
 \begin{aligned}
 r_a^C={}&\sum_s\big(M_{as}b((Nv)_s,v_s)-N_{as}b((Mv)_s,v_s)\big)\\
         &+b((Mv)_a,(Nv)_a).
 \end{aligned}
\end{equation}
In particular $r^C$ depends only on $v$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:transportcomposition}, $u^C=M^Cv=0$.
Write $PQ=C(QP)$. Since $u^C=0$, the additional exponent in
\eqref{phase} vanishes for the product of $C$ and $QP$.
Thus $\kappa_C=\kappa_{PQ}/\kappa_{QP}$. In this ratio the
individual scalars of $P$ and $Q$ cancel. Interchanging $P$ and
$Q$ negates each term $\phi(v_a,u_a^P,u_a^Q)$, so subtraction
doubles the exponent in \eqref{phase}. This gives the factor $6$.

Likewise, in \eqref{eq:transportW} with $C$ on the left,
the two correction terms vanish because $M^C=0$ and $u^C=0$.
Hence $r^{PQ}=r^C+r^{QP}$. Subtracting the formulas for $PQ$
and $QP$ cancels $r^P+r^Q$. The two half-brackets combine to
$b(u_a^P,u_a^Q)$ by alternation, and the difference of the two
sums gives the remaining terms of \eqref{row}.
\end{proof}

The calculation of \eqref{row} uses only the first two coordinates
of the product. It applies equally to a group of class at most two
with product $(x,u)(y,w)=(x+y,u+w+\tfrac12 b(x,y))$. We will use
it with another grading in Section~\ref{sec:diagonal}.

\subsection{Commutators on three strands}\label{sec:threebraid}

To isolate one value of $\phi$, we choose two matrices with just
one nonzero row in common. For $1\le i<j\le m$ take the standard
pure braid generator
\[
 A_{ij}=T_{ij}\sigma_i^2 T_{ij}^{-1},\qquad
 T_{ij}=\sigma_{j-1}\cdots\sigma_{i+1},
\]
with empty product $1$ for $j=i+1$. Here $A_{ij}$ denotes a
braid, whereas $A_a^M$ acts on a graded space. The factor
$T_{ij}^{-1}$ brings strand $j$ immediately to the right of
strand $i$. The two crossings of $\sigma_i^2$ return the pair
to its original order, and $T_{ij}$ undoes the initial movement.

For $i<j<k$ set $C_{ijk}=[A_{ij},A_{ik}]$. The mirror $P^\#$ of
a braid $P$ inverts each crossing in the given order. This preserves
the braid relations and defines an involutive automorphism, so
$C_{ijk}^\#=[A_{ij}^\#,A_{ik}^\#]$.

\begin{lemma}\label{comm}
For $C=C_{ijk}$ or $C=C_{ijk}^{\#}$ we have $M^C=0$ and $u^C=0$.
The scalar in $\C_\omega$ and the degree-two coordinates in both
centers are given by
\[
 \begin{aligned}
 \kappa_C(v)&=\zeta^{6\phi(v_i,v_j,v_k)},\\
 (r_i^C,r_j^C,r_k^C)&=\big(b(v_j,v_k),b(v_k,v_i),b(v_i,v_j)\big).
 \end{aligned}
\]
All other degree-two coordinates vanish.
\end{lemma}
\begin{proof}
Compute the exponent sums in $\mathbb Z^m$ as in
Section~\ref{sec:transportcomposition}. The current degree on strand $s$
is conjugate to $\xi_s$, so its image is always $\varepsilon_s$.
Since $\sigma_i^2$ is pure, each crossing of $T_{ij}^{-1}$ pairs
with a crossing of opposite sign between the same two strands
in $T_{ij}$. For each $i<s<j$, the negative crossing adds
$\varepsilon_s$ to row $j$ and the positive one subtracts it,
by \eqref{hur}. In $\sigma_i^2$ the first crossing adds
$-\varepsilon_j$ to row $i$ and the second adds $-\varepsilon_i$
to row $j$. With $E_{ab}$ the matrix unit in row $a$, column $b$,
we obtain
\[
 M=M^{A_{ij}}=-E_{ij}-E_{ji},\qquad
 N=M^{A_{ik}}=-E_{ik}-E_{ki}.
\]
For the mirror of $A_{ij}$ the two outer crossings involving
strand $s$ now contribute $-\varepsilon_j$ and $\varepsilon_j$
to row $s$. The two middle crossings are negative. Hence the
matrices of the two mirrored generators are $-M$ and $-N$.

Reducing modulo $p$, we apply Proposition~\ref{prop:generalcomm}.
Only row $i$ contributes
to the scalar, giving $\phi(v_i,-v_j,-v_k)=\phi(v_i,v_j,v_k)$
inside the sum. In \eqref{row} the last bracket contributes only
in row $i$, where it gives $b(v_j,v_k)$. In that row the sum
vanishes since $(Nv)_j=(Mv)_k=0$. In rows $j$ and $k$ the only
nonzero matrix entries are in column $i$. The sum gives
\[
 r_j^C=-b(-v_k,v_i)=b(v_k,v_i),\qquad
 r_k^C=b(-v_j,v_i)=b(v_i,v_j).
\]
Every other row is zero. Both the exponent and the degree-two
coordinates are bilinear in $M,N$, so negating both matrices
preserves the formulas.
\end{proof}

\subsection{The Jacobi map}\label{sec:braidjacobi}

Recall that $\Jac:\Lambda^3 V\to V\otimes W$ is given by
\[
 \Jac(x\wedge y\wedge z)
   =x\otimes b(y,z)+y\otimes b(z,x)+z\otimes b(x,y).
\]
Note that the three values of $b$ on the right are precisely the
three $W$-coordinates in Lemma~\ref{comm} for
$(v_i,v_j,v_k)=(x,y,z)$. Thus, for $C=C_{ijk}$ or $C_{ijk}^\#$,
\begin{equation}\label{eq:braidjacobi}
 \sum_{a=1}^m v_a\otimes r_a^C(g)=\Jac(v_i\wedge v_j\wedge v_k),
 \qquad
 \kappa_C(v)=\zeta^{6\phi(v_i,v_j,v_k)}.
\end{equation}

We can add these contributions over a product of commutators.
Indeed, for pure braids $B,D$ with $M^B=M^D=0$, we have $M^{BD}=0$ by
Lemma~\ref{lem:transportcomposition}. All the correction terms in
\eqref{eq:transportW} and \eqref{phase} vanish, so
\begin{equation}\label{eq:braidproduct}
 r^{BD}(g)=r^B(g)+r^D(g),\qquad
 \kappa_{BD}(v)=\kappa_B(v)\kappa_D(v).
\end{equation}
Taking $D=B^{-1}$ gives $r^{B^{-1}}(g)=-r^B(g)$ and
$\kappa_{B^{-1}}(v)=\kappa_B(v)^{-1}$. Hence for an arbitrary
integer power we multiply both the $W$-coordinates and the exponent
of $\zeta$ by the power, reduced modulo $p$.

Suppose $v_1,\ldots,v_m$ form a basis of $V$. Then the tensor
$\sum_a v_a\otimes r_a^B(g)$ determines every $r_a^B(g)$ by
applying the dual basis. Expand the trivector $\tau$ of
Section~\ref{sec:choice} in the wedges of \emph{this} basis.
Using integer lifts of its coefficients as powers of the
corresponding $C_{ijk}$, we obtain a product $B$ for which the
tensor is $\Jac(\tau)=0$ and the phase is
$\zeta^{6\ip{\phi}{\tau}}=\zeta^6$. We will fix the basis and
construct the braid in Section~\ref{sec:taubraid}.

\subsection{Diagonal evaluations}\label{sec:diagonal}

To recover the weights in Proposition~\ref{prop:criterion}, we
consider a simple color $X$ on all $m$ strands. The projected
degrees are now all equal, say to $v$. Lemma~\ref{comm} gives
trivial phases and zero $W$-coordinates. The transporters in
$\exp Z$ need not be trivial individually. We will show that
their product is trivial and use the fact that the same central
character occurs on every strand.

\begin{lemma}\label{diag}
Let $P$ be any product of the $m$-strand braids $C_{ijk}$, their
mirrors and their inverses. For each simple object $X$ in either
center $\C$, $P$ acts as the identity on $X^{\otimes m}$. In
particular,
\[
 \RT_\C(\widehat P;X,\ldots,X)=d_X^m .
\]
\end{lemma}
\begin{proof}
It suffices to prove the assertion about the action for
$B=C_{ijk}$ and $B=C_{ijk}^\#$. Fix $X$ of projected degree $v$.
Take any tuple $g$ of degrees in the support of $X$. Write
$\log g_a=v+w_a+z_a$ with $w_a\in W$ and $z_a\in Z$.

\emph{Step 1.} We compute the remaining coordinates by working
in a group of class at most two. Put $S_v=kv\oplus W$. Then $g_a\in
H_{kv}=\exp(S_v\oplus Z)$
for every $a$. Since $b$ vanishes on $kv$, the bracket restricts
to an alternating map $b_v:S_v\times S_v\to Z$ given by
\[
 b_v(x+w,x'+w')=[x+w,x'+w']
      =q(x\otimes w'-x'\otimes w)
\]
for $x,x'\in kv$ and $w,w'\in W$.
Every further bracket vanishes. In the coordinates
$(y,z)\leftrightarrow\exp(y+z)$ of $S_v\oplus Z$,
Lemma~\ref{lem:grouplaw} thus gives the product
\[
 (y,z)(y',z')=(y+y',z+z'+\tfrac12 b_v(y,y')) .
\]
These formulas include $v=0$, when $b_v=0$.

In this product $S_v$ plays the role of degree one and $Z$ that
of degree two. The crossing rule \eqref{hur} uses only group
operations, so all transporters stay in $H_{kv}$. We may therefore
use \eqref{row} with $y_a=v+w_a$ in place of $v_a$ and $b_v$
in place of $b$. For $B=C_{ijk}$ or $C_{ijk}^\#$ the first
coordinates in this grading vanish since $M^B=0$. The computation
of Lemma~\ref{comm} gives all the remaining coordinates,
\[
 \begin{aligned}
 \log l_i^B(g)&=b_v(y_j,y_k)=[v,w_k-w_j],\\
 \log l_j^B(g)&=b_v(y_k,y_i)=[v,w_i-w_k],\\
 \log l_k^B(g)&=b_v(y_i,y_j)=[v,w_j-w_i],
 \end{aligned}
\]
and $l_a^B(g)=1$ for all other $a$. These three logarithms sum
to zero. The transporters lie in $\exp Z$, where multiplication
is addition in logarithmic coordinates, so their product is $1$.

\emph{Step 2.} We show that the central factors cancel on
$X^{\otimes m}$. Indeed, for $c\in\exp Z$ the operator $A_c^X$
preserves every fiber by
centrality. It also commutes with every $A_a^X$ by \eqref{projrep},
since $\bar c=0$ makes both multipliers one. Thus $A_c^X$ is an
endomorphism in the center by Lemma~\ref{lem:halfoperators}.
Schur's lemma gives $A_c^X=\lambda_X(c)\id_X$ for a scalar
$\lambda_X(c)\in\CC^\times$. Equation~\eqref{projrep} on $\exp Z$
gives $\lambda_X(cc')=\lambda_X(c)\lambda_X(c')$.
It follows that the product of the three scalars is
\[
 \lambda_X(l_i^B(g)l_j^B(g)l_k^B(g))=\lambda_X(1)=1.
\]
In $\C_\omega$ the additional phase is
$\kappa_B(v,\ldots,v)=\zeta^{6\phi(v,v,v)}=1$, and in $\C_0$
it is always one. By Proposition~\ref{prop:braidphase}, $B$ fixes
every homogeneous tensor. Hence so do the inverses and all
products of these braids. The trace of this identity is
$(\dim_\CC X)^m=d_X^m$.
\end{proof}

This verifies condition~(1) of Proposition~\ref{prop:criterion}
for every product in Lemma~\ref{diag}.

\section{Construction of the distinguishing link}\label{sec:trace}

It remains to find a pure braid on $d=3n$ strands and a tuple
$g\in G^d$ for which all transporters are trivial and the phase
is nontrivial. We use the trivector $\tau$ of
Section~\ref{sec:choice} to construct a braid $\beta$. For every
lift of a fixed basis of $V$ the transporters of $\beta$ are
central and its phase is $\zeta^6$.

To cancel the central transporters we compose $\beta$ with its
mirror $\beta^\#$. The mirror has the same phase by
Lemma~\ref{comm} and \eqref{eq:braidproduct}. Thus the phase of the product
will be $\zeta^{12}\ne 1$. In Section~\ref{sec:lifts} we choose
a lift for which the mirror contributes the inverse transporter
on each strand.

\subsection{The pure braid associated to a trivector}\label{sec:taubraid}

Recall that $\tau\in\ker\Jac$ and $\phi\in\Lambda^3 V^*$ satisfy
$\ip{\phi}{\tau}=1$.
Fix an ordered basis $e_1,\ldots,e_d$ of $V$ over $k$ with
dual basis $e^1,\ldots,e^d$. Write
\[
 \tau=\sum_{i<j<k}t_{ijk}\,e_i\wedge e_j\wedge e_k
\]
with $t_{ijk}\in k$. For each coefficient take an integer
representative $\widetilde t_{ijk}$, for instance in
$\{0,\ldots,p-1\}$. Replace each basis wedge by the commutator
$C_{ijk}=[A_{ij},A_{ik}]$ and form the pure braids
\[
 \beta=\prod_{i<j<k} C_{ijk}^{\,\widetilde t_{ijk}},
 \qquad P=\beta^\#\beta .
\]
The factors of $\beta$ are written from left to right in
lexicographic order of the triples, with the rightmost acting
first. The mirror operation preserves the order of the factors,
so $\beta^\#$ is the same product with $C_{ijk}^\#$ in place of
$C_{ijk}$.

The powers in $\beta$ are now fixed. To evaluate $\beta$ on an
arbitrary tuple $g\in G^d$, put $v=\bar g$ and let $T_g:V\to V$
be the $k$-linear map taking $e_i$ to $v_i=\bar g_i$. The
trivector obtained by substituting the projected degrees for
the basis vectors is
\[
 t_g=(\Lambda^3 T_g)\tau
     =\sum_{i<j<k} t_{ijk}\,v_i\wedge v_j\wedge v_k .
\]

\begin{lemma}\label{lem:taubraid}
For $B\in\{\beta,\beta^\#,P\}$ we have $M^B=0$ and $u^B(v)=0$.
For $B=\beta$ or $\beta^\#$ and $1\le a\le d$, the degree-two
coordinate on strand $a$ in both centers and the scalar in
$\C_\omega$ are given by
\[
 r_a^B(g)=b\big((\Lambda^2 T_g)(\iota_{e^a}\tau)\big),\qquad
 \kappa_B(v)=\zeta^{6\ip{\phi}{t_g}} .
\]
For $P=\beta^\#\beta$ we have $r^P(g)=2r^\beta(g)$ and
\[
 \kappa_P(v)=\zeta^{12\ip{\phi}{t_g}},\qquad
 \Jac(t_g)=\tfrac12\sum_{a=1}^d v_a\otimes r_a^P(g).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{comm}, $M^{C_{ijk}}=M^{C_{ijk}^\#}=0$. Hence every
product $B$ of these braids and their inverses has $M^B=0$ and
$u^B(v)=M^Bv=0$ by Lemma~\ref{lem:transportcomposition}.
For $B=\beta$ or $\beta^\#$, equations~\eqref{eq:braidjacobi}
and~\eqref{eq:braidproduct} give
\[
 \begin{aligned}
 \kappa_B(v)&=\zeta^{6\sum_{i<j<k}t_{ijk}\phi(v_i,v_j,v_k)}
 =\zeta^{6\ip{\phi}{t_g}},\\
 \sum_a v_a\otimes r_a^B(g)&=\Jac(t_g).
 \end{aligned}
\]
When $T_g$ is singular, the second identity need not determine
the individual $r_a^B(g)$. To compute them, recall from
Section~\ref{sec:pairlinear} that
\[
 \iota_{e^a}(e_i\wedge e_j\wedge e_k)
 =\delta_{ai}e_j\wedge e_k+\delta_{aj}e_k\wedge e_i
   +\delta_{ak}e_i\wedge e_j .
\]
Contraction selects the strand before $T_g$ is applied, even if
some of the $v_i$ coincide. Applying $\Lambda^2 T_g$ and then $b$
gives $r_a^{C_{ijk}}(g)$ and the same value for the mirror by
Lemma~\ref{comm}. Summing with coefficients $t_{ijk}$ gives $r_a^B(g)$.
Finally, applying \eqref{eq:braidproduct} to $P=\beta^\#\beta$
gives $r^P(g)=2r^\beta(g)$ and $\kappa_P(v)=\kappa_\beta(v)^2$.
\end{proof}

\begin{example}
For dependent $v_a$, the equality $\Jac(t_g)=0$ need not force
$r^\beta(g)=0$. Choose $i<j<k$ with $t_{ijk}\ne0$, take
$v_j=e_j$, $v_k=e_k$ and set the other $v_a$ to zero.
Then $t_g=0$ since $T_g$ has rank two, yet
$r_i^\beta(g)=t_{ijk}b(e_j,e_k)\ne0$ by the contraction formula
and Lemma~\ref{inj}.
\end{example}

We now specialize to a \emph{lift} of the chosen basis, i.e.,
a tuple $g$ with $\bar g_i=e_i$ for all $i$. Then $T_g=\id_V$
and $t_g=\tau$. Applying
$e^a\otimes\id_W$ to $\Jac(\tau)=\sum_j e_j\otimes r_j^\beta(g)$ gives
\[
 r_a^\beta(g)=r_a^{\beta^\#}(g)
   =(e^a\otimes\id_W)\Jac(\tau)=0 .
\]
Since the $V$-coordinates also vanish, the transporters of
both braids lie in $\exp Z$. Thus $\beta g=\beta^\#g=g$. For
\emph{every} such lift,
\begin{equation}\label{nontriv}
 \kappa_P(e_1,\ldots,e_d)=\zeta^{12\ip{\phi}{\tau}}=\zeta^{12}\ne1 ,
\end{equation}
since $p\ge5$ is prime. We still need the two central
transporters on each strand to be inverses.

\subsection{Mirror symmetry}\label{sec:mirror}

To compare a braid with its mirror, we seek a change of state
that exchanges the two crossing rules in \eqref{hur}. For a
tuple of degrees $g\in G^d$ define the \emph{prefix} at position $i$ by
\[
 s_i(g)=g_1\cdots g_{i-1}\qquad(1\le i\le d+1),\qquad s_1(g)=1 .
\]
Write $s_i=s_i(g)$ when the tuple is clear. If the degrees at
$i,i+1$ are $a,b$, the three consecutive prefixes are $s=s_i$,
$t=sa$ and $u=sab$. Both crossings preserve the product $ab$,
so only the middle prefix $t$ can change. By \eqref{hur} it becomes
\[
 \sigma_i:\quad sb=st^{-1}u,\qquad
 \sigma_i^{-1}:\quad saba^{-1}=ut^{-1}s .
\]
Inverting all prefixes exchanges these rules, since
$(st^{-1}u)^{-1}=u^{-1}ts^{-1}$. As $g_i=s_i^{-1}s_{i+1}$,
the degree at position $i$ must then become
$s_i s_{i+1}^{-1}=s_i g_i^{-1}s_i^{-1}$.

We extend this operation to the transporters. As in
Section~\ref{sec:braidphase}, write $(g,h)\in G^d\times G^d$
for a state, with both tuples indexed by current positions.
A strand starting at degree $x$ with transporter $1$ and now at
position $i$ has degree $g_i=h_i x h_i^{-1}$. Inverting prefixes
changes this to $(s_i h_i)x^{-1}(s_i h_i)^{-1}$. Thus we define
\[
 m(g)_i=s_i g_i^{-1}s_i^{-1},\qquad
 \mathcal M(g,h)=\big(m(g),(s_i h_i)_{i=1}^d\big).
\]
We let a braid $B$ act on such states by \eqref{hur}, allowing
arbitrary initial transporters. The output degree tuple $Bg$
depends only on $g$.

\begin{lemma}\label{lem:mirror}
The map $\mathcal M$ is an involution on $G^d\times G^d$ and
$\mathcal M B=B^\#\mathcal M$ for every braid $B$.
If $B$ is pure, then for every $g\in G^d$ and $1\le i\le d$,
\[
 l_i^{B^\#}(m(g))=s_i(Bg)\,l_i^B(g)\,s_i(g)^{-1}.
\]
\end{lemma}
\begin{proof}
We first check the involution property. The prefixes telescope
in the given order,
\[
 s_i(m(g))=\prod_{j=1}^{i-1}\big(s_j(g)s_{j+1}(g)^{-1}\big)
           =s_i(g)^{-1}.
\]
Applying $\mathcal M$ twice therefore restores every prefix and
hence every degree. It also restores $h_i$, since the two left
multipliers are inverses.

Next we prove the identity on states for one crossing. It
suffices to check $\mathcal M\sigma_i^{-1}=\sigma_i\mathcal M$.
The two rules for the middle prefix prove equality on degrees.
For adjacent entries $(a,b\,;\,h_i,h_{i+1})$ with prefix $s$,
applying $\sigma_i^{-1}$ first gives
$(aba^{-1},a\,;\,a h_{i+1},h_i)$. The new prefixes at these
positions are $s$ and $saba^{-1}$, so $\mathcal M$ gives transporters
\[
 (sa h_{i+1},\,saba^{-1}h_i).
\]
In the other order $\mathcal M$ first gives transporters
$(sh_i,sa h_{i+1})$ and second degree $b'=(sa)b^{-1}(sa)^{-1}$.
The positive crossing therefore gives
\[
 (sa h_{i+1},\,(b')^{-1}sh_i)=(sa h_{i+1},\,saba^{-1}h_i).
\]
All other transporters agree because their prefixes are unchanged
by the crossing. Conjugating by $\mathcal M$ gives the identity
with the signs exchanged. Composing in the order of the letters
proves the assertion for $B$.

Finally suppose $B$ is pure. To extract the formula for
$l_i^{B^\#}$, start at $g$ with all transporters equal to $1$. In
$\mathcal M B$, the map $\mathcal M$ multiplies
the final transporter of $B$ by $s_i(Bg)$ on the left.
In $B^\#\mathcal M$, the braid $B^\#$ starts at $m(g)$ with
transporter $s_i(g)$ on strand $i$. This strand returns to
position $i$ by purity, and every factor in \eqref{hur} multiplies
on the left. Equating the two results gives
\[
 s_i(Bg)l_i^B(g)=l_i^{B^\#}(m(g))s_i(g).
\]
Right multiplication by $s_i(g)^{-1}$ gives the formula.
\end{proof}

For any lift $g$ of the chosen basis, $\beta g=g$ and
$l_i^\beta(g)$ is central by Section~\ref{sec:taubraid}.
Lemma~\ref{lem:mirror} therefore gives
\[
 l_i^{\beta^\#}(m(g))=s_i(g)l_i^\beta(g)s_i(g)^{-1}=l_i^\beta(g).
\]
In $P=\beta^\#\beta$, however, the input to $\beta^\#$ is
$\beta g=g$. We must relate the value of the same transporter
word at $m(g)$ to its value at $g$.

\subsection{Choosing lifts of a basis}\label{sec:basislifts}\label{sec:lifts}

Recall the involution of Section~\ref{sec:centralizers},
\[
 \eta(\exp(v+w+z))=\exp(-v+w-z)
 \qquad(v\in V,\ w\in W,\ z\in Z).
\]
For any lift $g$ of the basis, both $m(g)_i$ and $\eta(g_i)$
project to $-e_i$. We will choose the lift so that they agree
in $G$. This is useful because $\eta$ is a group automorphism
and acts by inversion on $\exp Z$. Write $\eta g=(\eta(g_i))_i$.

\begin{lemma}\label{lifts}
There exists a lift $g$ of the chosen basis with $m(g)=\eta g$.
For every such lift, $\kappa_P(\bar g)=\zeta^{12}\ne1$ and
\[
 l_i^{\beta^\#}(g)=l_i^\beta(g)^{-1},\qquad l_i^P(g)=1
 \qquad(1\le i\le d).
\]
\end{lemma}
\begin{proof}
\emph{Step 1.} We construct a lift satisfying the required
symmetry. Choose $g_1,\ldots,g_d$ in order. Suppose that
$m(g)_j=\eta(g_j)$ for $j<i$. The prefix $s_i=g_1\cdots g_{i-1}$ is already
determined, and the prefix identity in Lemma~\ref{lem:mirror} gives
\[
 \eta(s_i)=\prod_{j=1}^{i-1}m(g)_j=s_i^{-1}.
\]
For $i=1$ this holds since $s_1=1$.

By Lemma~\ref{lem:grouplaw}, $s^p=1$ for every $s\in G$,
so $s\mapsto s^{(p+1)/2}$ is inverse to squaring.
Put $a=s_i^{1/2}$. Then $\eta(a)=a^{-1}$. Multiplying
$\eta(g_i)=s_i g_i^{-1}s_i^{-1}$ on the left by $a^{-1}$
and on the right by $a$ gives the equivalent condition
\[
 \eta(a g_i a^{-1})=(a g_i a^{-1})^{-1}.
\]
Since $\eta(\exp(e_i))=\exp(-e_i)$, we can take
\[
 g_i=a^{-1}\exp(e_i)a .
\]
Conjugation preserves the projection to $V$, so $\bar g_i=e_i$.
This completes the induction.

\emph{Step 2.} We show that the transporters cancel for any
such lift. Since $l_i^{\beta^\#}$ is a group word, applying $\eta$
to its value amounts to applying $\eta$ to each input. Using
$m(g)=\eta g$ and the comparison in Section~\ref{sec:mirror},
we obtain
\[
 \eta\big(l_i^{\beta^\#}(g)\big)
 =l_i^{\beta^\#}(\eta g)
 =l_i^{\beta^\#}(m(g))
 =l_i^\beta(g).
\]
Since $l_i^{\beta^\#}(g)\in\exp Z$, the left side is
$l_i^{\beta^\#}(g)^{-1}$. Using $\beta g=g$ in \eqref{transport} yields
\[
 l_i^P(g)=l_i^{\beta^\#}(\beta g)l_i^\beta(g)
          =l_i^\beta(g)^{-1}l_i^\beta(g)=1 .
\]
The phase is $\zeta^{12}\ne 1$ by \eqref{nontriv}.
\end{proof}

\begin{remark}\label{rem:linearlifts}
One can also perform the induction in $\fg$. Let
$\eta_{\fg}=\log\circ\eta\circ\exp$, the linear involution with
signs $-,+,-$ in degrees one, two and three. For $g_i=\exp X_i$
the equation $m(g)_i=\eta(g_i)$ becomes
$\eta_{\fg}(X_i)=-\Ad_{s_i}(X_i)$ by Lemma~\ref{lem:groupcomm}.
Take
\[
 X_i=\tfrac12\big(e_i+\Ad_{s_i^{-1}}(e_i)\big).
\]
Both terms have first coordinate $e_i$. Since $\eta$ preserves
conjugation, $\eta_{\fg}\Ad_s=\Ad_{\eta(s)}\eta_{\fg}$.
Using $\eta(s_i)=s_i^{-1}$ and linearity of $\Ad_{s_i}$ gives
\[
 \eta_{\fg}(X_i)
   =-\tfrac12\big(e_i+\Ad_{s_i}(e_i)\big)=-\Ad_{s_i}(X_i).
\]
Thus this choice also gives a lift as in Lemma~\ref{lifts}.
\end{remark}

\subsection{Proof of Theorem~\ref{counter}}\label{sec:proofcounter}

\begin{proof}
Fix $n\geq 2$ and a prime $p\geq 5$. Take $\tau$ and $\phi$ as in
Section~\ref{sec:choice}, and let $G$ and $\omega=\omega_\phi$
be as in Theorem~\ref{local}. In particular,
$G$ has exponent $p$ and nilpotency class three. The centers
$\C_0$ and $\C_\omega$ are unitary modular tensor categories as
in Section~\ref{sec:center}. By Corollary~\ref{agree}, the
single bijection matching the labels $([g],\chi)$ identifies the link
tensors on all oriented framed links with fewer than $d=3n$
components. This proves the first assertion.

For the second assertion take
\[
 \link=\widehat P,\qquad P=\beta^\#\beta,
 \qquad \beta=\prod_{i<j<k} C_{ijk}^{\,\widetilde t_{ijk}}
\]
as in Section~\ref{sec:taubraid}. Since $P$ is pure, $\link$
has $d$ ordered components, each with framing zero.
Lemma~\ref{diag} gives the diagonal entries $d_X^d$ in both
centers. For the tuple $g$ of Lemma~\ref{lifts}, every transporter
is trivial and $\kappa_P(\bar g)=\zeta^{12}\ne 1$. In particular,
the estimate in the proof of Proposition~\ref{prop:criterion} gives
\[
 \mathcal K_{\C_0}(\link)-\operatorname{Re}\mathcal K_{\C_\omega}(\link)
 \geq |G|^d\big(1-\operatorname{Re}\zeta^{12}\big)>0.
\]
Thus the weighted sums differ. Since the diagonal entries
determine the simple dimensions, Proposition~\ref{prop:criterion}
rules out every bijection of simple labels, proving the second
assertion.

Finally, suppose there were a braided equivalence from $\C_0$ to
$\C_\omega$. Both categories are unitary, hence pseudo-unitary.
The equivalence would transport the canonical spherical structure
of $\C_0$ to a spherical structure on $\C_\omega$ with positive
simple dimensions. By \cite[Proposition~8.23]{ENO} this is the
canonical spherical structure of $\C_\omega$.
The braiding and duality determine the Drinfeld isomorphism
$u_X:X\to X^{**}$, and the twist is $u_X^{-1}$ composed with
the pivotal map, as in Section~\ref{sec:ribbon}. The
equivalence would therefore preserve the twist and be ribbon.
By Lemma~\ref{lem:rtfunctor}, its bijection of simple labels would
then identify the tensors on $\link$, a contradiction.
\end{proof}

\subsection{The exact difference of the two weighted sums}\label{sec:exacttrace}

Keep $P=\beta^\#\beta$, $\link=\widehat P$ and
$\Acal=\Acal(P)$ as above. To distinguish the centers we used
only one tuple in $\Acal$ with nontrivial phase. We can in fact
sum the phases by grouping the tuples according to the trivector
$t_g=(\Lambda^3 T_g)\tau$ of Section~\ref{sec:taubraid}.

\begin{proposition}\label{prop:exacttrace}
Let $N$ be the number of $g\in\Acal$ with $t_g=\tau$.
Then $N>0$, and every nonzero element of $\ker\Jac$ occurs
exactly $N$ times among the $t_g$ for $g\in\Acal$. Moreover,
\begin{equation}\label{diff}
 \mathcal K_{\C_0}(\link)-\mathcal K_{\C_\omega}(\link)
          =|G|^d p^n N>0.
\end{equation}
\end{proposition}
\begin{proof}
\emph{Step 1.} We determine which tuples can contribute to the
difference. For $g\in\Acal$ every $r_a^P(g)$ is zero. By
Lemma~\ref{lem:taubraid} we have
\[
 \Jac(t_g)=\tfrac12\sum_a \bar g_a\otimes r_a^P(g)=0,\qquad
 \kappa_P(\bar g)=\zeta^{12\ip{\phi}{t_g}} .
\]
If $T_g$ is singular, then $t_g$ is supported on the proper
subspace $\operatorname{im}T_g$ and hence is zero by
Lemma~\ref{full}. If $T_g$ is invertible, then so is $\Lambda^3 T_g$
and $t_g\ne0$. Thus a nontrivial phase requires the projected
degrees to form a basis. The lift of Lemma~\ref{lifts} belongs
to $\Acal$ and has $T_g=\id_V$, so $t_g=\tau$ and $N>0$.

\emph{Step 2.} We show that the nonzero elements of $\ker\Jac$
occur equally often by lifting the action of $\GL_3(E)$ to
$\Acal$. By Lemmas~\ref{lem:traceform} and~\ref{full}, the
action is transitive on these elements, and for $F\in\GL_3(E)$
the map $\Lambda^2 F$ preserves $K$. It therefore induces an automorphism $F_W$ of
$W=\Lambda^2 V/K$ satisfying $F_W b(x,y)=b(Fx,Fy)$. Applying this
to the three terms of the Jacobi map gives
\[
 (F\otimes F_W)\Jac=\Jac(\Lambda^3 F).
\]
Consequently $F\otimes F_W$ preserves $\operatorname{im}\Jac$
and induces an automorphism $F_Z$ of $Z=(V\otimes W)/\operatorname{im}\Jac$.
Since $F_Z q=q(F\otimes F_W)$, the map $F\oplus F_W\oplus F_Z$
preserves both brackets defining $\fg$. By Lemma~\ref{lem:grouplaw}
it gives a group automorphism $F_G$ of $G$.

Acting entrywise, $F_G$ preserves $\Acal$ since
$l_i^P(F_G g)=F_G(l_i^P(g))$ for each transporter word. Also,
$T_{F_G g}=F T_g$, so $t_{F_G g}=(\Lambda^3 F)t_g$.
For $0\ne t\in\ker\Jac$, choose $F$ with $(\Lambda^3 F)\tau=t$.
Then $F_G$ gives a bijection between the tuples in $\Acal$ with
$t_g=\tau$ and those with $t_g=t$. The form $\phi$ need not
be invariant under $F$.

\emph{Step 3.} We sum the phases over $\ker\Jac$.
By Lemma~\ref{full} the additive group of $\ker\Jac$ has $p^n$
elements. The map $\chi(t)=\zeta^{12\ip{\phi}{t}}$ is a character
of this group by linearity, with $\chi(\tau)=\zeta^{12}\ne1$.
Translating the sum of $\chi$ over the group by $\tau$ leaves
the sum unchanged and multiplies it by $\chi(\tau)$. Thus the
sum is zero and $\sum_{0\ne t\in\ker\Jac}\chi(t)=-1$.

Tuples with $t_g=0$ have scalar one and contribute equally to
both traces. By Proposition~\ref{prop:kirbytrace} the difference
divided by $|G|^d$ is therefore
\[
 N\sum_{0\ne t\in\ker\Jac}\big(1-\chi(t)\big)
 =N\big((p^n-1)-(-1)\big)=p^n N .
\]
This proves \eqref{diff}.
\end{proof}

\begin{remark}
In the reverse convention of Remark~\ref{rem:reverse} the
positive crossing on $M\otimes N$ is $c_{N,M}^{-1}$ and the
pivotal structure is unchanged. Thus evaluating the closure of a pure braid in
that convention amounts to evaluating the closure of its mirror
in ours. In the present case
\[
 P^\#=\beta\beta^\#=\beta P\beta^{-1}.
\]
Since $\beta$ is pure, $R_{P^\#}=R_\beta R_P R_\beta^{-1}$
on the same ordered tensor product for each coloring. Thus the
traces agree and \eqref{diff} holds in either convention.
\end{remark}

\section{A six-component example}\label{sec:example}

We give the distinguishing braid for $n=2$ and $p=5$.
Let $k=\FF_5$ and $E=k[t]/(t^2-2)$, where $2$ is a nonsquare in
$k$. We also write $t$ for its residue class.
Let $u_1,u_2,u_3$ be the standard $E$-basis of $V=E^3$. As an
ordered basis over $k$ take
\[
 e_{2a-1}=u_a,\quad e_{2a}=tu_a \qquad (a=1,2,3).
\]
Denote the dual basis by $e^1,\ldots,e^6$ and write
$e_{ijk}=e_i\wedge e_j\wedge e_k$. We claim that we can take
\begin{equation}\label{eq:sixtau}
 \tau=e_{135}+3(e_{146}+e_{236}+e_{245}),\qquad
 \phi=e^1\wedge e^3\wedge e^5 .
\end{equation}

To verify this choice, take an algebraic closure $\kb$ of $k$
containing $E$. The two embeddings of $E$ in $\kb$ send $t$ to
$t$ and $t^5=-t$, respectively. In the decomposition
$\kb\otimes_k V=V_0\oplus V_1$ of Appendix~\ref{sec:tracedual},
$e_{2a-1}$ corresponds to $(u_a,u_a)$ and $e_{2a}$ to
$(tu_a,-tu_a)$. Thus in the extended space the two vectors
$e_{2a-1}\pm t^{-1}e_{2a}$ are twice the $a$th coordinate
vectors in the first and second blocks, respectively. Here
$t^{-1}$ acts on the scalar factor $\kb$.

Let $t_i$ be the wedge of the three coordinate vectors of $V_i$
in order. By Appendix~\ref{sec:tracedual}, $\tau_1=t_0+t_1$, so
\[
 \frac12\sum_{\epsilon=\pm1}
 \bigwedge_{a=1}^3(e_{2a-1}+\epsilon t^{-1}e_{2a})
     =4(t_0+t_1)=4\tau_1=\tau_4 .
\]
In expanding the left hand side, only the terms containing an even
number of factors $t^{-1}$ survive. Since $t^{-2}=3$, we obtain
precisely the trivector in \eqref{eq:sixtau}. Thus $\tau\in\ker\Jac$,
and $\ip{\phi}{\tau}=1$ by the coefficient of $e_{135}$.

The dimensions of the three summands of the Lie algebra are
\[
 \dim V=6,\qquad \dim W=\binom62-6=9,\qquad
 \dim Z=6\cdot9-\left(\binom63-2\right)=36 .
\]
Indeed, $\dim_k K=6$ by Lemma~\ref{lem:traceform} and
$\dim_k\ker\Jac=2$ by Lemma~\ref{full}. Thus the group $G$ has order
$5^{51}$.

The four nonzero coefficients of $\tau$ determine our braid.
With $C_{ijk}=[A_{ij},A_{ik}]$ as in
Section~\ref{sec:threebraid}, put
\[
 \beta=C_{135}C_{146}^{\,3}C_{236}^{\,3}C_{245}^{\,3},
 \qquad P=\beta^\#\beta .
\]
The tuple of Lemma~\ref{lifts} contributes $|G|^6$ to
$\mathcal K_{\C_0}(\widehat P)$ and $\zeta^{12}|G|^6=\zeta^2|G|^6$
to $\mathcal K_{\C_\omega}(\widehat P)$. Thus $\widehat P$ distinguishes the two
centers by Lemma~\ref{diag} and Proposition~\ref{prop:criterion}.

Counting letters before reduction, $A_{ij}$ has length $2(j-i)$.
Thus the four commutators in the displayed order have lengths
$24,32,20,20$. The word for $P$ has length
$2(24+3(32+20+20))=480$.

\begin{remark}
The plane $\ker\Jac$ also occurs in a different group cohomology
problem. Let $a$ be a nonsquare in $k$ and write
$f_{ijk}=f_i\wedge f_j\wedge f_k$ for a basis $f_1,\ldots,f_6$.
In \cite[proof of Theorem~2.6, Step~2]{HKY}, Hoshi, Kang and
Yamasaki obtain the plane spanned by
\[
 w_1=f_{123}+f_{156}-a f_{246}+f_{345},\qquad
 w_2=a(f_{126}+f_{234}+f_{456})-f_{135}.
\]
For $s\in E$ with $s^2=a$, direct expansion gives
\[
 (f_1+s f_4)\wedge(f_3+s f_6)\wedge(f_5+s f_2)=-w_2-s w_1 .
\]
The wedges for $s$ and $-s$ span the same plane over $E$ as
$w_1,w_2$. More explicitly, take $a=3$, $s=t^{-1}$ and
\[
 (f_1,f_4,f_3,f_6,f_5,f_2)=(e_1,e_2,e_3,e_4,e_5,e_6).
\]
The two wedges above are then $8t_0$ and $8t_1$, so they span
$E\otimes_k\ker\Jac$ by Appendix~\ref{sec:tracedual}. Thus
$w_1,w_2$ span $\ker\Jac$ over $k$, and taking the half-sum
gives $\tau=-w_2$. For any other nonsquare $a=3c^2$,
$c\in k^\times$, rescale $f_4,f_6,f_2$ by $c^{-1}$ and take
$s=ct^{-1}$ to obtain the same wedges.

Here $a$ denotes the parameter in the forms in Step~1 of
\cite[proof of Theorem~2.6]{HKY}. The coefficient of
$f_1^*\wedge f_5^*$ in the third form is $-a$. By
\cite[Eq.~(1)]{HKY}, the printed relation $[u_1,u_5]=v_3^t$
gives coefficient $+t$, so that relation requires $t=-a$ to
give the indicated form. We use only the plane in Step~2.
The commutator subgroup in their construction has dimension
three, whereas $[Q,Q]=W$ has dimension nine in ours.
\end{remark}

\begin{remark}\label{rem:checksign}
We can check the sign in \eqref{projrep} directly from the
braid relation. Take a right-associated tensor of three basis
vectors of Lemma~\ref{lem:kirbybasis} with all second indices
equal to $1$ and projected degrees $a,b,c$ satisfying
$\phi(a,b,c)=1$. In the formula for $A_r f_{x,h}$ replace the
exponent $3\phi(\bar x,\bar r,\bar h)$ by
$s\phi(\bar x,\bar r,\bar h)$, $s\in k$, keeping the associator
fixed.

For the current projected degrees $u,v,w$, applying $\sigma_1$
requires the inverse associator before the crossing and the
forward associator after it. Their combined exponent is
$\phi(u,v,w)-\phi(v,u,w)=2\phi(u,v,w)$. The crossing $\sigma_2$
requires no reassociation. Thus the two occurrences of $\sigma_1$
in $\sigma_1\sigma_2\sigma_1$ contribute $2+2$, whereas the
single occurrence in $\sigma_2\sigma_1\sigma_2$ contributes $-2$.

Only the strand starting in position one receives two operators.
In the first word their indices project to $-b$ and then $-c$,
giving $s\phi(a,-c,-b)=-s$. In the second word the order is
reversed, giving $s$. By \eqref{hur} the output indices agree,
so we compare the total exponents
\[
 \sigma_1\sigma_2\sigma_1:\ 4-s,\qquad
 \sigma_2\sigma_1\sigma_2:\ -2+s.
\]
The braid relation requires $s=3$. At $p=5$, this gives $1,1$,
whereas $s=-3$ gives $2,0$.
\end{remark}

\clearpage
\makeatletter
\def\toclevel@section{0}
\def\toclevel@subsection{1}
\makeatother
\addtocontents{toc}{\protect\addvspace{.7\baselineskip}}
\section{The number of components and the rank}\label{sec:rank}

Recall that $m(R)$ is the least positive integer $m$ such that
$\C\sim_m\D$ implies ribbon equivalence for categories of rank at
most $R$. By Theorem~\ref{rec}, we can take as an upper bound
the largest number of components of the links $\link_r$ for
$1\le r\le R$. Indeed, the bijection in the definition of
$\C\sim_m\D$ already forces the ranks to be equal.

By Theorem~\ref{counter}, $m(R)$ is unbounded. To estimate its
growth from below we need an upper bound on the ranks in our
construction. The largest contribution to $\log_p|G|$ comes
from $\dim_k Z$, which grows cubically in $d$. We will pass
to a central quotient for which this dimension is at most
quadratic and the same link still distinguishes the two centers.

\begin{proposition}\label{prop:rank}
For every prime $p\geq5$ and every $d=3n$, $n\geq2$, we have
\begin{equation}\label{rankb}
 m\big(p^{\,2d(d-1)}\big)\geq d .
\end{equation}
Consequently for each fixed $p\geq5$,
\[
 m(R)\geq\sqrt{\frac{\log_p R}{2}}-O(1)
 \qquad\text{as }R\longrightarrow\infty.
\]
\end{proposition}
\begin{proof}
We first choose the quotient, then check the two assertions of
Theorem~\ref{counter} for the resulting group and estimate the ranks.

\emph{Step 1.} We reduce the dimension of the central subspace
while retaining the injectivity in Lemma~\ref{inj}. Keep
$V,W,b$ and $\Jac$ as in Section~\ref{sec:space} and put
$w=\dim W=d(d-3)/2$. Recall that $q:V\otimes W\to Z$ is the
quotient by $\operatorname{im}\Jac$. We claim that there exists
a linear map $F:Z\to k^{d+w}$ such that
\[
 Fq(v\otimes y)\ne0\qquad(0\ne v\in V,\ 0\ne y\in W).
\]
In fact, choose $F$ uniformly among the linear maps. For each such
pair, $q(v\otimes y)$ is nonzero by Lemma~\ref{inj}. Taking it as
the first vector of a basis of $Z$ shows that its image is uniformly
distributed, so the probability of zero is $p^{-(d+w)}$. The
probability of zero for at least one pair is at most
$(p^d-1)(p^w-1)p^{-(d+w)}<1$. This proves the claim.

Replace $Z$ by $Z'=\operatorname{im}F$ and $q$ by $q'=Fq$ with
codomain $Z'$. Since $q'\Jac=0$, the bracket of
Section~\ref{sec:gradedgroup} still satisfies the Jacobi identity.
The map $(v,y,z)\mapsto(v,y,Fz)$ preserves the brackets and
hence the product of Lemma~\ref{lem:grouplaw}. Thus the resulting
group is $G'=G/\exp(\ker F)$. Since
$\exp(\ker F)\subseteq\gamma_3(G)\subseteq[G,G]$ by
Lemma~\ref{prop:lowercentral}, we still have $G'_{\rm ab}=V$.

\emph{Step 2.} We compare the centers for $G'$ with cocycles
$1$ and $\omega'(g,h,r)=\zeta^{-\phi(\bar g,\bar h,\bar r)}$.
For $v\ne0$ the map $y\mapsto q'(v\otimes y)$ is injective by
Step~1. Thus the proof of Proposition~\ref{prop:centralizers}
applies with $q'$ in place of $q$. In particular, commuting
pairs still satisfy the equality in $V\otimes W$ used to prove
the symmetry of $B_U$. For each proper subspace $U$ of $V$,
pull back $B_U^Q$ along the projection of the preimage of $U$
in $G'$ to $Q_U$. As in Section~\ref{sec:pullback}, exponentiating
this cochain gives a trivialization of the restricted cocycle
which is symmetric on commuting pairs. We therefore have the common
labeling of
Proposition~\ref{prop:commonlabels} and the agreement of the link
tensors for fewer than $d$ components by Corollary~\ref{agree}.

For the distinguishing link, take the image in $(G')^d$ of the
tuple of Lemma~\ref{lifts}.
Since each transporter is a group word, it is still the identity
on this tuple. By the calculation in Proposition~\ref{prop:braidphase}, the
phase depends only on $\phi$ and the projected degrees for this
braid, so it is still $\zeta^{12}$. The proof of Lemma~\ref{diag} applies with
$q'$ in place of $q$, since the bracket on $kv\oplus W$ still
takes values in the central subspace $Z'$. Proposition~\ref{prop:criterion}
now distinguishes the two centers. This argument uses the strict
inequality between the real parts of the traces. The action of
$\GL_3(E)$ used in the exact formula \eqref{diff} need not descend
to the quotient.

\emph{Step 3.} We bound the ranks of the two centers. By
construction,
\[
 \log_p |G'|=d+w+\dim Z'\leq 2(d+w)=d(d-1).
\]
The simple dimensions are positive integers, so the rank is at
most the sum of their squares. By the description of the labels
in Proposition~\ref{prop:commonlabels}, this sum in either center is
\[
 \sum_{[g]}|[g]|^2\sum_{\chi\in\Irr(Z_{G'}(g))}(\dim\chi)^2
 =\sum_{[g]}|[g]|^2|Z_{G'}(g)|=|G'|^2,
\]
where we sum over the conjugacy classes of $G'$. Thus both
ranks are at most $p^{2d(d-1)}$. The two centers agree through
$d-1$ components and are inequivalent, proving \eqref{rankb}.

For $R$ sufficiently large choose the largest
multiple of three $d\leq\sqrt{(\log_p R)/2}$. Then
$p^{2d(d-1)}\leq R$, and the last assertion follows by monotonicity.
\end{proof}

The following calculation explains why the construction does
not settle the question of a uniform bound for categories with
bounded fusion multiplicities.

\begin{remark}\label{rem:multiplicity}
Write $G,q$ for the original group and map or for $G',q'$ of
Proposition~\ref{prop:rank}, and put $w=\dim_k W=d(d-3)/2$.
On the untwisted side take $g=\exp v$ with $0\ne v\in V$.
Take the simple objects $X,Y$ with supports $[g],[g^2]$,
respectively, and trivial centralizer representations. For $u\in W$ put
\[
 z_u=\exp(-q(v\otimes u)).
\]
These elements are central and pairwise distinct by the
injectivity of $u\mapsto q(v\otimes u)$, proved in
Lemma~\ref{inj} for the original group and retained in Step~1
of the preceding proof.
Conjugating $g$ by $\exp(\pm u)$ gives $gz_u^{\pm1}$.
Thus each pair $(gz_u,gz_u^{-1})$ consists of conjugates of $g$
with product $g^2$. Since $g$ has odd order, $Z_G(g^2)=Z_G(g)$.
This centralizer fixes every such pair. The action on the basis
of $X$ indexed by $[g]$ is by permutation, so these pairs give
independent invariant vectors in the degree-$g^2$ fiber of
$X\otimes X$. By Proposition~\ref{prop:projectiveclassification},
the multiplicity of $Y$ is the multiplicity of the trivial
representation in this fiber. Hence
\[
 N_{XX}^Y=\dim\big((X\otimes X)_{g^2}^{Z_G(g^2)}\big)\ \ge\ p^w .
\]
Thus the multiplicities in this family are unbounded.
\end{remark}

We conclude with two questions.
\begin{enumerate}
\item Can one give an explicit upper bound for $m(R)$ without
classifying the fusion rings of rank at most $R$?
\item If all fusion multiplicities are bounded by a fixed constant,
is there a bound on the number of components independent of the rank?
\end{enumerate}
The second question is of particular interest in the multiplicity-free
case. Ng, Rowell and Wen \cite[Introduction]{NRW} conjecture that in
this case the modular data alone determine the category.
Their recovery of the $R$-matrices in a suitable gauge
\cite[Theorem~3 and Eq.~(8)]{NRW} leaves the question of the
simultaneous gauge orbit of $F$ and $R$.

\clearpage
\appendix
\addtocontents{toc}{\protect\addvspace{.7\baselineskip}}

\section{Alternating forms and inflation in degree three}\label{app:algebra}

We give two descriptions of the kernel computed in
Section~\ref{sec:jacobi}. The first, after extending scalars,
gives the coordinates used in the six-component example. The
second identifies its annihilator with the kernel of inflation
on triple cup products. We make explicit the factor of $6$
relating the cup product convention to that of
Section~\ref{sec:localcochains}.

\subsection{Coordinates over a splitting field}\label{sec:tracedual}

Recall that $k=\FF_p$, $E=\FF_{p^n}$ and $V=E^3$, viewed as a
$k$-vector space. In the definition of $\tau_\lambda$ in
Section~\ref{sec:pairlinear}, the trace is a sum over the $n$
embeddings of $E$. We choose coordinates in which each summand
is a determinant on a separate three-dimensional subspace.

Choose an algebraic closure $\kb$ of $k$ containing $E$.
For $0\le i<n$ let $\rho_i:E\to\kb$ send $a$ to $a^{p^i}$ and
apply it entrywise to vectors. Let $V_i$ be a copy of $\kb^3$.
We take exterior powers of the $V_i$ over $\kb$. Identify
$v\in V$ with $1\otimes v$ and use the isomorphism
\[
 \kb\otimes_k V\xrightarrow{\ \sim\ }\bigoplus_{i=0}^{n-1} V_i,
 \qquad c\otimes v\longmapsto (c\rho_i(v))_i
 \quad(c\in\kb,\ v\in V).
\]
Indeed, for a $k$-basis $c_1,\ldots,c_n$ of $E$ the matrix on
each coordinate is $(\rho_i(c_j))_{i,j}$. A row relation with
coefficients $d_i\in\kb$ gives a polynomial $\sum_i d_i X^{p^i}$
vanishing on that basis.
By $k$-linearity it vanishes on all of $E$, so the degree bound
$p^{n-1}<|E|$ forces every $d_i=0$. The Frobenius map
$c\otimes v\mapsto c^p\otimes v$ sends $(v_i)_i$ to
$(v_{i-1}^{\,p})_i$, with indices modulo $n$ and entrywise
powers, since $\rho_{i-1}(v)^p=\rho_i(v)$.

Write $t_i$ for the wedge of the three coordinate vectors of
$V_i$ in order. Recall that $a_x(v)=\Tr_{E/k}(x^{\mathsf T}v)$.
Since this is $\sum_i\rho_i(x)^{\mathsf T}\rho_i(v)$, the
extension of $a_x$ restricts on $V_i$ to the row
$\rho_i(x)^{\mathsf T}$. Pairing three such rows with $t_i$
gives $\rho_i(\det_E(x,y,z))$. Consequently
\[
 \tau_\lambda=\sum_{i=0}^{n-1}\rho_i(\lambda)t_i,
\]
and the two kernels are given by
\[
 \kb\otimes_k\ker\Jac=\bigoplus_i\Lambda^3 V_i,\qquad
 \kb\otimes_k K=\bigoplus_i\Lambda^2 V_i .
\]
Indeed, the formula for $\tau_\lambda$ follows by pairing with
wedges of the $a_x$, which span the dual exterior power after
extending scalars. By Lemma~\ref{full}, it gives an inclusion
$\kb\otimes_k\ker\Jac\subseteq\bigoplus_i\Lambda^3 V_i$ between
spaces of the same dimension $n$. For the description of
$K=\ker b$, contract $\tau_1=\sum_i t_i$ by the coordinate
covectors of each $V_i$. The three contractions give its three
basis bivectors up to sign. Since $K$ is the image of contraction
with $\tau_1$ by Section~\ref{sec:pairlinear}, these bivectors
over all $i$ span $\kb\otimes_k K$.

\begin{remark}
Full support in Theorem~\ref{prop:factorization} is a condition
over $k$. For example, if $n=2$, the elements of $\ker\Jac$ over
$k$ are precisely $\lambda t_0+\lambda^p t_1$ with $\lambda\in E$.
Each nonzero element involves both summands, whereas $t_0$ alone
belongs to the extended kernel and has support of dimension three
over $\kb$.
\end{remark}

\subsection{The annihilator of the kernel of the Jacobi map}\label{app:annihilator}

We return to $k$ and use the determinant pairing of
Section~\ref{sec:exterior}. For a subspace $R\subseteq S$, write
$R^\perp=\{\lambda\in S^*:\lambda|_R=0\}$. Following
\cite[\S5]{Peyre}, put
\[
 K^2=\operatorname{im}b^*=K^\perp\subseteq\Lambda^2 V^*,\qquad
 K^3=V^*\wedge K^2\subseteq\Lambda^3 V^* .
\]
Here $K=\ker b$ consists of bivectors, whereas $K^2$ and $K^3$
are spaces of forms. For $\beta\in W^*$ we have
$(b^*\beta)(x,y)=\beta(b(x,y))$.
These forms exhaust $K^\perp$ since $b$ is the quotient by $K$.
To identify $K^3$ we compute the dual of the Jacobi map.
For $\alpha\in V^*$ and $\beta\in W^*$ we have
\[
 \Jac^*(\alpha\otimes\beta)=\alpha\wedge b^*\beta .
\]
Indeed, on $x,y,z$ both sides take the value
\[
 \alpha(x)\beta(b(y,z))+\alpha(y)\beta(b(z,x))
                         +\alpha(z)\beta(b(x,y)).
\]
Since the simple tensors span
$(V\otimes W)^*$, Corollary~\ref{cor:factorization} gives
\[
 K^3=\operatorname{im}\Jac^*=(\ker\Jac)^\perp .
\]
Thus $\ker\Jac=(K^3)^\perp$, the space of trivectors denoted by
$S^3$ in \cite[\S5]{Peyre}.

\subsection{Cup products and inflation}\label{app:inflation}

Recall the central extension $W\to Q\xrightarrow{\pi}V$ of
Section~\ref{sec:localcochains}. We now compare
Lemma~\ref{prop:inflation} with Peyre's description of the
inflation kernel on $3$-forms
\cite[proof of Proposition~5.2 and Eq.~(5.16) in the preprint]{Peyre}.
In our notation \cite[Lemma~9.3]{Pe98} identifies the projections
of the inflation kernels onto $\Lambda^3 V^*$ with $K^3$.
Here we work directly with the map on $\Lambda^3 V^*$.

Recall that $A=\mathbb R/\mathbb Z$ and that $[c]$ denotes the
class of $\iota\circ c$ for a $k$-valued cocycle $c$. For a group
$S$, write $H^3(S,A)[p]$ for the subgroup killed by $p$, a
$k$-space under repeated addition. All classes obtained from
$k$-valued cocycles lie in this subgroup.

\emph{From cup products to forms.} Covectors
$\alpha,\beta,\gamma\in V^*$ are $1$-cocycles on the additive
group $V$. Their cup product is represented by the trilinear map
$T_{\alpha,\beta,\gamma}(x,y,z)=\alpha(x)\beta(y)\gamma(z)$.
We multiply in $k$ before applying $\iota$.

Every trilinear map $T:V^3\to k$ is a $3$-cocycle, since the
terms in $\delta T$ cancel in pairs by trilinearity. To see
how its class changes under permutations, define $2$-cochains
by $D_{12}(x,y)=T(x,x,y)$ and $D_{23}(x,y)=T(x,y,y)$. Then
\[
 \begin{aligned}
 (\delta D_{12})(x,y,z)&=-T(x,y,z)-T(y,x,z),\\
 (\delta D_{23})(x,y,z)&=\phantom{-}T(x,y,z)+T(x,z,y).
 \end{aligned}
\]
Hence an adjacent interchange negates $[T]$. Each of the six
terms in the signed alternation therefore contributes the same
class, giving $[\operatorname{Alt}T]=6[T]$. Since $p$ is odd, the trilinear
map $(\alpha,\beta,\gamma)\mapsto[T_{\alpha,\beta,\gamma}]$ is
alternating. The universal property gives a linear map
\[
 I_V:\Lambda^3 V^*\longrightarrow H^3(V,A)[p],\qquad
 I_V(\alpha\wedge\beta\wedge\gamma)=[T_{\alpha,\beta,\gamma}].
\]
The determinant formula gives
$\operatorname{Alt}T_{\alpha,\beta,\gamma}=\alpha\wedge\beta\wedge\gamma$.
Consequently
\[
 6I_V(\psi)=[\psi]\qquad(\psi\in\Lambda^3 V^*).
\]
In particular, $I_V$ is injective by the alternation argument of
Section~\ref{sec:localcochains}.

\emph{Inflation to $Q$.} Consider the composite
\[
 I=\pi^*\circ I_V:\Lambda^3 V^*\longrightarrow H^3(Q,A)[p].
\]
Our convention $c_{Q,\psi}=-\pi^*\psi$ gives
$[c_{Q,\psi}]=-6I(\psi)$. Since $6$ is invertible in $k$,
Lemma~\ref{prop:inflation} and Section~\ref{app:annihilator} give
\[
 \ker I=\operatorname{im}\Jac^*=K^3 .
\]
Note that this argument does not require injectivity of the
change of coefficients from $k$ to $A$. It also works with $\mathbb
Q/\mathbb Z$ in place of $A$.
The two coefficient groups have the same $p$-torsion, and the division
in Lemma~\ref{lem:qcochain} can be carried out with rational
representatives.

\emph{The extension class.} We now express the elements of
$I_V(K^3)$ as sums of cup products with the factor set of
the extension.
The section $s:V\to Q$, $s(x)=(x,0)$, has factor set
$s(x)s(y)s(x+y)^{-1}=(0,\tfrac12 b(x,y))$. Pairing it with
$\beta\in W^*$ gives the $2$-cocycle $f_\beta(x,y)=\tfrac12\beta(b(x,y))$.
For $\alpha\in V^*$ we have
\[
 (\alpha\smile f_\beta)(x,y,z)=\alpha(x)f_\beta(y,z)
 =\tfrac12\alpha(x)\beta(b(y,z)).
\]
Since $f_\beta$ is alternating, each cyclic term occurs twice in
the signed sum, canceling $\tfrac12$. Thus
$\operatorname{Alt}(\alpha\smile f_\beta)=\alpha\wedge b^*\beta$.
As $6I_V(\operatorname{Alt}T)=[\operatorname{Alt}T]=6[T]$, we get
$[\alpha\smile f_\beta]=I_V(\alpha\wedge b^*\beta)$. These classes
span $I_V(K^3)$.

This agrees with the cup-product formula of
\cite[Lemma~5.4, Eq.~(5.5)]{Deng}. To check its hypotheses,
recall that $W=[Q,Q]$ is central and elementary abelian. It is
also the Frattini subgroup, i.e., the intersection of all
maximal proper subgroups of $Q$.
If $M\le Q$ maps onto $V$, then $Q=MW$, whence $[M,M]=[Q,Q]=W$
and $M=Q$. Thus the maximal subgroups are exactly the inverse
images of hyperplanes in $V$.
Their intersection is $W$, as required.

\section{An independent cohomological proof of inequivalence}\label{sec:cohom}

We give another proof that $\C_0$ and $\C_\omega$ are not
braided equivalent. It uses the nonvanishing of $[\omega]$ to
distinguish the RT invariants of a closed oriented $3$-manifold.
This proof gives no bound on the number of components of a
distinguishing link.

It is important here that one of the cocycles is trivial.
In general, distinct cohomology classes can give braided
equivalent centers. For instance, $[\omega]\ne[\omega^{-1}]$
since $[\omega]$ has order $p\ge5$ by Theorem~\ref{local}.
The involution $\eta$ of Section~\ref{sec:centralizers} negates
projected degrees, so $\eta^*\omega=\omega^{-1}$. Regrading by
$\eta$ gives a monoidal equivalence
$\VEC_G^\omega\simeq\VEC_G^{\omega^{-1}}$ and hence a braided
equivalence of their centers.

\emph{Step 1.} We find a manifold on which the cocycle has
nontrivial evaluation. Since $\tau\in\ker\Jac$ and
$\ip{\phi}{\tau}=1$, Theorem~\ref{local}(2) gives
$[c_\phi]\ne0$ in $H^3(G,A)$, where $A=\mathbb R/\mathbb Z$.
Under $a\mapsto\exp(2\pi\mathrm i a)$ this class corresponds
to $[\omega]\in H^3(G,U(1))$.

Choose a simplicial complex as a model for the classifying space
$BG$. Since $A$ is divisible, the universal coefficient theorem gives
\[
 H^3(G,A)\cong H^3(BG,A)\cong\Hom(H_3(BG,\mathbb Z),A).
\]
Thus $[c_\phi]$ pairs nontrivially with some integral homology
class. A simplicial cycle representing this class involves only
finitely many simplices, so it lies in a finite subcomplex $B_0$ of
$BG$. By Thom's realization theorem \cite[Theorem~III.3]{Thom},
every integral homology class of degree three in $B_0$ is the image
of the fundamental class of a closed oriented $3$-manifold.
Composing the realizing map with $B_0\hookrightarrow BG$ and taking
a component on which the pairing is nonzero, we obtain a connected
closed oriented $3$-manifold $M$ and a map $M\to BG$ as desired.

Choose base points and a path from the image of the base point
of $M$ to the base point of $BG$. Since $BG$ is a $K(G,1)$,
based homotopy classes of maps
$M\to BG$ correspond to homomorphisms $\pi_1(M)\to G$. Write
$f$ for a homomorphism and its classifying map, and put
\[
 W_\omega(f)=\langle f^*[\omega],[M]\rangle\in U(1).
\]
By construction $W_\omega(f)\ne 1$ for at least one $f$.

\emph{Step 2.} We compare the two Dijkgraaf--Witten sums
\cite[Eqs.~(6.8)--(6.10)]{DW}. On an ordered triangulation of $M$, a flat coloring assigns group
elements $g_{ij}$ to the oriented edges with
$g_{ji}=g_{ij}^{-1}$ and $g_{ij}g_{jk}=g_{ik}$ on each triangle.
A tetrahedron with ordered vertices $0,1,2,3$ contributes
$\omega(g_{01},g_{12},g_{23})^{\epsilon}$, where $\epsilon=1$
if this order agrees with the orientation of $M$ and $-1$ otherwise.
The product over the tetrahedra is $W_\omega(f)$ for the
holonomy $f$ of the coloring
\cite[\S\S6.4--6.5, Eqs.~(6.24)--(6.25)]{DW}.

Fix a base vertex and set the labels on a spanning tree to $1$.
The remaining edges generate $\pi_1(M)$ with the triangle relations,
so there is one such coloring for each homomorphism $\pi_1(M)\to G$.
If there are $n_0$ vertices, changing the trivialization at each
vertex except the base vertex gives all $|G|^{n_0-1}$ choices of
tree labels exactly once, without changing the based holonomy.
With the state sum normalization $|G|^{-n_0}$, the weight
per homomorphism is therefore $1/|G|$. All phases have real part
at most one and at least one has real part strictly less than
one. For the trivial cocycle all phases are one. Hence
\[
 \operatorname{Re}\left(\frac1{|G|}\sum_{f:\pi_1 M\to G}
 W_\omega(f)\right)
 <\frac{\#\Hom(\pi_1 M,G)}{|G|}.
\]

\emph{Step 3.} We pass to the centers. Since the simple objects
of both pointed categories have dimension one, their
Turaev--Viro invariants are the corresponding Dijkgraaf--Witten
sums \cite[Theorem~4.2 and Lemma~4.3]{Petit}. Reversing the
orientation convention conjugates the sums and leaves the
inequality unchanged. By \cite[\S10.2, Theorems~10.3 and~11.1]{TV}
these Turaev--Viro invariants equal the RT invariants of the
centers, with the positive square root $\Delta=|G|$ of the
global dimension. In this normalization the invariant of $S^3$
is $1/|G|$, while the evaluation of the empty link is $1$.

As in the proof of Theorem~\ref{counter}, a braided equivalence
would preserve the canonical positive spherical structures and
hence be ribbon, forcing equality of the two invariants.

\end{document}